\documentclass[11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\tikzset{liustep/.style={draw,align=center,rounded corners=1.5pt,
font=\footnotesize,text width=.285\linewidth,minimum height=13mm,inner sep=3pt},
result/.style={liustep,thick},flow/.style={-{Stealth[length=1.7mm]},thin}}
\usepackage{xcolor}
\definecolor{citblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks,citecolor=citblue,linkcolor=refred,urlcolor=urlgreen]{hyperref}
\hypersetup{pdftitle={Binary and ternary valuations for two sporadic sequences},pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}

\title[Binary and ternary valuations]{Binary and ternary valuations for two sporadic sequences}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}

\date{December 25, 2026}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\begin{abstract}
We determine the binary valuations and leading ternary digits of the
increments of the sporadic sequences $\delta$ and $\zeta$ at every height.
The binary argument extends to every assignment of signs to the twelve
edges of the cube. At three, we give finite tests at arbitrary precision
and effective stabilization bounds for fixed multipliers. For $\delta$,
at each fixed positive height, every integer deviation from the eventual
valuation law occurs with positive density in each unit class. For
$\zeta$ we determine the attainable valuations and the unique minimum
in the second unit class. A reflection identity produces arbitrarily
large negative deviations at every fixed height. For both ternary
laws, the least height beyond which all positive multipliers up to
$X$ prime to three have stabilized is $\log_3\log_3 X+O(1)$ as
$X\to\infty$.
\end{abstract}
\maketitle
\tableofcontents
\section{The sequences and their increments}
We study the two binomial sums
\begin{equation}\label{d:eq:Adelta-sum}
 A_\delta(n)=\sum_{0\le3j\le n}(-1)^j3^{n-3j}\frac{(n+j)!}{(n-3j)!(j!)^4},
\end{equation}
\begin{equation}\label{z:eq:zeta-sum}
 A_\zeta(n)=\sum_{0\le i\le j\le n}\binom nj^2\binom ni\binom ji\binom{i+j}n ,
\end{equation}
where $n\ge0$ and a binomial coefficient is zero outside its natural
range. Both sequences start with $1,3$ and satisfy, for $n\ge1$,
\begin{align}
 (n+1)^3 A_\delta(n+1)&=(2n+1)(7n^2+7n+3)A_\delta(n)-81n^3 A_\delta(n-1),
 \label{d:eq:Adelta-rec}\\
 (n+1)^3 A_\zeta(n+1)&=(2n+1)(9n^2+9n+3)A_\zeta(n)+27n^3 A_\zeta(n-1).
 \label{z:eq:zeta-rec}
\end{align}
See \cite[\S1.1]{Gorodetsky2023} for these normalizations.
Write $v_p$ for the valuation with $v_p(p)=1$ and $v_p(0)=+\infty$,
$s_p$ for the base-$p$ digit sum, $\Zp$ for the $p$-adic integers,
and $\Fp=\mathbb Z/p\mathbb Z$. We use $H_n^{(s)}=\sum_{k=1}^n k^{-s}$,
$H_n=H_n^{(1)}$, and $B_j$ defined by
$t/(e^t-1)=\sum_{j\ge0} B_jt^j/j!$.
The primes $2,3$ are outside the range of Liu's
Conjecture~6.2~\cite{Liu2024}. Here the main question is the exact
valuation of $L(mp^r)-L(mp^{r-1})$ for $L=A_\delta,A_\zeta$.

\paragraph{Proof strategy.}
Theorem~\ref{th:smallcartier} starts with the residues modulo $16$
and $81$. For the binary laws we use derivatives at roots of unity
and signed cube configurations. Theorems~\ref{thm:binaryExactZetaIV}
and~\ref{thm:binaryDeltaFinal} give the valuations. The ternary
proof for $\delta$ pairs two factorial expansions before truncating
them at a prescribed precision. For $\zeta$ a change of variable gives
a factorial expansion and a reflected recurrence.
Theorems~\ref{thm:zetaEffectiveEndpointNew} and~\ref{thm:zetaReflection}
explain why fixing the multiplier and fixing the height give different
conclusions. We do not assume a global classification of zeros.
Theorem~\ref{thm:windows} combines the two stabilization criteria
with two families of exceptions. Its bounds are uniform over
multipliers of bounded digit weight, even when their sizes are unbounded.
\par\smallskip
\begin{center}
\begin{tikzpicture}[node distance=5mm and 4mm]
\node[liustep] (b) {Moments at roots of unity\\and signed cubes\\Lemmas~\ref{lem:binaryMomentsIV}, \ref{lem:nullIV}, \ref{lem:faceDelta}};
\node[liustep,right=of b] (s) {Residues modulo\\$16$ and $81$\\Theorem~\ref{th:smallcartier}};
\node[liustep,right=of s] (z) {$\zeta$ coefficient formula\\Lemma~\ref{lem:zetastablegf}};
\node[result,below=of b] (v) {Binary valuations\\Theorems~\ref{thm:binaryExactZetaIV}, \ref{thm:binaryDeltaFinal}};
\node[liustep,below=of s] (d) {First ternary digit\\of the $\delta$ increment\\Theorem~\ref{thm:ternaryDeltaFinal}};
\node[liustep,below=of z] (e) {Ternary digits\\of the $\zeta$ increment\\Corollary~\ref{cor:explicitTernaryIV}, Theorem~\ref{thm:zetaAllTernaryLevels}};
\node[result,below=of d] (de) {$\delta$ paired factorials,\\stabilization, exceptions\\\ref{thm:paircutIV}, \ref{cor:effectiveStabilityIV}, \ref{thm:prescribedOffsetsIV}};
\node[result,below=of e] (ze) {$\zeta$ stabilization\\and exceptions\\\ref{thm:zetaEffectiveEndpointNew}, \ref{thm:zetaReflection}};
\node[result,left=of de] (u) {Uniform ternary thresholds\\Theorem~\ref{thm:windows}};
\draw[flow](b)--(v); \draw[flow](s.south west)--(v.north east);
\draw[flow](s)--(d); \draw[flow](s.south east)--(e.north west);
\draw[flow](d)--(de); \draw[flow](e)--(ze);
\draw[flow](z.east)--++(.22,0)|-(ze.east);
\draw[flow](de)--(u);
\draw[flow](ze.south)--++(0,-.28)-|(u.south);
\end{tikzpicture}
\end{center}
An arrow from one box to another means that a proof in the second
uses the first. Uses that already follow from a chain of arrows are not
always drawn separately.

\section{The two exceptional primes and iteration}
For either $L=A_\delta$ or $L=A_\zeta$, set
$D_{L,p}(n)=L(pn)-L(n)$ for $n\ge0$. We first give the complete
fourth-order residues at the primes outside Liu's stated range.

\begin{theorem}\label{th:smallcartier}
For every $n\ge0$, writing $\epsilon_n=0$ for even $n$ and $1$ for odd $n$,
\[
 D_{A_\delta,2}(n)\equiv6\epsilon_n\pmod{16},\qquad
 D_{A_\zeta,2}(n)\equiv8\epsilon_n\pmod{16},\qquad
 D_{A_\delta,3}(n)\equiv0\pmod{81}.
\]
The remaining law is
\[
 D_{A_\zeta,3}(n)\equiv
 \begin{cases}
 63,&n=1,\\
 27,&n=1+3^j\quad(j\ge0),\\
 0,&\text{otherwise}
 \end{cases}
 \pmod{81}.
\]
\end{theorem}

\begin{proof}[Direct calculation for $A_\delta$ at three]
Write $g_m=(4m)!/(m!)^4$, so $g_0=1$. The diagonal representation
recorded in \cite[Section~3.3]{Gorodetsky2023} identifies $A_\delta(n)$
with the coefficient of $x^ny^nz^nw^n$ in
$(1-x-y-z+w-27xyzw)^{-1}$. Take $k$ copies of $27xyzw$ in its geometric
expansion. Each of the four remaining individual variables must occur
$m=n-k$ times. Hence
\[
 A_\delta(n)=\sum_{k=0}^n
 (-1)^{n-k}27^k\binom{4(n-k)+k}{k}g_{n-k}.
\]
Let $s_3(n)$ be the sum of the ternary digits of $n$. Legendre's formula
and $4n=n+3n$ give
\[
 v_3(g_n)=\tfrac12(4s_3(n)-s_3(4n))\ge s_3(n).
\]
For $n\ge2$ the $k=1$ term is divisible by $81$, because $3\mid g_{n-1}$;
terms with $k\ge2$ have the factor $27^2$. Thus $A_\delta(n)\equiv
(-1)^ng_n\pmod{81}$.

Put $U(b)=\prod_{j=0}^{b-1}(3j+1)(3j+2)$ for $b\ge0$. Separating the
factors divisible by three gives $g_{3n}/g_n=U(4n)/U(n)^4$. Since
$(3j+1)(3j+2)=2(1+9j(j+1)/2)$, pairwise products of correction terms
vanish modulo $81$. The sum $\sum_{j<b}j(j+1)=(b^3-b)/3$ gives
\[
 U(b)\equiv 2^b\{1+3(b^3-b)/2\}\pmod{81},\qquad
 \frac{U(4n)}{U(n)^4}\equiv1+90n^3\pmod{81}.
\]
Indeed each correction to $2^b$ is a multiple of nine, so inversion
subtracts it at this precision. If $3\mid n$, the resulting difference
$90n^3g_n$ is zero modulo $81$. If $3\nmid n$ and $n\ge2$, its ternary
digit sum is at least two, and $9\mid g_n$. The signs at $n$ and $3n$
agree. The initial values $A_\delta(1)=A_\delta(3)=3$ finish the proof.
The modulus is sharp uniformly, since $A_\delta(12)-A_\delta(4)
=702049680\equiv81\pmod{243}$.

\end{proof}

\begin{proof}[A direct binary calculation for $A_\delta$]
Writing $s_2(j)$ for the binary digit sum, Legendre's formula gives
$v_2(g_j)=4s_2(j)-s_2(4j)=3s_2(j)$.
In \eqref{d:eq:Adelta-sum} the factorial quotient is
$\binom{n+j}{4j}g_j$. For $j>0$ only a power of two can therefore
contribute modulo $16$. At such a power the product of $g_j$ with
any odd integer is $8$ modulo $16$. Consequently
\[
 A_\delta(n)\equiv 3^n+
 8\sum_{a\ge0}\binom{n+2^a}{2^{a+2}}\pmod{16},
\]
where the binomial coefficients are zero once $3\cdot2^a>n$.
In the analogous expression for $2n$ all terms with $a\ge1$
cancel against this sum after multiplication by eight, since Lucas's
theorem gives
$\binom{2n+2^a}{2^{a+2}}\equiv
\binom{n+2^{a-1}}{2^{a+1}}\pmod2$.
The remaining term is $8\binom{2n+1}{4}$, which is
$8\lfloor n/2\rfloor$ modulo $16$ by the same theorem.
In the four classes $n=0,1,2,3\bmod4$, the residues of
$3^{2n}-3^n$ are $0,6,8,14$ and those of
$8\lfloor n/2\rfloor$ are $0,0,8,8$. This proves the stated law.
\end{proof}

\begin{proof}[A digit calculation for both binary laws and the ternary $\zeta$ law]
For congruence schemes for constant terms see \cite{StraubSchemes} and the references therein. We use a transition rule at arbitrary precision and give its
complete finite state tables at the precision used here. Write
$\operatorname{CT}$ for the constant coefficient in three Laurent
variables $\mathbf x=(x,y,z)$. By \cite[Proposition~3.3]{Gorodetsky2023},
$L(n)=\operatorname{CT}\Lambda^n$ with
\begin{align*}
 \Lambda_\delta&=(y-z+1)(-x+y+z)(x+z+1)(x+y-1)/(xyz),\\
 \Lambda_\zeta&=(x+y+z)(x+y+z+xy+yz+zx+xyz)/(xyz).
\end{align*}
For an integral Laurent polynomial $P=\sum_\nu c_\nu\mathbf x^\nu$
define $C_p(P)=\sum_\nu c_{p\nu}\mathbf x^\nu$. Matching exponents gives
$\operatorname{CT}(P V(\mathbf x^p))=\operatorname{CT}(C_p(P)V(\mathbf x))$.
Fix an integer $h\ge1$. For a vector $Q=(Q_0,\ldots,Q_{h-1})$ of Laurent
polynomials, take $Q_j$ modulo $p^{h-j}$ and set
\[
 F_Q(n)=\sum_{j=0}^{\min(n,h-1)}p^j\binom nj
           \operatorname{CT}(Q_j\Lambda^{n-j})\pmod{p^h}.
\]
Equivalently this is the sum of the constant coefficients of
$Q_j[t^j](\Lambda+pt)^n$ over $0\le j<h$, where $[t^j]$ denotes the
coefficient of $t^j$. With $E=\Lambda+pt$ put
$D=(E^p-\Lambda(\mathbf x^p))/p$. All its coefficients are integral
by the freshman's dream modulo $p$. For each digit $0\le b<p$ define
\begin{equation}\label{eq:CTtransferIV}
 (T_b Q)_i=C_p\!\left(\sum_{j=0}^{h-1}Q_j[t^j]E^bD^i\right)
      \pmod{p^{h-i}},\qquad 0\le i<h .
\end{equation}
It gives $F_Q(pn+b)=F_{T_b Q}(n)$. To prove this expand
\[
 E^{pn+b}=E^b\sum_{i=0}^n \binom ni p^iD^i\Lambda(\mathbf x^p)^{n-i}.
\]
Terms $i\ge h$ vanish modulo $p^h$, while the constant-term identity
above moves $C_p$ onto the remaining coefficient. Choices of
representatives for $Q_j$ do not affect the result: in $[t^j]E^bD^i$
the power of $p$ is at least $\max(0,j-i)$, since taking $i$ powers
of $D$ divides the numerator by $p^i$. Hence $p^{h-j}$ times that
coefficient vanishes modulo $p^{h-i}$.

Take $h=4$, $U=(1,0,0,0)$ and $Q=T_0U-U$. The starting state $Q$
represents $D_{L,p}$. A state has output $\operatorname{CT}Q_0$ at
index zero. The following tables give every coordinatewise distinct
polynomial vector reached, numbered in order of first discovery with
digits tried in ascending order. An entry $(o;i_0,\ldots,i_{p-1})$
records the output $o$ and the state numbers for $T_0,\ldots,T_{p-1}$.
A dash denotes an absent state.
\[
\begin{array}{c|c|c|c}
 \text{state}&(\delta,2)&(\zeta,2)&(\zeta,3)\\\hline
 0&(0;1,2)&(0;1,2)&(0;1,2,3)\\
 1&(0;3,3)&(0;1,1)&(0;1,1,1)\\
 2&(6;4,5)&(8;3,3)&(63;4,3,5)\\
 3&(0;3,3)&(8;4,4)&(27;6,1,1)\\
 4&(6;4,5)&(8;4,4)&(63;4,3,5)\\
 5&(6;4,5)&-& (0;1,1,1)\\
 6&-&-&(27;6,1,1)
\end{array}
\]
For exact reproduction, put $Q^{(0)}=Q$ in a list. For each new vector
compute \eqref{eq:CTtransferIV} with $b=0,\ldots,p-1$, retaining only
$t^0,\ldots,t^3$. Reduce the $i$th result modulo $p^{4-i}$ and compare
every coefficient with the vectors already listed, appending when new.
This uses only finite Laurent products. The standalone implementation
\texttt{verify\_small\_prime\_digits.py} supplies these operations
and prints each table.

Read the base-$p$ digits from least significant to most significant and
take the output of the last state. This gives $F_Q(n)$ by induction,
including arbitrary leading zeros. The binary tables produce a constant
on each parity class. In the ternary table a first digit zero gives zero.
A first digit two gives $27$ precisely if all higher digits vanish.
After a first digit one, all higher digits zero give $63$. If exactly
one higher digit is one and all others vanish, the output is $27$.
The remaining words give zero. This proves the formulas for every index.
\end{proof}

\begin{corollary}[An algorithm at arbitrary prescribed precision]\label{cor:allcartierIV}
Let $p$ be any prime, $h\ge1$ and $r\ge1$. For either sequence $L$,
one can construct a finite base-$p$ digit table computing the entire
function $n\mapsto L(p^r n)-L(p^{r-1}n)\bmod p^h$.
\end{corollary}
\begin{proof}
Start with $T_0^r U-T_0^{r-1}U$. To see that the construction of
\eqref{eq:CTtransferIV} terminates for every precision, let $s$ be the
largest absolute coordinate among all exponents of $\Lambda$ and let
$R=\lceil s(ph-1)/(p-1)\rceil$. An input vector whose exponents
have absolute coordinates bounded by $R$ generates, in component $i$,
exponents with absolute coordinates at most
$(R+s(b+pi))/p\le(R+s(ph-1))/p\le R$.
Here $E^b$ contributes at most $bs$, $D^i$ contributes at most $pis$,
and $C_p$ divides the retained exponents by $p$. The initial vector
$U$ meets this bound, which is preserved by the indicated difference.
The resulting exponent box is finite and every coefficient has
finitely many residues modulo $p^{h-i}$. Thus the list of states
closes after finitely many transitions. Reading digits gives the
claimed function by the already proved identity $F_Q(pn+b)=F_{T_bQ}(n)$.
\end{proof}

\subsection{A binary valuation bound at every height for the two-dimensional sequence}

Let $N=2^r$, with $r\ge1$. We first give a consequence of the derivatives
of a polynomial on the group $\mu_N$ of complex $N$th roots of unity.
For $F(q)\in\mathbb Z[q]$ let $\mathcal D=q\,d/dq$.

\begin{lemma}\label{lem:binaryMomentsIV}
Suppose that for $s=0,1,2$ the value $(\mathcal D^s F)(\omega)$
depends only on the multiplicative order of $\omega\in\mu_N$.
Then
\[
       F(1)-F(-1)\in 2^{3r-2}\mathbb Z .
\]
\end{lemma}
\begin{proof}
Write $F(q)=\sum_{k\ge0}a_kq^k$ and fix a primitive $N$th root
$\xi$. For every integer $j$ define the integer moments
\[
 M_s(j)=\sum_{k\equiv j\, (\mathrm{mod}\,N)} k^s a_k,
       \qquad 0\le s\le2 ,
\]
with weight $1$ when $s=0$. Expanding the derivative and using the
geometric sum of $N$ roots gives
\[
 M_s(j)=\frac1N\sum_{b=0}^{N-1}\xi^{-bj}(\mathcal D^sF)(\xi^b).
\]
For odd $j$, multiplication by $j$ permutes the residues $b$ modulo
$N$ and preserves the order of $\xi^b$. Reindexing the last sum shows
that $M_s(j)=M_s(1)$ for each such $j$. Denote these three common
values by $u,v,w$, respectively.

For each $k\equiv j\pmod N$ write $k=j+Nt$. The product
$(k-j)(k-j-N)=N^2t(t-1)$ belongs to $2N^2\mathbb Z$.
Multiplication by $a_k$ and summation now show that
\[
   P(j):=w-(2j+N)v+j(j+N)u\in 2N^2\mathbb Z
       \qquad(j\ \text{odd}).
\]
The assertion holds for every integer representative $j$, including
when two representatives give the same residue class. Taking the
second finite difference with step two gives
\[
  P(5)-2P(3)+P(1)=8u\in 2N^2\mathbb Z .
\]
Hence $4u$ is a multiple of $N^2$. Finally there are $N/2$ odd
residue classes and each has total coefficient $u$. Therefore
$F(1)-F(-1)=2\sum_{k\ \mathrm{odd}}a_k=Nu$ is divisible
by $N^3/4=2^{3r-2}$.
\end{proof}

\begin{proposition}\label{prop:binaryAllZetaIV}
For every $r\ge1$ and $m\ge0$,
\[
  A_\zeta(2^r m)-A_\zeta(2^{r-1}m)
       \equiv0\pmod{2^{3r-2}}.
\]
For $m\ge1$, writing $s=v_2(m)$ gives the stronger lower bound
$3(r+s)-2$ on the valuation of the same difference.
\end{proposition}
\begin{proof}
The case $m=0$ has zero difference. For $m\ge1$ and $n=Nm$ take the
polynomial $F(q)=h_n(q)$ of \cite[Theorems~1.3 and~2.8]{Gorodetsky2019},
with the four optional coefficients in the exponent set to zero. Explicitly, write
\(\genfrac{[}{]}{0pt}{}{a}{b}_q=\prod_{i=1}^b(1-q^{a-b+i})/(1-q^i)\) for $0\le b\le a$,
with the empty product equal to one, and set the coefficient to zero
outside this range. These Gaussian binomial coefficients are integer
polynomials. Here
\[
 h_n(q)=\sum_{k,\ell=0}^n
    q^{k^2+\ell^2}
    \genfrac{[}{]}{0pt}{}{n}{k}_q^2\genfrac{[}{]}{0pt}{}{n}{\ell}_q
    \genfrac{[}{]}{0pt}{}{k}{\ell}_q\genfrac{[}{]}{0pt}{}{k+\ell}{n}_q .
\]
At $q=1$ the summand gives the ordinary binomial product in
\eqref{z:eq:zeta-sum}, with $j=k$ and $i=\ell$. Thus
$h_n(1)=A_\zeta(n)$. For every $\omega\in\mu_N$ one has
$\omega^n=1$. Equations~(2.20)--(2.22) of the cited Theorem~2.8
show that $h_n(\omega)$, $\omega h_n'(\omega)$ and
$\omega^2 h_n''(\omega)$ depend only on the order of $\omega$.
In particular $(\mathcal D^2h_n)(\omega)=\omega h_n'(\omega)+
\omega^2h_n''(\omega)$ has this property.
Equation~(2.20) also gives $h_n(-1)=h_{n/2}(1)=A_\zeta(n/2)$,
since $-1$ has order two. Applying Lemma~\ref{lem:binaryMomentsIV}
proves the congruence. Finally $N m=2^{r+s}(m/2^s)$, so applying the
congruence at height $r+s$ proves the last assertion.
\end{proof}

For even $m>0$ the lower bound $3(r+s)-2\ge3r+1$ gives the full binary parity formula for that multiplier at every height. The case $m=0$ follows by equality of the two terms. For odd $m$ this establishes the exponent $3r-2$ uniformly in $r$.
Theorem~\ref{thm:binaryExactZetaIV} determines the exact binary valuation using a fourth-degree moment.

\begin{corollary}\label{cor:ternaryAllZetaIV}
For all $r\ge1$ and $m\ge1$,
\[
  3^{3(r+v_3(m))-1}\mid
       A_\zeta(3^r m)-A_\zeta(3^{r-1}m).
\]
In particular the loss of one power from $3^{3r}$ for ternary units
cannot be removed uniformly, since $A_\zeta(3)-A_\zeta(1)=306$.
\end{corollary}
\begin{proof}
First set $N=3^r$, $n=Nm$, and use the same polynomial $F=h_n$.
Write $\eta$ for a primitive cube root of unity. The moment calculation
in Lemma~\ref{lem:binaryMomentsIV} still applies, and multiplication by
any $j$ coprime to $3$ permutes the residue classes modulo $N$.
Consequently the three moments are constant, say $u,v,w$, for
all $j$ coprime to $3$. For such a $j$ every squared difference
$(k-j)^2$ in its class is a multiple of $N^2$. Therefore
$R(j)=w-2jv+j^2u\in N^2\mathbb Z$. In particular
\[
 R(4)-3R(2)+2R(1)=6u\in N^2\mathbb Z,
\]
so $3^{2r-1}\mid u$. The exponent classes divisible by three contribute
nothing to $F(1)-F(\eta)$. In each of the other two classes modulo three
there are $N/3$ classes modulo $N$, each with mass $u$. Since
$(1-\eta)+(1-\eta^2)=3$, one obtains $F(1)-F(\eta)=Nu$.
By \cite[Eq.~(2.20)]{Gorodetsky2019}, $F(\eta)=A_\zeta(n/3)$.
It follows that $3^{3r-1}$ divides the difference. Absorb the factor
$3^{v_3(m)}$ in the height to obtain the stated refinement.
\end{proof}

\subsection{Moment relations for the two-dimensional sum}
Write $T(y,k,\ell)=\binom yk^2\binom y\ell\binom k\ell
\binom{k+\ell}y$, with value zero outside its finite support.
For $P\in\mathbb Q[y,k,\ell]$ put
\[\mathcal M(P)(n)=\sum_{k,\ell}P(n,k,\ell)T(n,k,\ell)\qquad(n\ge0).\]
\begin{lemma}\label{lem:nullIV}
The following five polynomials have zero moment for every $n\ge0$.
\begin{align*}
 D_1&=k(k-\ell)(k+\ell-y)-(y-k)^2(k+\ell+1),\\
 D_2&=\ell^2(k+\ell-y)-(y-\ell)(k-\ell)(k+\ell+1),\\
 Q_1&=y^2-3yk+3k\ell,\\
 Q_2&=-2yk+(y^2+2y)\ell+(2-3y)k\ell-2\ell^2+3k\ell^2,\\
 Q_3&=yQ_1.
\end{align*}
\end{lemma}
\begin{proof}
At $n=0$ the only summand is at $(0,0)$ and all five polynomials
vanish there. For $n\ge1$ the support consists of
$0\le\ell\le k\le n$, $k+\ell\ge n$. Write $h=k+\ell$.
On this support the weight equals
\[
 \frac{(n!)^2 h!}{k!(n-k)!^2(n-\ell)!(\ell!)^2(k-\ell)!(h-n)!}.
\]
Write $D_i=U_i-W_i$ at $y=n$ in the order displayed.
Cancelling factorials gives the two interior ratios
\begin{align*}
 \frac{T(n,k+1,\ell)}{T(n,k,\ell)}
 &=\frac{(n-k)^2(h+1)}{(k+1)(k+1-\ell)(h+1-n)},\\
 \frac{T(n,k,\ell+1)}{T(n,k,\ell)}
 &=\frac{(n-\ell)(k-\ell)(h+1)}{(\ell+1)^2(h+1-n)}.
\end{align*}
The numerators vanish on an outgoing face, respectively $k=n$
and $\ell=k$ (which includes $\ell=n$). An incoming predecessor
is absent only at $h=n$, at $k=\ell$ for the first direction,
or at $\ell=0$ for the second. The corresponding $U_i$ vanishes
on each such face. Thus with $\mathbf k=(k,\ell)$, coordinate
vectors $e_i$, and any function $f$ on the support and its forward
neighbours, translation of the finite sum gives
\[
 \sum_{\mathbf k} T(n,\mathbf k)
 \bigl(U_i(\mathbf k)f(\mathbf k)-W_i(\mathbf k)f(\mathbf k+e_i)\bigr)=0.
\]
Taking $f=1$ gives the two identities for $D_i$.

For a polynomial $P$ take $f=P/h$. The denominator on the support
is at least $n$ and the shifted denominator $h+1$ cancels. Denote
the expression inside the parentheses by $\mathcal D_i(P)$. Then
\begin{align*}
 -\mathcal D_1(1)+2\mathcal D_2(1)
 &=\frac{-k(k-\ell)+2\ell^2}{h}(h-n)
 +(n-k)^2-2(n-\ell)(k-\ell)\\
 &=(2\ell-k)(k+\ell-n)+(n-k)^2-2(n-\ell)(k-\ell)\\
 &=n^2-3nk+3k\ell=Q_1(n,k,\ell).
\end{align*}
Here $-k(k-\ell)+2\ell^2=(2\ell-k)(k+\ell)$.
The first shift fixes $\ell$ and the second increments it by one.
Consequently
\begin{align*}
 -\mathcal D_1(\ell)+2\mathcal D_2(\ell)
 &=\ell Q_1(n,k,\ell)-2(n-\ell)(k-\ell)\\
 &=-2nk+(n^2+2n)\ell+(2-3n)k\ell-2\ell^2+3k\ell^2\\
 &=Q_2(n,k,\ell).
\end{align*}
Summation gives both zero moments, and multiplication of the first
by $n$ gives that of $Q_3$. This derivation uses only the finite
weight. For the related six-component shift see
\cite[Table~1 and Corollary~5.5]{BlancoZeta}.
\end{proof}

\section{The exact binary and ternary digits for the two-dimensional sequence}
We retain the moment functional $\mathcal M$ and the two kernel
polynomials $Q_1,Q_2$ of Lemma~\ref{lem:nullIV}. In a displayed
polynomial write $n$ for the first indeterminate $y$ and $l$ for
$\ell$. Define
\begin{align*}
 G={}&9Q_1^2+3(n^2 k-nk^2+2nkl+k^2l-kl^2)\\
 &+6(-n^2+nk-k^2-l^2+kl+ln),\\
 C={}&-20n^3+96n^2k-72n^2 l-24nk^2+24k^2l,\qquad
 S(n)=\frac1{36}\mathcal M(G)(n).
\end{align*}
\begin{lemma}\label{lem:binaryMarkedIV}
For every integer $n\ge1$, $S(n)/n^3$ is a unit of $\mathbb Z_2$.
\end{lemma}
\begin{proof}
Use the polynomials $U_i,W_i$ from the proof of Lemma~\ref{lem:nullIV}
for $i=1,2$. For a polynomial $f$ set
$\partial_i f=U_i(\mathbf k)f(\mathbf k)-
W_i(\mathbf k)f(\mathbf k+e_i)$ with $\mathbf k=(k,l)$.
As before $\mathcal M(\partial_i f)=0$. The diagonal shift
$(k,l)\mapsto(k+1,l-1)$ gives the additional polynomial
\[
 D_{\rm diag}=k(k-l)(k-l-1)(n-l)-(n-k)^2l^2
\]
with $\mathcal M(D_{\rm diag})=0$. Indeed the ratio of the successive
summands in the interior equals
$(n-k)^2l^2/((k+1)(k-l+2)(k-l+1)(n-l+1))$.
On a boundary the same cross-multiplied identity holds after setting
the summand to zero outside its support. Translation of the finite
sum proves the assertion. Direct expansion in $\mathbb Z[n,k,l]$ gives
the identity
\begin{align*}
 G-C={}&\partial_1(6+27n-27l)+\partial_2(-96-54n+27k)\\
       &+(47n+9n^2)Q_1+(51+27n)Q_2+27D_{\rm diag} .
\end{align*}
The two last kernel moments vanish by Lemma~\ref{lem:nullIV}; hence
$\mathcal M(G)=\mathcal M(C)$. Division by $36n^3$ now gives
\[
 \frac{S(n)}{n^3}=-\frac59 A_\zeta(n)
  +\frac83\frac{\mathcal M(k)(n)}{n}
  -2\frac{\mathcal M(l)(n)}{n}
  -\frac23\frac{\mathcal M(k^2)(n)}{n^2}
  +\frac23\frac{\mathcal M(k^2l)(n)}{n^3}.
\]
Each of the last four quotients of moments by a power of $n$ is an
ordinary integer, since
$(k/n)\binom nk=\binom{n-1}{k-1}$ and
$(l/n)\binom nl=\binom{n-1}{l-1}$. The summand has two
copies of $\binom nk$ and one of $\binom nl$, enough for each
displayed quotient. Consequently the reduction modulo two of the
right side equals $A_\zeta(n)\bmod2$.

For completeness, $A_\zeta(n)$ is odd for every $n$.
By Lucas' theorem modulo two, an odd summand requires every one-bit
of $l$ to occur in $k$, and every one-bit of $k$ to occur in $n$.
If $l>0$, its lowest one-bit occurs in $k,n$ and produces a zero-bit
in $k+l$, since there is no carry from below. Then
$\binom{k+l}{n}$ is even, a contradiction. Hence $l=0$ and the
support condition $k+l\ge n$ forces $k=n$. The unique odd summand
has value one.
\end{proof}

\subsection{The exact binary valuation for the two-dimensional sequence}

We use the notation $\mathcal M(P)(t)$ for the sum of the polynomial
$P(t,k,\ell)$ against the binomial product in \eqref{z:eq:zeta-sum}.
In the following formulas write $x$ for the upper index and $y,z$ for
the two summation indices. Set
\[
 Q_1(x,y,z)=x^2-3xy+3yz,\qquad
 f=(y-z)^2-xz,
\]
and identify $G/36$ of Lemma~\ref{lem:binaryMarkedIV} in these coordinates
\begin{align*}
 J(x,y,z)={}&\frac{Q_1^2}{4}
  +\frac{x^2y-xy^2+2xyz+y^2z-yz^2}{12}
  +\frac{-x^2+xy-y^2-z^2+zy+zx}{6},\\
 S(t)={}&\mathcal M(J)(t).
\end{align*}
Thus $J$ is the polynomial called $Q_1$ in
\cite[Theorem~2.8]{Gorodetsky2019} for this exponent $f$.
Lemma~\ref{lem:binaryMarkedIV} establishes the parity identity
\begin{equation}\label{eq:oddQuarticIV}
             S(t)/t^3\in 1+2\mathbb Z_2\qquad(t\ge1).
\end{equation}

\begin{theorem}\label{thm:binaryExactZetaIV}
For all $m,r\ge1$,
\[
 v_2\!\left(A_\zeta(2^rm)-A_\zeta(2^{r-1}m)\right)
                   =3\bigl(r+v_2(m)\bigr).
\]
The difference vanishes for $m=0$.
\end{theorem}
\begin{proof}
Absorbing $2^{v_2(m)}$ into $2^r$, we may take $m$ odd.
Put $N=2^r$, $n=Nm$ and $\Delta=A_\zeta(n)-A_\zeta(n/2)$.
Let $F(q)$ be the Gaussian binomial sum defining $h_n(q)$ above,
with its exponent $y^2+z^2$ replaced by $f(n,y,z)$.
This is a Laurent polynomial with integer coefficients.

We first verify the use of \cite[Theorem~2.8, (2.20)--(2.22)]{Gorodetsky2019}
for this exponent. For each integer $b\ge1$ use instead
\[
 f_b=(y-z)^2+(bN-1)xz.
\]
It has the required homogeneous quadratic form and is nonnegative on
the entire nonnegative orthant. Fix an $N$th root $\omega$.
The extra factor at $\omega$ is $\omega^{bNn\ell}=1$ in every summand.
Its first and second Euler derivatives only introduce powers of
$bNn\ell$ of degree at most two in $b$. On the right sides of
(2.20)--(2.22), $f_b$ occurs at most quadratically. Both sides of
each identity are thus polynomials in $b$ of degree at most two;
as they agree for all $b\ge1$, they agree at $b=0$, which gives $F$.

Write $d$ for the order of $\omega$ and $\mathcal D=q\,d/dq$.
The first-derivative weight in (2.21) is $-Q_1/2$. Its moment vanishes
by Lemma~\ref{lem:nullIV}. The second weight called $Q_2$ in (2.22)
is $(7x^2-17xy+17yz)/12$. Since $\mathcal M(Q_1)(t)=0$, its moment is
\[
  \left(\frac7{12}-\frac{17}{36}\right)t^2 A_\zeta(t)
                 =\frac{t^2}{9}A_\zeta(t).
\]
Using $\mathcal D^2F=q^2F''+qF'$ therefore gives
\begin{align*}
 F(\omega)&=A_\zeta(n/d),&
 \mathcal DF(\omega)&=0,&
 \mathcal D^2F(\omega)&=d^4 S(n/d)+\frac{n^2}{9}A_\zeta(n/d).
\end{align*}

Write $a_k=[q^k]F(q)$, now allowing integer exponents. Let $u,v,w$
be the sums of $a_k,ka_k,k^2a_k$, respectively, over $k\equiv1\pmod N$.
Fourier inversion as in Lemma~\ref{lem:binaryMomentsIV} applies to
this finite Laurent polynomial. In the inverse sum the roots of order
$d\mid N$ carry total multiplier $\sum_{\operatorname{ord}(\omega)=d}
\omega^{-1}$. This sum is $1$ for $d=1$, $-1$ for $d=2$, and zero
for every $d=2^i$ with $i\ge2$, since the primitive roots then occur
in pairs $\omega,-\omega$. Consequently
\[
 Nu=\Delta,\qquad v=0,\qquad
 Nw=S(n)-16S(n/2)+\frac{n^2}{9}\Delta.
\]
For $k\equiv1\pmod N$ one has $(k-1)(k-1-N)\in2N^2\mathbb Z$.
Multiply by $a_k$, sum, and use $v=0$ to get
$w+(1+N)u\in2N^2\mathbb Z$. After multiplication by $N$ this yields
\[
 \left(1+N+\frac{n^2}{9}\right)\Delta
        \equiv -S(n)+16S(n/2)\pmod {2N^3}
                 \quad\text{in }\mathbb Z_2.
\]
The parenthesis is odd. By \eqref{eq:oddQuarticIV} the right side
divided by $n^3$ is the difference of an odd $2$-adic integer with
sign reversed and an even integer in $\mathbb Z_2$:
\[
  -\frac{S(n)}{n^3}
       +2\frac{S(n/2)}{(n/2)^3}\equiv1\pmod2 .
\]
Since $n^3/N^3=m^3$ is odd, this proves $v_2(\Delta)=3r$.
For $r=1$ the Fourier sum has only the two roots $1,-1$ and every
step above applies without alteration.
\end{proof}

\begin{corollary}[The first ternary digit at every height]
\label{cor:ternaryDigitIV}
Let $r,m\ge1$, put $N=3^r$, $n=Nm$, and write
$R_{\rm mom}(t)=3S(t)/t^3$ for $t\ge1$. This quantity belongs to $\mathbb Z_3$.
One has
\[
 \frac{A_\zeta(n)-A_\zeta(n/3)}{3^{3r-1}}
       \equiv-\frac{m^3R_{\rm mom}(n)}{1+n^2/9}\pmod3 .
\]
When $3\mid m$ both sides vanish at this normalization. Replace $r$ by $r+v_3(m)$ and $m$ by its ternary unit
part to obtain the digit at the sharper normalization.
\end{corollary}
\begin{proof}
For any positive $t$ the congruence $3\mid A_\zeta(t)$ follows from
the recurrence \eqref{z:eq:zeta-rec} when $3\nmid t$.
When $3\mid t$, Theorem~\ref{th:smallcartier} gives
$A_\zeta(t)\equiv A_\zeta(t/3)\pmod3$, so the assertion follows
by descent. The quartic reduction gives, writing
$\mathcal M(P)=\mathcal M(P)(t)$ on this display,
\[
 R_{\rm mom}(t)=-\frac{5}{3}A_\zeta(t)+
       8\frac{\mathcal M(y)}t-6\frac{\mathcal M(z)}t
       -2\frac{\mathcal M(y^2)}{t^2}
       +2\frac{\mathcal M(y^2z)}{t^3}.
\]
Here $y=k,z=\ell$ are the two summation indices and
all four marked binomial sums are integers. Thus $R_{\rm mom}(t)\in\mathbb Z_3$.

Take the exponent $f$ used in the binary proof with $N=3^r$.
The same polynomial-continuation argument applies to
$f_b=(y-z)^2+(bN-1)xz$ for $b\ge1$.
In the inverse Fourier sum for the class $1$ modulo $N$ the roots of
order $3$ contribute the multiplier $-1$. At order $3^i$, $i\ge2$,
partition the primitive roots into triples obtained by multiplication
by cube roots of unity. Each triple consists of primitive roots and
its inverse-root sum is zero. Write $\Delta=A_\zeta(n)-A_\zeta(n/3)$.
With $u,v,w$ the three class moments used in the binary proof, this gives
\[
 Nu=\Delta,\qquad v=0,\qquad
 Nw=S(n)-81S(n/3)+\frac{n^2}{9}\Delta .
\]
Since $N^2\mid(k-1)^2$ when $k\equiv1\pmod N$, summing over the
class gives $w+u\in N^2\mathbb Z$. Substitution yields
\[
 \left(1+\frac{n^2}{9}\right)\Delta
          \equiv -S(n)+81S(n/3)\pmod{N^3}.
\]
The coefficient on the left is a $3$-adic unit since $n/3$ is an integer
and a square modulo three can only be $0$ or $1$. Dividing by $N^3/3$
and substituting $S(t)=t^3R_{\rm mom}(t)/3$ gives
$-m^3 R_{\rm mom}(n)+3m^3R_{\rm mom}(n/3)$ on the right, which proves the formula.
\end{proof}

\begin{proposition}[Ternary moment cancellation]
\label{prop:ternaryMarkedCancelIV}
For $n\ge1$ define three sums. Let $H_a(n)$, $H_b(n)$ and $H_c(n)$ have weights
$k/n,k^2/n^2,k^2\ell/n^3$, respectively, against the binomial product
in \eqref{z:eq:zeta-sum}. Define $F(n)=H_a(n)-H_b(n)+H_c(n)$.
Then $F(1)\equiv-1\pmod3$ and $F(n)\equiv0\pmod3$ for every $n\ge2$.
\end{proposition}
\begin{proof}
Write $A(n)=A_\zeta(n)$. Marking one factor means replacing
$\frac jn\binom nj$ by $\binom{n-1}{j-1}$, including $j=0$ by the
zero convention. Mark one of the two $k$ factors for $H_a$, both for $H_b$,
and both $k$ factors and the $\ell$ factor for $H_c$. In particular
these weights define integer sums at every $n$, even when $3\mid n$.

Write $n=3s+j$, $k=3K+r$, $\ell=3L+t$, with $0\le j,r,t\le2$.
Lucas's theorem gives the unmarked sum $A(3s+j)\equiv A(s)A(j)\bmod3$.
Indeed a nonzero low digit requires $r,t\le j$ and $t\le r$. If
$r+t\ge3$, the low digit of $k+\ell$ is $r+t-3\le2j-3<j$,
so $\binom{k+\ell}{n}$ vanishes. In the surviving terms there is
no carry, and every binomial separates into the low and high factors.
Since $A(0)=1$, $A(1)=3$, $A(2)=27$, this proves $A(s)\equiv0\bmod3$
for $s>0$. If $j=1,2$ the weights may be reduced modulo three before
summation, and then depend only on $j,r,t$. Thus
$F(3s+j)\equiv A(s)F(j)\bmod3$. Direct summation gives $F(1)=2$ and
$F(2)=15$, which treats all indices prime to three.

It remains to calculate $F(3s)$ for $s\ge1$. In the rest of the proof
all equalities of sums are in $\mathbb F_3$. For each high pair $K,L$ put
\[
 a=\binom{s-1}{K-1},\quad b=\binom{s-1}{K},\quad
 c=\binom{s-1}{L-1},\quad d=\binom{s-1}{L},
\]
\[
 U=\binom{K+L}{s},\quad U'=\binom{K+L+1}{s}.
\]
Take binomials with an out-of-range lower argument to be zero.
All contributions below carry the common factor $\binom KL$. As
$r=0,1,2$, Lucas gives $(a,b,-b)$ for
$\binom{3s-1}{3K+r-1}$, while the unmarked $k$ factor is $a+b$
at $r=0$ and vanishes otherwise. The corresponding factors for
$\ell$ are $(c,d,-d)$ and $c+d$ at $t=0$.
When $K=r=0$ the first value is zero by convention, as required.
The pair $(r,t)=(0,0)$ yields precisely the three moments at $s$.
For the other potentially contributing pairs the table records the
three summands after suppression of $\binom KL$.
\[
\begin{array}{c|c|c|c}
 (r,t)&H_a&H_b&H_c\\\hline
 (1,0)&0& b^2(c+d)U&b^2cU\\
 (2,0)&0& b^2(c+d)U&b^2cU\\
 (1,1)&0&0&b^2dU\\
 (2,1)&0&0&-b^2dU'\\
 (2,2)&0&0&-b^2dU'
\end{array}
\]
Here $\binom rt$ gives $-1$ at $(2,1)$, and the last two rows use
$U'$ because their low digits have a carry. The total correction to
$H_a-H_b+H_c$ is
$-2b^2(c+d)U+2b^2cU+b^2dU-2b^2dU'=b^2d(U'-U)$.
Pascal's identity gives $U'-U=\binom{K+L}{s-1}$. Restoring the
common factor and summing shows that the correction is exactly
$A(s-1)$, hence
\[
 F(3s)=F(s)+A(s-1).
\]
For $s=1$ the right side is $2+1=0$. For $s>1$ the second term
vanishes, so induction on the index finishes the proof.
\end{proof}

\begin{corollary}[Explicit ternary defect digit]
\label{cor:explicitTernaryIV}
Let $m\ge1$ be prime to three and $r\ge1$. Write
$\Delta^\zeta_r(m)=A_\zeta(3^rm)-A_\zeta(3^{r-1}m)$. Then
\[
 \frac{\Delta^\zeta_r(m)}{3^{3r-1}}\equiv
 \begin{cases}
 1,&m=1,\ r=1,\\
 -1,&m=1,\ r\ge2,\\
 0,&m>1
 \end{cases}\pmod3.
\]
In particular $v_3(\Delta^\zeta_r(1))=3r-1$ for every $r$.
For a general positive multiplier replace $m$ by its ternary unit part
and add $v_3(m)$ to $r$.
\end{corollary}
\begin{proof}
For $n=3^rm$ Proposition~\ref{prop:ternaryMarkedCancelIV} gives
$F(n)=0\bmod3$. In the formula for $R_{\rm mom}(n)$ in the proof of
Corollary~\ref{cor:ternaryDigitIV}, the marked terms reduce to
$2H_a-H_b\cdot2+2H_c=2F(n)$, and $-5\equiv1\bmod3$.
Thus $R_{\rm mom}(n)\equiv A_\zeta(n)/3\bmod3$. The quotient is integral by the
Lucas calculation above. That corollary with height one also gives
$A_\zeta(3t)\equiv A_\zeta(t)\bmod9$ for every $t\ge1$.
If $3\nmid u$ and $u>1$, the recurrence \eqref{z:eq:zeta-rec} at
$u-1$ gives $u^3 A_\zeta(u)\equiv
3(2u-1)A_\zeta(u-1)\equiv0\bmod9$. Consequently
$A_\zeta(n)\equiv3\bmod9$ when $n$ is a power of three, and
$A_\zeta(n)\equiv0\bmod9$ at every other positive index.
Corollary~\ref{cor:ternaryDigitIV} now gives zero if $m>1$.
At $m=1$ it gives $-1/(1+3^{2r-2})$, which is $1$ at $r=1$
and $-1$ at $r\ge2$ in $\mathbb F_3$.
\end{proof}

\section{The exact binary and ternary digits for the Almkvist--Zudilin sequence}
\subsection{Binary increments and the signed cube}
\label{sec:binarydeltaall}

\begin{theorem}\label{thm:binaryDeltaFinal}
For $m\ge1$ odd and $r\ge2$,
\[
 v_2\big(A_\delta(2^rm)-A_\delta(2^{r-1}m)\big)=3r-1 .
\]
For an arbitrary positive multiplier the same formula holds with
$r$ replaced by $r+v_2(m)$ whenever this effective height is at least two.
At effective height one the valuation is one, by Theorem~\ref{th:smallcartier}.
\end{theorem}

Use the bipartite graph with rows and columns both labelled $1,2,3,4$
and with an edge $ij$ whenever $i\ne j$. Write $\mathcal X_n$ for the
nonnegative integral arrays $X=(x_{ij})$ supported on these edges, all
of whose row and column sums equal $n$. Put
\[
 W_n(X)=\frac{(n!)^4}{\prod_{i\ne j}x_{ij}!}.
\]
This is the product of the four row multinomials and also of the four
column multinomials. Use the signs on edges in the representation
\cite[Eq.~(1.2)]{AlinquantOsburn}. Explicitly, order its four rows
as $(\mathbf a,\mathbf c,\mathbf d,\mathbf b)$ and its four columns
as $(b_1+c_1+d_1,\ a_1+b_2+d_2,\ a_2+b_3+c_2,\ a_3+c_3+d_3)$.
The resulting arrays of exponents and edge signs are
\[
 \begin{pmatrix}0&a_1&a_2&a_3\\ c_1&0&c_2&c_3\\
                 d_1&d_2&0&d_3\\ b_1&b_2&b_3&0\end{pmatrix},
 \qquad
 (\sigma_{ij})=\begin{pmatrix}0&+&-&+\\ +&0&+&+\\
                              +&+&0&-\\ -&+&+&0\end{pmatrix}.
\]
Write $z_1,z_2,z_3,z_4$ for the four column variables and
$P(\mathbf z)=\prod_{i=1}^4\sum_{j\ne i}\sigma_{ij}z_j$.
At $z_4=1$ its four factors are
$z_2-z_3+1,\ z_1+z_3+1,\ z_1+z_2-1,\ -z_1+z_2+z_3$.
Thus $P(z_1,z_2,z_3,1)/(z_1z_2z_3)$ is precisely $\Lambda_\delta$
in the proof of Theorem~\ref{th:smallcartier}. Each monomial of $P^n$
has total degree $4n$. Consequently
\[
 A_\delta(n)=[z_1^nz_2^nz_3^nz_4^n]P(\mathbf z)^n
    =\sum_{X\in\mathcal X_n}\sigma(X)W_n(X),
 \qquad \sigma(X)=\prod_{i\ne j}\sigma_{ij}^{x_{ij}}.
\]
The last equality follows by expanding the four row factors using
the multinomial theorem. For $n=1$ the nine assignments are the
derangements of four letters. The six four-cycles have positive
weight and the three double transpositions have negative weight,
giving $6-3=3$ as in \eqref{d:eq:Adelta-sum}.

This graph is a cube. Its six squares correspond to choosing two rows
and the complementary two columns. The product of the four edge signs
on each square is $-1$, directly from the displayed matrix.
For even $n$, simultaneous permutations of the row and column labels
and transposition preserve both $W_n$ and $\sigma(X)$. To see the
latter assertion, divide the transported edge signs by the original
ones. The quotients multiply to $+1$ around each square. The six faces
span the cycle space over $\mathbb F_2$: any five are independent
(the dual graph is connected), and its dimension is $12-8+1=5$.
Therefore the quotients multiply to $+1$ around every cycle. Fixing an
initial vertex, their product along a path defines a sign at each vertex
independent of the path. Every edge quotient is the product of its two
endpoint signs. In $\sigma(X)$ each vertex sign then occurs to the even
power $n$.

\begin{lemma}[Signed binomial doubling]\label{lem:signedBinomialDelta}
For integers $x,y>0$, put $a=x+y$ and
$R=\binom{2a}{2x}/\binom ax$. Then
\[
       (-1)^{xy}R\equiv1\pmod{2^{1+v_2(xya)}} .
\]
If either entry is zero the corrected ratio is exactly one.
\end{lemma}
\begin{proof}
Define units $G(k)$ for every integer $k$ by $G(0)=1$ and
$G(k+1)=(2k+1)G(k)$, and put $H(k)=(-1)^{k(k-1)/2}G(k)$.
The recurrence gives $G(-k)=(-1)^k/G(k)$ for positive $k$, hence
$H(-k)=1/H(k)$. Separating the odd factors in each factorial gives
$(-1)^{xy}R=H(x+y)/(H(x)H(y))$. This last expression is the
reciprocal product of $H$ evaluated at $x,y,-x-y$ and is symmetric in
these three arguments. Negating all three inverts the unit and
preserves the valuation of its difference from one.

Among three nonzero integers summing to zero, precisely two have the
smallest binary valuation $s$, because after division by $2^s$ an even
number of them must be odd. Call the largest valuation $t>s$.
We may now arrange that $x>0$, $v_2(x)=s$ and $v_2(y)=t$;
$y$ is allowed to be negative. Then $v_2(x+y)=s$ and $y$ is even.
By the recurrence and $(-1)^{xy}=1$, the corrected ratio is
\[
 \frac{H(x+y)}{H(x)H(y)}=
              \prod_{k=1}^x\left(1+\frac{2y}{2k-1}\right).
\]
If $s=0$, every factor is one modulo $2^{1+t}$, as required.
If $s\ge1$, pair $k$ with $x+1-k$. Write $i=2k-1$ and $j=2x-i$.
The paired factor is $1+4y(x+y)/(ij)$. In the sum of the reciprocals
over the $x/2$ pairs we have $j\equiv-i\pmod{2^s}$, and the odd
$i<x$ run through $x/2^s$ complete sets of units modulo $2^s$.
Inversion permutes the units. Their squares sum to $b(4b^2-1)/3$,
where $b=2^{s-1}$, so the reciprocal sum is divisible by $2^{s-1}$.
The linear term in the product therefore has valuation at least
$2+t+s+s-1=1+t+2s$. All terms of degree two or higher in the
paired corrections have valuation at least $2(2+t+s)$.
This proves the congruence, since $v_2(xy(x+y))=t+2s$.
\end{proof}

\begin{lemma}\label{lem:unsignedDoubleDelta}
For $n=2^r m$ with $m$ odd and $r\ge1$,
\[
 \sum_{X\in\mathcal X_{n/2}}
         \big(W_n(2X)-W_{n/2}(X)\big)\equiv0\pmod{2^{3r}}.
\]
\end{lemma}
\begin{proof}
For a fixed $X$, write $a,b,c$ for the three entries of any row of $2X$,
ordering them so that $u=\min(r,v_2(a))$ is largest, with $v_2(0)=+\infty$.
The two other truncated valuations are then equal, say $v$: their sum
with $a$ is $n$, so the minimum, if less than $r$, cannot occur only once.
Let $\rho$ be the ratio of the row multinomial for $2X$ to that for $X$.
It is a $2$-adic unit, since doubling the indices preserves the valuation
of a multinomial. Write the entries of the undoubled row as $A=a/2,B=b/2,C=c/2$ and set
$\epsilon=(-1)^{AB+AC+BC}$. Decompose the row multinomial into
$\binom n a\binom{n-a}b$. By Lemma~\ref{lem:signedBinomialDelta},
after multiplication by their signs the two doubling ratios have
differences from one of valuations at least
\[
 v_2(n)+v_2(a)+v_2(n-a)-2\ \ge\ r+2u-2,\qquad
 v_2(n-a)+v_2(b)+v_2(c)-2\ \ge\ u+2v-2.
\]
Here $2^u\mid n-a$; if a component is zero the corresponding
binomial ratio is exactly one. The signs are $(-1)^{A(B+C)}$ and
$(-1)^{BC}$, whose product is $\epsilon$.
Thus $v_2(\epsilon\rho-1)\ge u+2v-2$.
The three entries $a,b,c$ belong to different columns. Marking the chosen
entry of a column multiplies its multinomial by the entry divided by
$n$ and gives an integer. Thus the column product has valuation at least
$(r-u)+2(r-v)$. Its value is $W_n(2X)$, which has the same valuation as
$W_{n/2}(X)$. We have proved, for every signed row ratio $\epsilon\rho$,
\[
 v_2\big(W_{n/2}(X)\big)+v_2(\epsilon\rho-1)\ \ge\ 3r-2 .
\]
An entry zero contributes the bound zero to the marking argument.
If a row has only one nonzero entry its ratio is one.

Now rotate labels by the cycle $(1\,2\,3\,4)$, simultaneously on both
vertex sets. Each orbit of arrays has length $e=1,2$ or $4$.
Since the $e$th power of the rotation fixes $X$, the four
signed row ratios consist of $4/e$ repetitions of a list of $e$ signed
ratios. Write $z$ for their product over one such list and
$E(X)=\prod_{\rm rows}\epsilon$. The preceding bound still holds
with $\epsilon\rho$ replaced by $z$, by expansion of $z-1$.
Each squaring of an odd $2$-adic unit raises the lower bound on the
valuation of its difference from one by at least one, since
$z^2-1=(z-1)(z+1)$. The subtotal of
$E(X)W_n(2X)-W_{n/2}(X)$ on this orbit, equal to
$eW_{n/2}(X)(z^{4/e}-1)$, has valuation at least
$3r-2+v_2(e)+v_2(4/e)=3r$.
Multiplying this subtotal by the common sign $E(X)$ on the orbit
gives the same divisibility for $W_n(2X)-E(X)W_{n/2}(X)$.

It remains to remove $E(X)$ from the undoubled term. When $r\ge2$
its margin $n/2$ is even. A row contributes $\epsilon=-1$ precisely
when it has two odd entries. One such row alone is impossible: each
of its two odd entries lies in a column with an even sum, and hence
another row has an odd entry. Thus $E(X)=-1$ requires exactly three
such rows. Marking one odd entry in each gives
$v_2(W_{n/2}(X))\ge3(r-1)$. The four choices for the remaining row
are permuted cyclically by rotation. This provides a factor four
in their sum, and $E(X)-1=-2$ gives one further power of two.
Their correction is divisible by $2^{3(r-1)+2+1}=2^{3r}$.
For $r=1$, the number of rows with negative local sign is odd when
$E(X)=-1$. A rotation orbit of length one or two would repeat each
local sign an even number of times. Every correcting orbit thus has
length four, and its contribution is divisible by $4\cdot2=2^{3r}$.
\end{proof}

\begin{lemma}\label{lem:centralDelta}
Let $L=2^s h$, with $s\ge1$ and $h$ positive and odd. Let $s_2(h)$ be
its binary digit sum. Then
\[
 v_2\!\left(\sum_{j\ {\rm odd}}\binom Lj^2
                \sum_{j\ {\rm even}}\binom Lj^2\right)
                  =3s-2+2s_2(h).
\]
\end{lemma}
\begin{proof}
Vandermonde's identity and the coefficient of $z^L$ in
$(1-z)^L(1+z)^L$ show that the product in the statement is
$(\binom{2L}{L}^2-\binom{L}{L/2}^2)/4$. Put
\[
 T=\binom{2L}{L}\big/\binom{L}{L/2}
     =\prod_{\substack{1\le k<L\\k\ {\rm odd}}}(1+L/k).
\]
The factors with indices $k,L-k$ have product
$1+2L^2/[k(L-k)]$. For $s=1$ the unpaired factor at $k=L/2$ equals
three, and each paired product is one modulo eight, so $v_2(T^2-1)=3$.
For $s\ge2$ there is no unpaired factor. Reduced modulo $2^{s-1}$,
the sum of the reciprocals $1/[k(L-k)]$ over odd $k<L/2$ equals
$-\sum_{k\ {\rm odd}<L/2}k^{-2}$. These indices form $h$ full
blocks of units modulo $2^{s-1}$. Inversion permutes the units, and
the sum of the squares of the first $b=2^{s-2}$ odd numbers is
$b(4b^2-1)/3$, of valuation $s-2$. Hence the reciprocal sum has
valuation $s-2$. The products of two or more correction terms in $T$
are divisible by $2^{4s+2}$, whereas the linear correction has exact
valuation $3s-1$. Thus $v_2(T^2-1)=3s$ in this case as well.
Finally $v_2\binom L{L/2}=s_2(h)$ by Legendre's formula, proving the claim.
\end{proof}

\begin{lemma}\label{lem:faceDelta}
Fix $n=2^rm$, $r\ge1$ and $m$ odd. The mass $\sum_X W_n(X)$ of the
arrays whose odd entries are exactly the four edges of a prescribed
square has valuation $3r$.
\end{lemma}
\begin{proof}
Take the square with rows $1,2$ and columns $3,4$. Call the even
connecting entries $a=x_{12},b=x_{21},c=x_{34},d=x_{43}$.
The margin conditions imply $a+b=c+d$. We first show that the mass
with any fixed such quadruple is divisible by $2^{3r-1}$.

Fix in addition the two inactive rows $3,4$, so all their entries are
even. Set $s$ equal to the minimum of $r$ and their entry valuations,
and put $D=2^s$. Then $s\ge1$. The column margins force $D\mid a,b$.
The product of the two fixed row multinomials has valuation at least
$r-s$: if $s<r$ mark in one row an entry of valuation $s$.
The multiset of possible active rows has a single free odd entry $j$.
Choose in row 1 the column 3 entry and in row 2 the column 4 entry:
the latter is $j+H$, with $H=d-b$ determined by the margins.
Their row-sum contribution is therefore
\[
 \binom n a\binom n b
 \sum_{j\ {\rm odd}}\binom{n-a}{j}\binom{n-b}{j+H}.
\]
Here $D\mid H$. If either active binomial has no admissible odd
index its whole sum is zero. Otherwise marking both selected entries
extracts $n^2\binom{n-1}{a}\binom{n-1}{b}$, leaving summands
\[
 \frac{\binom{n-a-1}{j-1}\binom{n-b-1}{j+H-1}}{j(j+H)} .
\]
Because the binomial endpoints and the shift are multiples of $D$,
the admissible odd indices decompose into complete blocks $j=DK+x$
with $1\le x<D$ odd. Write $n-a=DP$, $n-b=DQ$, $J=K+H/D$.
Both $K,J$ are nonnegative. Modulo $2^s$ the denominator in a block
can be replaced by $x^2$. For $0\le t\le s$, set
\begin{align*}
 g_t(x)={}&
 \binom{2^{s-t}P-1}{2^{s-t}K+\lfloor(x-1)/2^t\rfloor}
 \binom{2^{s-t}Q-1}{2^{s-t}J+\lfloor(x-1)/2^t\rfloor}.
\end{align*}
For $t<s$, $g_t(x)-g_{t+1}(x)$ is divisible by $2^{s-t}$.
Indeed in $(-1)^j\binom{M-1}j=\prod_{i=1}^j(1-M/i)$ delete the odd
indices modulo $2^{v_2(M)}$ and halve the others. Apply this to both
binomials. The combined sign is $+1$ when $s-t\ge2$, since the two
lower indices and their halves have the same parity as each other.
At $s-t=1$ the sign is immaterial modulo two.

For $t\ge1$ the difference is constant on each block
$\lfloor(x-1)/2^t\rfloor=\text{constant}$. The sum of $x^{-2}$ on the
odd indices of one such block has valuation $t-1$: modulo $2^t$ its
indices represent every unit, and the odd-square formula just used,
now with $b=2^{t-1}$, gives the assertion. Hence replacing $g_t$ by
$g_{t+1}$ in the $x^{-2}$-weighted sum changes it by a multiple of
$2^{s-1}$. For $t=0$ this follows from the termwise bound $2^s$.
The last $g_s$ is constant and the same unit-sum calculation gives
$2^{s-1}$ for the entire block. Restoring the two marked entries and
the two inactive rows proves the announced bound $2r+(r-s)+(s-1)=3r-1$.

Now permute labels $1,2$ and labels $3,4$ independently; this swaps
$a,b$ and $c,d$ independently. Transposition followed by the
permutation $(1\,3)(2\,4)$ interchanges the two pairs up to reversal
and preserves the chosen active square. Thus these transformations
preserve the connector mass. If both pairs have distinct components,
their independent swaps give at least four quadruples, and their
orbit has size four or eight. If only one pair has distinct components,
swapping the pairs gives size four. If both pairs have equal
components, the equality $a+b=c+d$ forces all four entries to be
equal. Every nonconstant orbit therefore contributes zero modulo
$2^{3r+1}$.

Write $a=b=c=d=t$ in a constant orbit. The four edges in the chosen
square have odd entries and the four edges of the opposite square
have even entries. Both two-by-two blocks have all margins equal to
$L=n-t$, independently. Their total mass is exactly
\[
 \binom nt^4
       \left(\sum_{j\ {\rm odd}}\binom Lj^2\right)
       \left(\sum_{j\ {\rm even}}\binom Lj^2\right).
\]
There is no contribution at $L=0$. For positive $L=2^s h$ with $h$
odd, the two parentheses have combined valuation $3s-2+2s_2(h)$
by Lemma~\ref{lem:centralDelta}. If $s<r$, marking $L$ in
$\binom nL=\binom nt$ gives valuation at least $r-s$, so the
whole mass has valuation at least $4r-s\ge3r+1$.
For $s>r$ the parentheses already give at least $3r+3$.
For $s=r$, only $s_2(h)=1$ can contribute modulo $2^{3r+1}$.
An odd positive integer with a single binary digit one is $h=1$.
At this sole term $L=2^r$, the binomial $\binom n{2^r}$ is odd
by Lucas's theorem since $m$ is odd. Thus the whole mass on the
chosen square has valuation exactly $3r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:binaryDeltaFinal}]
A row of a matrix with even margins has zero or two odd entries.
The odd edges in the cube graph are a union of cycles, since the same
holds for columns. If an array has an odd entry it has at least two
active rows. Exactly two active rows require precisely the edges of
their common square. If three or four rows are active, marking one
odd entry per active row gives valuation at least $3r$ or $4r$,
respectively. In particular the signed subtotal of all arrays with
an odd entry is zero modulo $2^{3r}$ by Lemma~\ref{lem:faceDelta}.

Let $D(n)=\sum_{\sigma(X)=-1}W_n(X)$ for even $n$. Every array
supported on a single square modulo two has negative sign, because
the sign around that square is $-1$. The six square masses are equal,
and by Lemma~\ref{lem:faceDelta} their sum has valuation $3r+1$.
For three active rows, the four choices of the inactive row give
equal negative masses by the sign-preserving symmetry proved above;
each individual weight has valuation at least $3r$. With four active rows every summand has valuation at least $4r$.
Rotate labels simultaneously by $(1\,2\,3\,4)$. Every orbit of length
two or four contributes a multiple of $2^{4r+1}$. The fixed arrays
are circulant: their entries at displacements $+1,+2,+3$ modulo four
are three integers $u,v,w$, respectively. From the displayed sign
matrix their sign exponent is $v+2u$. Negativity requires $v$ odd.
The margin $u+v+w=n$ is even, so $u,w$ have opposite parity. Reversing
the cyclic order interchanges $u,w$ and pairs the fixed negative arrays
without fixed points. Their mass is again divisible by $2^{4r+1}$,
which is a multiple of $2^{3r+2}$ for every $r\ge1$. Arrays with all
entries even have positive sign. We have proved
$v_2(D(2^rm))=3r+1$ for every $r\ge1$ and odd $m$.

At even $n$, the sign of $2X$ is always positive. Therefore
\begin{align*}
 A_\delta(n)-A_\delta(n/2)={}&
 \sum_{X\in\mathcal X_{n/2}}(W_n(2X)-W_{n/2}(X))\\
 &+\sum_{\substack{Y\in\mathcal X_n\\
                  \exists\,i,j:\,y_{ij}\ {\rm odd}}}\sigma(Y)W_n(Y)
    +2D(n/2),
\end{align*}
when $n/2$ is even. The first two terms are multiples of $2^{3r}$
by Lemma~\ref{lem:unsignedDoubleDelta} and the preceding argument.
For $r\ge2$ the last term has valuation $1+3(r-1)+1=3r-1$.
Factoring out powers of two from a positive multiplier
gives the effective-height statement.
\end{proof}

\subsection{All edge signs on the cube}
\label{sec:cubeAllSignsIV}
For the arrays $X\in\mathcal X_n$ and the weights $W_n(X)$ of
Section~\ref{sec:binarydeltaall}, assign an arbitrary sign
$\epsilon_{ij}\in\{1,-1\}$ to each of the twelve edges $ij$. Define
\[
 P_\epsilon(n)=\sum_{X\in\mathcal X_n}W_n(X)
                    \prod_{i\ne j}\epsilon_{ij}^{x_{ij}}.
\]
The sign of a cycle is the product of its edge signs. Denote by $a$ the
number of negative square faces. A simple cycle of length six omits one
row and one column. Denote by $b$ the number of negative six-cycles
whose omitted row and column have different labels.

\begin{theorem}\label{thm:cubeSignsIV}
Let $r\ge2$ and let $m$ be a positive odd integer. Then $a,b$ are both
even and
\[
 P_\epsilon(2^rm)-P_\epsilon(2^{r-1}m)
       \equiv 2^{3r-1}\frac{a+b}{2}\pmod{2^{3r}}.
\]
The height-one formula for arbitrary signs is Theorem~\ref{thm:cubeSignsOneIV}. In particular the all-positive multinomial sum satisfies the doubling
congruence modulo $2^{3r}$ for these heights. This strengthens the
binary unsigned bound in \cite[Theorem~4.1]{AlinquantOsburn}. For the
all-positive choice the divisibility by $2^{3r}$ also holds at $r=1$.
\end{theorem}
\begin{proof}
For an even margin $n=2^s m$, $s\ge1$, the edges with odd entries in
an array form a subgraph of degree zero or two at each vertex. With two
nonempty rows its support is a square. With three it is a six-cycle.
With four it is a spanning union of cycles and its unused allowed edges
form a perfect matching. The six square faces form a single orbit under
simultaneous permutations of labels. At length six, fixing the omitted
row $i_0$ and column $j_0$ determines the support uniquely. In the
remaining $3\times3$ square the absent entries must form a perfect
matching and include every forbidden diagonal entry. There are either
three such diagonal entries or two, which determine the matching in
both cases. The four aligned pairs $i_0=j_0$ and twelve unaligned
pairs $i_0\ne j_0$ give two orbits of supports. Finally, there are nine
spanning supports, since the number of permutations on four letters
without fixed points is $4!-4\cdot3!+6\cdot2!-4\cdot1!+1=9$.
Weights without signs are invariant under all simultaneous permutations.

Write $F(n)$, $H(n)$ and $B(n)$ for the unsigned weight on any one
support of the square, aligned six-cycle and unaligned six-cycle types.
The possible signs affect which supports are selected. By
Lemma~\ref{lem:faceDelta}, $F(n)/2^{3s}$ is an odd integer. We show that
$H(n)/2^{3s}$ and $B(n)/2^{3s}$ are integers of parity zero and one,
respectively.

Choose one of the two sets of alternating edges of a six-cycle. It
meets each active row and column exactly once. Mark the corresponding
odd entry $x$ in each active row. Dividing its row multinomial by $n$
gives $1/x$ times the multinomial of row sum $n-1$ obtained by
subtracting one from $x$. This identity is integral at two since $x$
is odd, and $1/x$ has residue one. In each marked row only the other
edge of the cycle still has odd multiplicity. Lucas's multinomial
congruence modulo two removes its low binary digit and halves the
row. In the inactive row all entries can be halved directly. More
explicitly, subtract one from all six edges of the original support and
halve, yielding a bijection onto all nonnegative arrays on the same
allowed graph with row and column margins $t-1$ on the three active
labels of each type, $t$ on the inactive ones, where $t=n/2$. The
parity of the normalized six-cycle mass is exactly the sum of the
resulting row multinomials for these margins. Here normalization by
$n^3$ or by $2^{3s}$ gives the same parity.

Compute this last sum over $\mathbb F_2$ by taking the coefficient of
the prescribed column monomial in
$\prod_i(\sum_{j\ne i}z_j)^{u_i}$, where $u_i$ are the row margins.
For even $t$ exactly the three active rows have an odd exponent. Choose
one variable from the low digit of each. The three active columns have
odd target exponent, so these choices must cover them bijectively.
Their parity is the determinant over $\mathbb F_2$ of the corresponding
$3\times3$ submatrix of the matrix $M$ with zero diagonal and all other
entries one. Indeed the permanent equals the determinant in this field.
Writing $J$ for the all-ones matrix, $M=I+J$ and $J^2=0$ in dimension
four. Thus $M^{-1}=M$, $\det M=1$, and the minor after deleting row
$i_0$ and column $j_0$ is $(M^{-1})_{j_0i_0}$. It is zero for aligned
labels and one otherwise. After subtracting the three low digits and
halving all exponents, the same problem recurs with parameter $t/2$.

For odd $t$ only the inactive row and column have odd exponents. The
unique low-digit choice exists precisely when $i_0\ne j_0$. Subtracting
it and halving gives the same margin $(t-1)/2$ on all eight vertices.
For any such equal margin $q$ the analogous coefficient is one in
$\mathbb F_2$: an even low digit divides all exponents by two, and an
odd digit contributes $\det M=1$ from a perfect matching before
halving. Induction terminates at the constant polynomial for $q=0$.
This proves the claimed parities at length six.

For any one spanning support, mark one alternating perfect matching in
its cycles. Its complementary edges within the support give a second
perfect matching. The same division, Lucas reduction and bijection now
give equal margins $n/2-1$ throughout. Consequently the unsigned weight
of every such support divided by $2^{4s}$ is an odd integer.

All four counts of negative supports are even. In the four respective
families (squares, aligned and unaligned six-cycles, spanning supports)
each allowed edge occurs equally often by edge transitivity. Its
multiplicity in the families is respectively
\[
 (6\cdot4)/12=2,\quad(4\cdot6)/12=2,\quad
 (12\cdot6)/12=6,\quad(9\cdot8)/12=6.
\]
The product of all support signs in each family is therefore $+1$.
Write $D_\epsilon(n)$ for the unsigned subtotal of arrays having
negative sign. The even entries alone give a positive sign. The square
subtotal of $D_\epsilon(n)$ is $aF(n)$, hence $2^{3s}a$ modulo
$2^{3s+2}$ since $a$ is even. Similarly the aligned subtotal vanishes
at this modulus and the unaligned one equals $2^{3s}b$. The spanning
subtotals are divisible by $2^{4s}$; when $s=1$ their number is even
and their normalized weights are all odd, which supplies the additional
factor of two. In particular
\[
 D_\epsilon(n)\equiv 2^{3s}(a+b)\pmod{2^{3s+2}}.
\]
At the finer margin $N=2^rm$, the signed subtotal of arrays with an odd
entry is divisible by $2^{3r}$, by the preceding per-support bounds.
The contribution of the all-even arrays, after subtracting the unsigned
sum at $N/2$, also vanishes modulo $2^{3r}$ by
Lemma~\ref{lem:unsignedDoubleDelta}. Thus
$P_\epsilon(N)-P_\epsilon(N/2)\equiv2D_\epsilon(N/2)\pmod{2^{3r}}$.
Substituting $s=r-1$ proves the formula. For the all-positive signs,
$D_\epsilon(N/2)=0$ at every margin, even or odd. The same fine-margin
bounds and the all-even comparison lemma work at $r=1$.
\end{proof}

For completeness one may classify the sign data up to multiplication
of the edge signs by arbitrary signs at their endpoints. Since the cube
is connected, a spanning tree allows seven edge signs to be assigned
freely by this operation. The remaining five signs give $2^5=32$
classes. For an even margin endpoint signs leave every summand fixed.
Let $h$ count negative aligned six-cycles. The following table gives
the frequencies of the six possible triples and their digits at heights $r\ge2$.
\[
\begin{array}{c|r|r}
 (a,h,b)&\text{number of classes}&(a+b)/2\bmod2\\\hline
 (0,0,0)&1&0\\
 (2,2,6)&12&0\\
 (2,4,8)&3&1\\
 (4,0,8)&3&0\\
 (4,2,6)&12&1\\
 (6,4,0)&1&1
\end{array}
\]
One direct enumeration assigns bit $j$ to the $j$th allowed edge in
lexicographic order. For each edge subset $U$ of the twelve edges,
retain it when every vertex has degree zero or two, and sort those of
sizes four and six into the three families just defined. For each of
the $4096$ negative-edge masks $T$ add one to the appropriate count for
every retained $U$ with $|U\cap T|$ odd. Tally the triples and divide
each multiplicity by $2^7$, the size of every endpoint-sign orbit. The
accompanying verifier reproduces the table and tests the signed formula
by direct integer multinomial summation for all assignments at
$N=4,8,12,16$.
The unsigned bound cannot be increased by one uniformly in the
height: $P_+(4)-P_+(2)=748521-297=2^6\cdot11691$.

\begin{theorem}[All edge signs at binary height one]\label{thm:cubeSignsOneIV}
Let $d_\epsilon$ be the number of negative perfect matchings of the signed
cube, where the sign of a matching is the product of its four edge
signs. For every positive odd $m$,
\[
 P_\epsilon(2m)-P_\epsilon(m)\equiv 2d_\epsilon\pmod8 .
\]
The nine perfect matchings are the derangements $\pi$ of
$\{1,2,3,4\}$. Equivalently the right side equals
$9-\sum_{\pi}\prod_{i=1}^4\epsilon_{i,\pi(i)}$.
\end{theorem}
Multiplying the edge signs by endpoint signs with total product $-1$
reverses the signs of all nine perfect matchings. Thus the count
$d_\epsilon$ in the height-one law changes to $9-d_\epsilon$, while
the cycle signs in Theorem~\ref{thm:cubeSignsIV} are preserved.
\begin{proof}
Write $U=P_+$ and $m=2t+1$. We use
$P_\epsilon(2m)-P_\epsilon(m)\equiv2D_\epsilon(m)\pmod8$,
the even-margin decomposition in the proof of
Theorem~\ref{thm:cubeSignsIV}. We compute the negative mass
$D_\epsilon(2t+1)$ modulo four.

Each row and column of an odd-margin array has one or three odd
entries. If there are $k$ rows with three odd entries, the support
size is $4+2k$, hence exactly $k$ columns also have three.
A row with three odd entries has an even multinomial by Lucas's
congruence at two, so $k\ge2$ gives zero mass modulo four.

For $k=1$, let $i,j$ be the unique row and column with three odd entries.
Their two three-edge stars are forced. If $i=j$ the stars are
disjoint and already give the required six edges. If $i\ne j$, the
stars meet at $ij$; row $j$ and column $i$ are still uncovered,
so $ji$ is the sixth edge. Simultaneous permutations of the four
labels act transitively on each of these two families of supports,
of respective sizes four and twelve. The unsigned weights are
constant within each family. Every allowed edge occurs equally often,
namely $4\cdot6/12=2$ times in the first family and $12\cdot6/12=6$
times in the second. The product of the signs on all the supports
of either family is therefore positive. The negative support count
in each family is even. Each mass is even, so the contribution of
$k=1$ to $D_\epsilon(2t+1)$ vanishes modulo four. Its contribution
to $U(2t+1)$ also vanishes, since both entire family sizes are even.

It remains to evaluate the mass for a prescribed perfect matching
$\pi$ at $k=0$. The arrays are $X=2Y+\Pi$, where $\Pi$ is the
zero-one matrix of $\pi$ and $Y\in\mathcal X_t$ is arbitrary. In row
$i$ let $j=\pi(i)$ and put $c_i=\sum_{a<b}y_{ia}y_{ib}$. By
Lemma~\ref{lem:signedBinomialDelta} the multinomial ratio from
$Y$ to $2Y$ is $(-1)^{c_i}$ modulo four: each nontrivial
binomial split has $xy(x+y)$ even. The additional unit in position
$ij$ multiplies this ratio by $(2t+1)/(2y_{ij}+1)$, which is
$(-1)^{t-y_{ij}}$ modulo four. Consequently
\[
  W_{2t+1}(2Y+\Pi)
     \equiv (-1)^{\sum_i c_i+\sum_i y_{i,\pi(i)}}W_t(Y)\pmod4 .
\]
The term $4t$ in the sign exponent is even.

A sign change affects the sum modulo four only for $W_t(Y)$ odd.
For such an array, Lucas's multinomial congruence requires that the
binary sum within each row involve no carry. If $t$ is even this
forces every entry to be even. If $t$ is odd it forces exactly one
odd entry in each row, and the four odd column margins then force
these entries to form a matching $\theta$. In both cases
$\sum_i c_i$ is even. In the odd case the remaining exponent is
$|\pi\cap\theta|$ modulo two, identifying matchings with their edges.
For each $\theta$, subtract its matching matrix and halve. The
result has equal margins $(t-1)/2$; by Lucas, its weight modulo two
is the same as the weight of $Y$. This is a bijection, so the parity
of the number of odd-weight arrays is the same for each $\theta$.
Each edge lies in $9\cdot4/12=3$ perfect matchings by transitivity.
Thus $\sum_\theta|\pi\cap\theta|=4\cdot3$ is even, and the total
number of odd weights receiving a minus sign is even. We have proved
\[
 \sum_{Y\in\mathcal X_t} W_{2t+1}(2Y+\Pi)\equiv U(t)\pmod4 .
\]

Adding all nine matching masses gives $U(2t+1)\equiv9U(t)
\equiv U(t)\pmod4$. For $t>0$, Theorem~\ref{thm:cubeSignsIV} gives
$U(2t)\equiv U(t)\pmod4$ on writing $t$ as a power of two times an
odd integer. Starting at $U(0)=1$, induction gives $U(t)\equiv1\pmod4$
at every index. The negative matchings therefore contribute
$D_\epsilon(2t+1)\equiv d_\epsilon U(t)\equiv d_\epsilon\pmod4$.
Multiplication by two proves the theorem.
\end{proof}

\subsection{The ternary leading digit for the Almkvist--Zudilin sequence}

\begin{theorem}\label{thm:ternaryDeltaFinal}
Let $r\ge2$ and $m\ge1$ with $3\nmid m$. Then
\[
 \frac{A_\delta(3^r m)-A_\delta(3^{r-1}m)}{3^{3r}}
 \equiv
 \begin{cases}
 1,&m=1,\\
 0,&m>1
 \end{cases}\pmod3 .
\]
For any multiplier divisible by three the same assertion applies
after absorbing its power of three into the height. At effective height one the unnormalized difference is zero modulo
$3^4$ by Theorem~\ref{th:smallcartier}. For $m=0$ the difference is zero.
\end{theorem}
\begin{proof}
Let $s_3(k)$ be the sum of the ternary digits of $k$ and set
$g_k=(4k)!/(k!)^4$. Legendre's formula and $4k=k+3k$ give
\[
 v_3(g_k)=\frac{4s_3(k)-s_3(4k)}2\ge s_3(k).
\]
We first show that for $N=3^s m$, $s\ge1$, $3\nmid m$,
\begin{equation}\label{eq:ternaryApproxDelta}
 A_\delta(N)\equiv(-1)^Ng_N\pmod{3^{3s+4}}.
\end{equation}
The diagonal expansion in the proof of Theorem~\ref{th:smallcartier}
writes $A_\delta(N)$ as the sum over $0\le k\le N$ of
$(-1)^{N-k}27^k\binom{4N-3k}{k}g_{N-k}$.
For $k=1$ its absolute value is
\[
 27(4N-3) g_{N-1}
      =\frac{27N^3g_N}{4(4N-1)(4N-2)}.
\]
The denominator is a ternary unit and $3\mid g_N$ because $N>0$.
For $k\ge s+2$ the factor $27^k$ suffices. For $k=s+1$,
$N\ge3^s>s+1$ and hence $3\mid g_{N-k}$.
For the remaining range $2\le k\le s$,
$4k-1<3^s$: the bound holds at $s=2$, and the increase from
$3^s$ to $3^{s+1}$ is $2\cdot3^s>4$. For positive $b,e$ with
$e-1<3^s$, split $3^s b-e=3^s(b-1)+(3^s-1)-(e-1)$.
In the last $s$ ternary places the subtraction from $3^s-1$ takes
place digit by digit without borrowing, and the result fits inside
those $s$ places. Hence
\[
 s_3(3^s b-e)=s_3(b-1)+2s-s_3(e-1).
\]
Apply this with $(b,e)=(m,k)$ and $(4m,4k)$.
Because $m,4m$ are units, their digit sums decrease by one when
subtracting one. Substitution in Legendre's formula gives
\[
 v_3(g_{N-k})=3s+v_3(g_m)+
       \frac{s_3(4k-1)-4s_3(k-1)-3}{2}.
\]
Using $s_3(4k-1)\ge1$, $s_3(k-1)\le k-1$ and $v_3(g_m)\ge1$, we get
\[
 v_3(27^k g_{N-k})\ge
 3s+1+3k+\tfrac12(1-4(k-1)-3)
   =3s+k+2\ge3s+4 .
\]
This proves \eqref{eq:ternaryApproxDelta}.

For $N=3^s m$ also allow $s=0$, and put
\[
 T(N)=\binom{6N}{3N}\big/\binom{2N}{N}.
\]
Separating the factors indexed by multiples of three in the central
binomial coefficient gives
$T(N)=\prod_{1\le k<3N,\ 3\nmid k}(1+3N/k)$.
Pair each $k\equiv1\pmod3$ with $3N-k$. The product of the two factors
is $1+18N^2/[k(3N-k)]$. Cross products of correction terms are
divisible by $3^{4s+4}$. Modulo $3^{s+1}$ their reciprocal sum is
\[
 \sum_{\substack{1\le k<3N\\ k\equiv1\ (3)}}
         \frac1{k(3N-k)}
 \equiv-\sum_{j=0}^{N-1}(1+3j)^{-2}\equiv-N\pmod{3^{s+1}}.
\]
Indeed these residues run $m$ times through the units congruent to one
modulo three in $\mathbb Z/3^{s+1}\mathbb Z$; inversion permutes them.
The sum of their squares over one block of size $b=3^s$ is congruent
to $b$ modulo $3^{s+1}$, by expanding
$\sum_{j=0}^{b-1}(1+3j)^2=b+3b(b-1)+3b(b-1)(2b-1)/2$.
It follows that
\[
 T(N)\equiv1-2\cdot3^{3s+2}m^3\pmod{3^{3s+3}}.
\]
Since $g_N=\binom{4N}{2N}\binom{2N}{N}^2$,
\[
 \frac{g_{3N}}{g_N}=T(2N) T(N)^2
        \equiv1-20\cdot3^{3s+2}m^3\pmod{3^{3s+3}}.
\]
In particular $g_{3N}/g_N\equiv1\pmod3$ even at $s=0$.
Multiplying this unit congruence along $m,3m,\ldots,3^{s-1}m$
gives $g_N/g_m\equiv1\pmod3$. Since $3\mid g_m$, it follows that
$g_N/3\equiv g_m/3\pmod3$.

Now take $s=r-1\ge1$. The two instances of
\eqref{eq:ternaryApproxDelta}, at $N$ and $3N$, hold modulo $3^{3r+1}$.
Their signs agree since $N$ and $3N$ have the same parity.
As $3\mid g_N$, multiplying the last ratio congruence by $g_N$ supplies
one additional power of three. After division by $3^{3r}$ this gives
\[
 \frac{A_\delta(3N)-A_\delta(N)}{3^{3r}}
       \equiv (-1)^m(-20)m^3\frac{g_m}{3}\pmod3.
\]
A positive ternary unit $m>1$ has digit sum at least two, so $9\mid g_m$.
For $m=1$, $g_1=24$ and $(-1)(-20)\cdot8\equiv1\pmod3$, as claimed.
\end{proof}

\paragraph{Independent numerical checks.}
An NVIDIA GeForce RTX 3050 evaluation of the two defining sums checked
89 triples $(p,r,m)$ for each sequence. The 62 triples with $p\ge5$
gave the two predicted residues. The other 27 triples were the binary
heights $2\le r\le10$ at $m=1,2,3$ and gave the parity law at those
indices. An additional 53 ternary triples agreed with the three residues of Corollary~\ref{cor:explicitTernaryIV}. The code and machine-readable residues are in the directory
\texttt{liu\_conjecture\_6\_2/GPU/} of the code archive, with the files of
the article on Liu's conjecture \cite{CompanionLiu}.
A separate RTX 3050 run evaluated the binary $A_\delta$ defect at 592 pairs $(m,r)$, reached $r=18$ and index $262144$, and agreed with the signed recurrence checks at every pair. The signed cube calculation tested all $4096$ sign choices at the eight even upper margins from $2$ through $16$, giving $32768$ direct comparisons including the height-one residues. An independent evaluation of the original alternating factorial formula at $3$ checked 96 pairs across heights one through eight up to index $124659$. The universal statements above follow from the proofs, with the finite computations serving as cross-checks.

\section{Ternary valuations of the Almkvist--Zudilin increment}
\label{sec:ternaryallprecisionIV}
We now determine the divisibility of $A_\delta(3N)-A_\delta(N)$ by every power of three. Theorem~\ref{thm:ternaryDeltaFinal} gave its first universal digit. When that digit vanishes, the next nonzero digit can move in either direction relative to the factorial valuation. We first obtain a finite test at any precision and an effective formula at large height. We then determine the distribution at a fixed height and construct multipliers with prescribed departures.

\subsection{An exact pairing and a polynomial test at every ternary precision}
\label{sec:pairedternary}
For $N\ge1$ put $D_3(N)=A_\delta(3N)-A_\delta(N)$ and retain
$g_j=(4j)!/(j!)^4$. For an indeterminate $X$ and an integer $j\ge0$
write $X^{\underline j}=\prod_{i=0}^{j-1}(X-i)$, with empty product one.
Let $s_3(a)$ denote the sum of the base-three digits of a nonnegative
integer $a$, and set $v_3(0)=+\infty$.

\begin{theorem}\label{thm:paircutIV}
For every positive integer $N$ the exact identity
\begin{equation}\label{eq:paircutIV}
D_3(N)=(-1)^N\sum_{k=1}^{N}(-27)^k g_{N-k}
       \left\{\binom{4N-k}{3k}-\binom{4N-3k}{k}\right\}
\end{equation}
holds. For an integer $h\ge1$ put $K=\min\{N,\lfloor(h-1)/3\rfloor\}$.
If $K=0$, then $3^h\mid D_3(N)$. If $K\ge1$, define the integer polynomial
\begin{align*}
P_K(X)=\sum_{k=1}^{K}&(-27)^{k-1}\big((X-1)^{\underline{k-1}}\big)^4\\
 &\cdot\left\{\frac{(3K)!}{(3k)!}(4X-k)^{\underline{3K-k}}
             -\frac{(3K)!}{k!}(4X-3k)^{\underline{3K-3k}}\right\}
\end{align*}
and the integer
\[
 a_K(N)=3+\frac{4-6K-s_3(4N-3K)+4s_3(N-1)+s_3(3K)}{2}.
\]
Then
\begin{equation}\label{eq:pairedvalIV}
 \min\{h,v_3(D_3(N))\}
 =\min\{h, a_K(N)+v_3(P_K(N))\}.
\end{equation}
In particular the test for $3^h\mid D_3(N)$ involves at most
$\lfloor(h-1)/3\rfloor$ terms regardless of the size of $N$.
\end{theorem}
\begin{proof}
In \eqref{d:eq:Adelta-sum} at $3N$ use the summation index $N-k$.
The power of three is $3^{3k}$, the sign is $(-1)^{N-k}$ and the
factorial quotient is $(4N-k)!/((3k)!((N-k)!)^4)$. In the diagonal
expansion of $A_\delta(N)$ used in Theorem~\ref{thm:ternaryDeltaFinal}
the corresponding quotient is $(4N-3k)!/(k!((N-k)!)^4)$.
Taking out $g_{N-k}$ produces the two binomial coefficients in
\eqref{eq:paircutIV}. The contributions at $k=0$ coincide exactly.
Every integral term with $3k\ge h$ is zero modulo $3^h$.
For the remaining sum take out the common rational factor
\[
 (-1)^{N+1}27\frac{(4N-3K)!}{(3K)!((N-1)!)^4}.
\]
For example, the upper factorial $(4N-k)!$ left after extracting
$(4N-3K)!$ yields $(4N-k)^{\underline{3K-k}}$.
The two powers of the lower factorials give the fourth power of
$(N-1)^{\underline{k-1}}$ in either term. What remains is precisely
$P_K(N)$. Legendre's identity $v_3(b!)=(b-s_3(b))/2$ gives the
displayed $a_K(N)$ as the valuation of the common factor. Applying the
ultrametric inequality to the discarded multiple of $3^h$ gives
\eqref{eq:pairedvalIV}, even if $a_K(N)<0$ or $P_K(N)=0$.
\end{proof}

The degree of $P_K$ is at most $6K-4$, since the largest possible
degree in its $k$th summand is $4(k-1)+3K-k$. To perform the test,
compute $a_K(N)$ from the ternary digits. If $a_K(N)\ge h$ the
test succeeds immediately. Otherwise evaluate the products defining
$P_K(N)$ modulo $3^{h-a_K(N)}$. This requires only integers whose
bit lengths are bounded by a polynomial in $h$ and $\log(1+N)$:
$K<h$, each digit sum is $O(1+\log(1+N))$, and the short factorials
have bit length $O(h\log(2+h))$. Thus at any prescribed precision
this tests all multipliers including exceptional ones.
For an exact terminating procedure increase $h$ until a nonzero
digit occurs. There is also an explicit stopping rule for a zero:
the signed cube formula gives $|A_\delta(n)|\le3^{4n}$, since
the sum of all coefficients of the unsigned four-row product to its
$n$th power is $3^{4n}$. Hence $|D_3(N)|<3^{12N+1}$. A successful
test at $h=12N+1$ certifies $D_3(N)=0$. Corollary~\ref{cor:improved-stopping-r6} sharpens the sufficient precision to $6N-1$.

\begin{corollary}\label{cor:improved-stopping-r6}
For $N\ge1$, the divisibility test \eqref{eq:pairedvalIV} at precision
$6N-1$ certifies an exact zero:
\[
                D_3(N)=0\quad\Longleftrightarrow\quad 3^{6N-1}\mid D_3(N).
\]
\end{corollary}
\begin{proof}
Write $a_n=A_\delta(n)$ and $D(N)=D_3(N)$. The signed matrix
$\Sigma=(\sigma_{ij})$ in Section~\ref{sec:binarydeltaall} has three
entries of absolute value one in each row, and distinct rows have dot
product zero. Thus $\Sigma^{\mathsf T}\Sigma=3I_4$. For $z$ on the
unit four-torus, put $y=\Sigma z$. Then $\sum_i|y_i|^2=12$, and
$|\prod_i y_i|\le(12/4)^2=9$ by the arithmetic--geometric mean
inequality. The diagonal coefficient of $(\prod_i y_i)^n$ is $a_n$,
by expansion of its four row factors in the cube formula. Integrating
against $(z_1z_2z_3z_4)^{-n}$ therefore gives $|a_n|\le9^n$.
For four variables $u,v,w,z$, let $[x,y]_3=x^3y-xy^3$.
Multiplication of the four row forms of $\Sigma$ gives
\begin{align*}
 P(u,v,w,z)&=(v-w+z)(u+w+z)(u+v-z)(-u+v+w)\\
 &=3uv wz+[v,u]_3+[u,w]_3+[z,u]_3\vphantom{\big|}\\
 &\hspace{19mm}+[v,w]_3+[v,z]_3+[w,z]_3 .
\end{align*}
The six brackets give twelve distinct exponent vectors, each with
coefficient of magnitude one. The central monomial has coefficient three.
Orthogonality of distinct torus characters therefore gives
$\int_{\mathbb T^4}|P|^2=12+3^2=21$ for normalized Haar measure.
The pointwise bound above gives $|P|\le9$.
For $n\ge2$, coefficient extraction in the same torus integral gives
\[
 |a_n|\le\int_{\mathbb T^4}|P|^n\le9^{n-2}\int_{\mathbb T^4}|P|^2
                      =21\cdot9^{n-2}.
\]
In particular $|a_{3N}|\le21\cdot9^{3N-2}$ for $N\ge1$. Since
$|a_N|\le9^N\le9^{3N-2}$, the triangle inequality yields
$|D(N)|\le22\cdot9^{3N-2}<3^{6N-1}$, as $22<27$.
The only integer of that magnitude divisible by $3^{6N-1}$ is zero.
\end{proof}

The leading paired term, after division by $(-1)^N g_N$, simplifies to
\[
 -\frac{9}{2}\,
 \frac{N^3(4N+1)(N-1)}{(4N-1)(4N-2)} .
\]
Indeed $\binom{4N-1}{3}-(4N-3)
=(4N-3)\,2(4N+1)(N-1)/3$, and
$g_{N-1}/g_N=N^4/(4N)^{\underline4}$. This gives its valuation
$3s+2$ whenever $v_3(N)=s\ge1$. The next results determine when
another term has lower valuation or cancels this digit.

\begin{corollary}\label{cor:effectiveStabilityIV}
Let $N=3^s m$, $s\ge1$, $3\nmid m$, $m\ge1$. Write
$w(m)=v_3(g_m)=(4s_3(m)-s_3(4m))/2$. If
\[
                   3^s\ge 3s+w(m),
\]
then
\[
 v_3(D_3(N))=3s+2+w(m),\qquad
 \frac{D_3(N)}{(-1)^m g_N 3^{3s+2}}\equiv m^3\pmod3 .
\]
In particular this gives the exact valuation at every sufficiently
large height for each fixed multiplier, by an effective digit-sum bound.
\end{corollary}
\begin{proof}
Put $d=3^s$ and $t=d/3$. For $1\le k\le N$ set
\begin{align*}
 \mathcal U_N(k)&=\frac{(-27)^k(N^{\underline k})^4}{(3k)!(4N)^{\underline k}},&
 \mathcal V_N(k)&=\frac{(-27)^k(N^{\underline k})^4}{k!(4N)^{\underline{3k}}}.
\end{align*}
These are the two quantities in the $k$th paired term after division
by $(-1)^N g_N$. For $k\le t$, all positive shifts $j<3k$ are strictly below $d$,
so $v_3(4N-j)=v_3(j)$, and likewise $v_3(N-j)=v_3(j)$ for
$0<j<k$. Set $F(k)=v_3((k-1)!)$. Separating multiples of three
gives $v_3((3k)!)=k+v_3(k!)$ and $v_3((3k-1)!)=k-1+F(k)$.
Substitution gives
\[
 v_3(\mathcal U_N(k))=3s+2k+2F(k)-v_3(k),\qquad
 v_3(\mathcal V_N(k))=v_3(\mathcal U_N(k))+1 .
\]
For $k\ge2$ this is at least $3s+3$, as $v_3(k)\le k-1$.
For $k>t$ the unnormalized paired term in \eqref{eq:paircutIV} is
divisible by $3^{3k}$, with $3k\ge d+3\ge w(m)+3s+3$.
Finally $v_3(g_N)=w(m)$ because multiplication by $3^s$ appends
zeros to the ternary expansions of $m$ and $4m$. Only $k=1$
contributes to the stated digit. Substituting $N=3^sm$ in the explicit
leading term gives the unit $m^3$ modulo three.
\end{proof}

\subsection{The first ternary height at unit multipliers}
\label{sec:ternaryFirstWindowIV}

Write $g_u=(4u)!/(u!)^4$ and $w(u)=v_3(g_u)$, with $w(0)=0$.
Write $s_3(u)$ for the sum of the ternary digits of a nonnegative
integer $u$, and put $v_3(0)=+\infty$.
The height-one difference at a positive ternary unit $m$ will be written
$D_3(m)=A_\delta(3m)-A_\delta(m)$. For $m>1$ define
\[
 t(m)=v_3\big((m-1)(4m+1)\big),\qquad
 b(m)=2+t(m)+w(m-1).
\]

\begin{theorem}\label{th:firstTernaryWindowIV}
For every $m>1$ prime to three,
\[
                   \min\{9,v_3(D_3(m))\}=\min\{9,b(m)\}.
\]
At $m=1$ the difference is zero. In particular $v_3(D_3(m))=4$ occurs
only at $m=4$, where $D_3(4)/3^4\equiv1\pmod3$. The positive units for which
$v_3(D_3(m))=5$ form exactly
\[
             \{2,5,7,10\}\ \cup\ \{4+3^j:j\ge2\}.
\]
Every positive unit outside these two classes satisfies $3^6\mid D_3(m)$. The precision cap
nine in the first formula is sharp.
\end{theorem}

\begin{proof}
For an arbitrary positive integer $N$, put
\[
 T_k(N)=(-1)^N(-27)^k g_{N-k}
     \left(\binom{4N-k}{3k}-\binom{4N-3k}{k}\right)
               \qquad (1\le k\le N).
\]
By \eqref{eq:paircutIV}, $D_3(N)=\sum_{k=1}^N T_k(N)$, and
each $T_k(N)$ is divisible by $3^{3k}$.
For $k=1$, direct expansion gives
\[
 \binom{4m-1}{3}-(4m-3)
 =\frac{(4m-3)((4m-1)(4m-2)-6)}{6}
 =\frac{2(4m-3)(4m+1)(m-1)}3,
\]
whence
\[
 T_1(m)=(-1)^{m+1}18(4m-3)(4m+1)(m-1)g_{m-1}.
\]
In particular $D_3(1)=0$, and $v_3(T_1(m))=b(m)$ at every
unit $m>1$, since $4m-3$ is a unit.

We determine the two smallest possible valuations first.
Legendre's formula gives
$w(u)=(4s_3(u)-s_3(4u))/2$.
Writing $4u=u+3u$ and denoting by $c(u)$ the total number of
carries in this ternary addition, one has $s_3(4u)=2s_3(u)-2c(u)$.
Indeed, every carry replaces three copies in a digit position by one
copy in the next position and reduces the total digit sum by two.
Thus $w(u)=s_3(u)+c(u)$. Digit sum one occurs precisely at a power of
three and gives no carry. At digit sum two the options are $2\cdot3^a$
or $3^a+3^b$ with $0\le a<b$, again with no carry: the shifted digit
two does not coincide with the original digit two, and all digit
sums of two strings containing only zeros and ones are at most two.
Conversely, higher digit sum forces $w(u)\ge3$. In particular, for
$u>0$, $w(u)=1$ and $w(u)=2$ are exactly the digit sum one and
digit sum two cases, respectively.

Since $3\nmid m$, exactly one of $m-1$ and $4m+1$ is divisible by
three, so $t(m)\ge1$. Also $w(m-1)\ge1$ for $m>1$.
If $w(m-1)=1$ then $m=1+3^a$. At $a=0$ this is $m=2$ and
$t(m)=2$. At $a\ge1$ we have $t(m)=a$. Hence $b(m)=4$ precisely
at $m=4$, and $b(m)=5$ in this class at $m=2,10$.
The value $D_3(4)/3^4\equiv1\pmod3$ follows from the formula for $T_1$,
as $k\ge2$ gives at least six powers of three.
For $w(m-1)=2$, the condition $b(m)=5$ is $t(m)=1$.
Writing $m-1=2\cdot3^a$, the unit condition excludes $a=0$ and
$t(m)=a$, giving $m=7$. For $m-1=3^a+3^b$, $0\le a<b$,
the case $a\ge1$ gives $t(m)=a$, hence exactly $m=4+3^b$ for $b\ge2$.
For $a=0$ we have $m=2+3^b$ and $4m+1=9+4\cdot3^b$; this
has valuation one exactly when $b=1$, giving $m=5$.
All these valuations are less than six, so the terms $k\ge2$ do
not change them.

We now compare the full sum with $T_1$ up to valuation eight.
The terms $k\ge3$ vanish modulo $3^9$, and $T_2(2)=0$.
For $m\ge4$ put $u=m-2>0$ and
\[
 V(u)=\binom{4u+6}{6}-\binom{4u+2}{2}.
\]
Then $v_3(T_2)=6+w(u)+v_3(V(u))$. If $9\mid u$, Lucas's theorem at
three gives $V(u)\equiv0\pmod3$: the two low digits of $4u+6$
are $20_3$ and those of $4u+2$ are $02_3$.
If $w(u)\ge3$, the second term already vanishes modulo $3^9$.
If $w(u)=1$, then $u=3^a$, where $a\ge1$ since $m$ is a unit.
Here $m-1=1+3^a$ has $w(m-1)=2$ and $4m+1=9+4\cdot3^a$
has valuation one for $a=1$ and two for $a\ge2$.
Thus $b(m)\le6$ while $v_3(T_2)\ge7$.
If $w(u)=2$ and $9\mid u$, the congruence for $V$ supplies the
ninth power of three. If $w(u)=2$ and $9\nmid u$, the two digit
patterns and the condition $3\nmid m$ leave exactly
$u=2$, $u=6$ and $u=3+3^a$ for $a\ge2$.
For $u=2$ the first term has valuation four. For $u=3+3^a$,
$m-1=1+3+3^a$ has digit sum three and no carry in its sum with its
triple, while $4m+1=21+4\cdot3^a$ has valuation one.
Thus $b(m)=6<8\le v_3(T_2)$.
The final case is $m=8$. Here $w(7)=5$ and $t(8)=1$, hence the first
term has valuation eight. Its divided residue is two modulo three.
Indeed $4m-3=29$, $4m+1=33$, $m-1=7$ and
$g_7=472518347558400$ give
$T_1(8)/3^8=-2\cdot29\cdot11\cdot7\,(g_7/3^5)\equiv2\pmod3$.
For the second term $V(6)=593450\equiv2\pmod3$ and
$g_6=2308743493056\equiv9\pmod{27}$, hence
$T_2(8)/3^8\equiv2\pmod3$. Their sum has residue one, proving the
asserted valuation in the only unresolved case.

For sharpness, at $m=35$ one obtains the first two terms modulo
$3^{10}$, namely $T_1(35)\equiv3^9$ and $T_2(35)\equiv2\cdot3^9$.
For example, $4m-3=137$, $4m+1=141$ and $m-1=34$. Directly from
$g_u=\binom{4u}{2u}\binom{2u}{u}^2$ one obtains $g_{34}/3^6\equiv2$
and $g_{33}/3^3\equiv2\pmod3$, and the second term is
$-3^6g_{33}(\binom{138}{6}-\binom{134}2)$ with the difference of
the two binomial coefficients congruent to two modulo three.
The third term is divisible by $3^{10}$ because $3\mid g_{32}$;
all higher terms are divisible by $3^{12}$. Therefore
$b(35)=9$ while $v_3(D_3(35))\ge10$, so the formula cannot hold at
cap ten in general.
\end{proof}

\subsection{The distribution of the ternary valuation and the exceptional residue classes}
\label{sec:ternaryvaluationdistribution}
Let $s\ge1$, $d=3^s$, $t=3^{s-1}$ and $c=3s+2$. Throughout this
subsection $m$ is a positive integer prime to three, $N=dm$, and
\[
 w(m)=v_3(g_m)=\frac{4s_3(m)-s_3(4m)}2,\qquad
 V_s(m)=v_3\big(A_\delta(3N)-A_\delta(N)\big).
\]
We use $v_3(0)=+\infty$. Here $s_3$ is the ternary digit sum and
$g_m=(4m)!/(m!)^4$. Define $\mathcal E_s$ to be the set of such
$m$ satisfying at least one of the following congruences:
\begin{equation}\label{eq:ternarysecondaryIV}
 4m\equiv q\pmod{3^{2qt}},
 \qquad q\ge5,\quad 3\nmid q,\quad 4\nmid q .
\end{equation}
For an individual $m$ only $q<4m$ needs to be tested: $q=4m$ is
excluded, and for $q>4m$ the positive difference $q-4m$ is smaller
than the modulus. We call density among the positive integers
\emph{absolute density}; restricting the denominator of the frequency
to integers prime to three gives \emph{relative density}.

\begin{theorem}\label{thm:deltaTernaryDensityIV}
Let $b\in\{1,2\}$ denote the representative of $m$ modulo three.
Define
\[
 k_b=bt+1,\qquad L_b=bd+1-b-v_3(k_b),\qquad
 e=v_3(4m-b).
\]
Thus $L_1=d$ and $L_2=2d-1-\mathbf1_{s=1}$. For a nonzero
integer $z$ write $[z]=3^{-v_3(z)}z$.
If $m\notin\mathcal E_s$ and $e<L_b$, then $V_s(m)=w(m)+c$.
If $m\notin\mathcal E_s$ and $e>L_b$, then
\[
 V_s(m)=w(m)+c+L_b-e .
\]
If $m\notin\mathcal E_s$ and $e=L_b$, set $u=(4m-b)/3^{L_b}$.
Then
\[
 \frac{A_\delta(3N)-A_\delta(N)}{(-1)^N g_N 3^c}
       \equiv b-\frac{1}{[k_b]u}\pmod3 .
\]
In particular the set of $m$ for which $V_s(m)\ne w(m)+c$
agrees, outside $\mathcal E_s$, with the union of the four classes
\[
 4m\equiv b\quad\text{or}\quad
 4m\equiv b+u_b3^{L_b}\pmod{3^{L_b+1}},
 \qquad u_b\equiv (b[k_b])^{-1}\pmod3,\qquad b=1,2.
\]
The absolute density $D_s$ of the set on which $V_s(m)\ne w(m)+c$
exists, and
\begin{equation}\label{eq:ternaryabsoluteDensityIV}
 \left|D_s-\frac{2}{3^{L_1+1}}-\frac{2}{3^{L_2+1}}\right|
 \le \frac{3^{-10t}}{1-3^{-2t}} .
\end{equation}
The corresponding relative density is $3D_s/2$.
More generally, for each integer $h$ the sets
$\{m:V_s(m)-w(m)\ge h\}$ and
$\{m:V_s(m)-w(m)=h\}$ have natural densities.
\end{theorem}

\begin{proof}
For an integer $L\ge1$ and $0\le k\le L$, write
$(x)_{\underline k}=\prod_{j=0}^{k-1}(x-j)$ and put
\[
 Q_L(k)=(-27)^k\frac{(L)_{\underline k}^4}
                         {k!\,(4L)_{\underline{3k}}},\qquad Q_L(0)=1.
\]
Define $Q_L(k)=0$ for $k>L$. Cancellation of factorials in the
diagonal expansion used in Theorem~\ref{thm:ternaryDeltaFinal} gives
\[
 A_\delta(L)=(-1)^Lg_L\sum_{k=0}^L Q_L(k).
\]
In fact, removing the common factor $g_L$ leaves the ratio
$\binom{4L-3k}{k}g_{L-k}/g_L
=(L)_{\underline k}^4/[k!(4L)_{\underline{3k}}]$.
Set $R(N)=g_{3N}/g_N$ and
$Y_s(m)=(A_\delta(3N)-A_\delta(N))/((-1)^N g_N)$. Thus
\begin{equation}\label{eq:ternarynNormalizedDefectIV}
 Y_s(m)= R(N)-1+
         R(N)\sum_{k\ge1}Q_{3N}(k)-\sum_{k\ge1}Q_N(k).
\end{equation}
The central-binomial calculation in the proof of Theorem~\ref{thm:ternaryDeltaFinal} gives
\begin{equation}\label{eq:ternarynCentralValIV}
 R(N)-1\equiv -20m^3 3^c\pmod{3^{c+1}} .
\end{equation}
Legendre's formula gives $v_3(g_N)=w(m)$, as multiplication by
$3^s$ appends zeros to the ternary expansions of $m$ and $4m$.
It suffices to calculate the valuation of $Y_s(m)$.

We give a uniform bound on a term at margin $L=3^a m$, $a\ge1$.
Let $1\le k\le L$, and choose $j$ maximizing
$H=v_3(4L-j)$ for $0\le j<3k$. For $i\ne j$ the valuation of
$4L-i$ is at most $v_3(i-j)$, since both
$4L-i$ and $4L-j$ are divisible by
$3^{v_3(4L-i)}$. Hence
\[
 v_3((4L)_{\underline{3k}})\le H+v_3(j!)+v_3((3k-1-j)!)
                               \le H+v_3((3k-1)!).
\]
The product $(L-1)_{\underline{k-1}}$ is a multiple of $(k-1)!$,
so $v_3((L)_{\underline k})\ge a+v_3((k-1)!)$. Using
$v_3((3k-1)!)=k-1+v_3((k-1)!)$ we obtain
\begin{equation}\label{eq:ternaryspikeBoundIV}
 v_3(Q_L(k))\ge3a+\beta(k)-(H-a),\qquad
 \beta(k)=2k+1+2v_3((k-1)!)-v_3(k)
         =3k-s_3(k-1)-v_3(k).
\end{equation}

If at least one maximizing index is divisible by four, take
$j=4i$ with $0\le i<k$. Factoring out $L-i$ from a single copy
of $(L)_{\underline k}$ gives the stronger estimate
\[
 v_3((L)_{\underline k})\ge H+
  v_3(i!)+v_3((k-1-i)!)
  =H+v_3((k-1)!)-v_3\binom{k-1}{i}.
\]
Indeed the two pieces on either side of $L-i$ are products of
consecutive integers of respective lengths $i$ and $k-1-i$.
Use this bound on one copy and the previous $a+v_3((k-1)!)$ bound
on each of the other three copies. Then
\begin{equation}\label{eq:ternaryremovableIV}
 v_3(Q_L(k))\ge3a+\beta(k)-\lfloor\log_3(\max(1,k-1))\rfloor .
\end{equation}
For $k>1$ the loss bounds $v_3\binom{k-1}{i}$ by Legendre's
factorial formula: each term in its sum over the powers of three
is zero or one, and the terms with $3^j>k-1$ are zero. For $k=1$
the binomial coefficient equals one.
For all $k>1$, $2v_3((k-1)!)+1\ge v_3(k)$: if
$v_3(k)\ge2$, the factorial contains $3^{v_3(k)-1}$ as a factor.
It follows that $\beta(k)\ge2k$ for $k>1$, and $\beta(1)=3$.
Consequently the right side of \eqref{eq:ternaryremovableIV}
is at least $3a+3$ and tends to infinity with $k$.

Suppose that $v_3(Q_L(k))\le3a+2$. No maximizing
$j$ is divisible by four. Also $H>a$ by
\eqref{eq:ternaryspikeBoundIV}, so $j=3^a q$ with
$1\le q<3m$, $3\nmid q$, $4\nmid q$. In particular
$k\ge q3^{a-1}+1$ and
\begin{equation}\label{eq:ternaryspikeCongIV}
  v_3(4m-q)=H-a\ge\beta(k)-2\ge2k-2\ge 2q3^{a-1}.
\end{equation}
The bound $q<3m$ follows from $j<3k\le3L$. For $a=s$ and
$a=s+1$, any maximizing $q\ge5$ for a term of valuation at most
$c$ would therefore put $m$ in $\mathcal E_s$. Among the four
smaller positive integers, $3,4$ are excluded, and
$3\mid4m-q$ requires $q=b$.

We record the threshold associated to this smallest possible $q$.
For $T=3^{a-1}$, the minimum of $\beta(k)-2$ for $k\ge bT+1$
is achieved only at $k=bT+1$ and equals
\[
 3bT+1-b-v_3(bT+1).
\]
The value at that index follows from $s_3(bT)=b$.
For $b=1$ and $k>1+3T/2$ use $\beta(k)-2\ge2k-2>3T$.
For the remaining indices write $k=T+1+j$,
$0\le j\le(T-1)/2$. When $T>1$ we have
$s_3(k-1)=1+s_3(j)$ and $v_3(k)=v_3(j+1)$ since $j+1<T$.
Thus $\beta(k)-2=3T+3j-s_3(j)-v_3(j+1)$, equal to $3T$
only at $j=0$ because $s_3(j)\le j$ and $v_3(j+1)\le j$.
For $T=1$ the sole remaining index is $k=2$ and $\beta(2)-2=3$.
For $b=2$ and $T=1$, $\beta(3)-2=4$ and all $k\ge4$
give $\beta(k)-2\ge6$. For $b=2$ and $T>1$ use the bound
$\beta(k)-2\ge2k-2\ge6T$ at $k\ge3T+1$. For
$k=2T+1+j$ and $0\le j<T-1$, the same digit calculation gives
$\beta(k)-2=6T-1+3j-s_3(j)-v_3(j+1)$, with the unique minimum
at $j=0$. Finally $k=3T=3^a$ has
$\beta(k)-2=9T-3a-2>6T-1$, since $3T-3a-1>0$ at $a=2$ and
increases with $a$. This proves the threshold in both cases.
It is strictly larger at $a=s+1$ than at $a=s$.
If $m\notin\mathcal E_s$ and $e<L_b$, all fine and coarse
terms with $k>0$ therefore have valuation strictly greater than $c$.
Formula~\eqref{eq:ternarynCentralValIV} gives the first assertion.

Now assume $m\notin\mathcal E_s$ and $e\ge L_b$. Write
$4N=bd+3^{s+e}u$ with $3\nmid u$. The term $Q_N(k_b)$ has
\begin{equation}\label{eq:ternaryfirstspikeIV}
 v_3(Q_N(k_b))=c+L_b-e,\qquad
 3^{-c-L_b+e}Q_N(k_b)\equiv ([k_b]u)^{-1}\pmod3 .
\end{equation}
To verify the valuation, the numerator falling factorial has valuation
$s+v_3((bt)!)$ since all nonzero offsets are at most $bt<d$.
The denominator falling factorial has offsets $0,\dots,bd+2$.
At $j=bd$ its valuation is $s+e$. The other factors have the same
valuations and unit residues modulo three as $bd-j$, since
$0<|bd-j|<3^{s+e}$. Their product thus has the valuation
and unit residue of $(bd)!\,2!$. It follows that
\begin{align*}
 v_3(Q_N(k_b))={}& 3(bt+1)+4(s+v_3((bt)!))-v_3((bt)!)
                 -v_3(k_b)-v_3((bd)!)-(s+e)\\
 ={}&3s+3bt+3-b-v_3(k_b)-e.
\end{align*}
Here $v_3((bd)!)=bt+v_3((bt)!)$ and $2v_3((bt)!)=bt-b$.
In the unit calculation the numerator contributes $(-1)^{bt+1}$
because the remaining unit is a fourth power. Grouping the
nonmultiples of three in $(bd)!$ into pairs gives
$[(bd)!]\equiv(-1)^{bt}[(bt)!]\pmod3$. The denominator unit
of \eqref{eq:ternaryfirstspikeIV} is thus
$[k_b!][(bd)!][2!]u\equiv(-1)^{bt+1}[k_b]u\pmod3$.
At every other coarse index a term of valuation at most $c$
requires a maximizing $q=b$, and the strict threshold gives valuation
greater than $c+L_b-e$. At the fine margin replacing $a=s$
by $a=s+1$ increases both $3a$ and the threshold, so every fine
term has valuation greater than $c+L_b-e$. This proves the smaller
valuation for $e>L_b$. At $e=L_b$ the only possibly surviving
contributions modulo $3^{c+1}$ are \eqref{eq:ternarynCentralValIV}
and the negative coarse term of \eqref{eq:ternaryfirstspikeIV}.
Since $-20m^3\equiv b\pmod3$, this gives the claimed boundary
residue.

It remains to prove the density assertions. If $m\le X$ and
\eqref{eq:ternarysecondaryIV} holds, then $q<4m$ and
$3^{2qt}\le4X$. For each of these $O_s(\log(2X))$ possible $q$,
at most $X/3^{2qt}+1$ positive integers $m\le X$ solve the
congruence. Summing and then dividing by $X$ bounds the upper
density by $\sum_{q\ge5}3^{-2qt}=3^{-10t}/(1-3^{-2t})$.

For completeness fix $h\in\mathbb Z$ and truncate
\eqref{eq:ternarynNormalizedDefectIV} after $k=K$. For either
$a=s,s+1$ the shared-factor bound \eqref{eq:ternaryremovableIV}
eventually exceeds $h$. By \eqref{eq:ternaryspikeBoundIV}, a tail
term of valuation $<h$ then requires a maximizing $j=3^a q$ with
$1\le q<3m$, $4\nmid q$, and
$v_3(4m-q)\ge2k-C$ for a fixed $C=C(s,h)$.
There are at most $3k$ choices of $q$ at each $k$.
For $m\le X$ such an event requires $3^{2k-C}\le4X$ since
$0<4m-q<4X$. Counting each residue class as above, the sum of the
rounding errors is $O_{s,h}((\log(2X))^2)$. The upper density of
integers where the truncation can alter the test $v_3(Y_s(m))\ge h$
is therefore at most $6\sum_{k>K} k\,3^{C-2k}$ for large $K$.
This bound tends to zero.

Each fixed truncation gives a set of natural density. We explain the
local constancy needed for this assertion. For $b\ge1$ define
$F_b(x)=\prod_{1\le j\le x,\ 3\nmid j}j\pmod{3^b}$ for
nonnegative integers $x$. Extracting the multiples of three gives
$R(N)=F_b(12N)/F_b(3N)^4\pmod{3^b}$.
Adding $3^b$ to $N$ multiplies the numerator by the product of the
units of a full residue system to the power twelve and the denominator
by the same power. Thus $R(N)\bmod3^b$ is periodic in $N$
modulo $3^b$. For a fixed prefix of the $Q_L(k)$, exclude every
residue ball of radius $3^{-J}$ about a zero of one of its
denominator factors in $\mathbb Z_3$. There are finitely many
such zeros, and these balls have upper density $O_{s,K}(3^{-J})$.
Off them the valuations of the denominators are uniformly bounded.
A sufficiently high fixed power of three in the variable $m$ then
determines all the prefix terms and $R(N)$ to the precision required
to test the inequality, including a finite loss from any negative
term valuations. Ignoring the finitely many $m$ with $3^s m<K$
does not affect densities. The truncated set is consequently
approximated, with density error tending to zero as $J\to\infty$,
by unions of residue classes. It has a density. Taking $K\to\infty$
and using the uniform tail estimate proves existence for the full
inequality. Differencing two inequalities proves existence for exact
values. For a fixed $b$ the two displayed classes each have absolute
density $3^{-(L_b+1)}$. The classes for different $b$ are disjoint
modulo three. Their union differs from the exceptional set only
inside $\mathcal E_s$, giving
\eqref{eq:ternaryabsoluteDensityIV}.
\end{proof}

\subsection{Explicit multipliers with prescribed deviations}
\label{sec:prescribedexcessIV}
The symbols used here are defined in Section~\ref{sec:ternaryvaluationdistribution}.
The signed difference $V_s(m)-(w(m)+c)$ measures the error in the
eventual valuation formula when the height is fixed and the multiplier varies.

\begin{theorem}\label{thm:prescribedOffsetsIV}
\begin{enumerate}
\item For every $s\ge1$ and odd $e>d=3^s$, the integer
$m=(3^e+1)/4$ satisfies
\[
 V_s(m)=w(m)+c+d-e .
\]
In particular the error has no uniform lower bound even at a fixed
height.
\item For every $s\ge3$ and every $j$ with $1\le j\le3^s$ there is
a positive multiplier $m$ prime to three such that
\[
                         V_s(m)=w(m)+c+j.
\]
It can be chosen in the form $m=(1+3^d u)/4$, with
$0<u<4\cdot3^{j+1}$. Its residue can be constructed by successive
linear congruences modulo three.
\end{enumerate}
\end{theorem}
\begin{proof}
An odd $e$ makes $3^e+1$ divisible by four. If $5\le q<4m$,
then $0<q-1<3^e$ and $v_3(4m-q)=v_3(q-1)<2qt$.
Thus $m$ avoids all the secondary classes
\eqref{eq:ternarysecondaryIV}; the case $b=1$ of
Theorem~\ref{thm:deltaTernaryDensityIV} proves the first assertion.

For the second assertion put $X=d(1+3^d u)/4$, initially an affine
polynomial in $u$. Extend the two rational terms $\mathcal U_N(k),\mathcal V_N(k)$ in the
proof of Corollary~\ref{cor:effectiveStabilityIV} by replacing $N$
by $X$. Define
\[
 L_s(u)=3^{-c}\sum_{k=1}^{2d}\bigl(\mathcal U_X(k)-\mathcal V_X(k)\bigr).
\]
We show that on ternary units $u$ this is a quotient of polynomials
over $\mathbb Z_3$ with unit denominator, whose reduction as a
rational function is
\begin{equation}\label{eq:simplehenselternary}
                  L_s(u)\equiv 1-\frac{1}{(t+1)u}\pmod3 .
\end{equation}
Indeed, for $0\le i<2d$ the nonzero integer $d-4i$ has absolute
value $<8d$. For $0\le i<6d$, $i\ne d$, the nonzero integer $d-i$
has absolute value $<6d$. Their ternary valuations are at most $s+1$
since $8d<3^{s+2}$. Consequently, after removal of a fixed power
of three, every factor $X-i$ or $4X-i$ in the truncated sum reduces
to a nonzero constant, except for $4X-d=3^{s+d}u$. This factor
has normalized reduction $u$. In particular the power of three in
each term is fixed on the unit domain and its remaining numerator
and denominator have integral coefficients and unit values there.

For $k\le d$ the first term $\mathcal U_X(k)$ has valuation
$3s+2k+2v_3((k-1)!)-v_3(k)$ by the same stripping calculation as in
Corollary~\ref{cor:effectiveStabilityIV}, which for $U_X$ only uses
offsets $i<k$. This exceeds $c$ for $2\le k\le d$. To bound it for
$d<k\le2d$, specialize temporarily at $u=1$, where $X$ is a
positive integer. Cancellation of factorials for any positive integral
$N\ge k$ gives the two identities
\begin{align*}
 v_3(\mathcal U_N(k))&=2k+2v_3(k!)+4v_3\binom Nk-v_3\binom{4N}k,\\
 v_3(\mathcal V_N(k))&=2k+2v_3(k!)+4v_3\binom Nk-v_3\binom{4N}{3k}.
\end{align*}
For the first binomial loss, the valuation of a product of $k$
consecutive factors divided by $k!$ is at most the maximum valuation
of these factors. At each power of three its count of multiples exceeds
$\lfloor k/3^a\rfloor$ by at most one, and vanishes above that
maximum. Thus $v_3\binom{4X}k\le s+d$ on this specialization.
We get $v_3(\mathcal U_X(k))\ge 2(d+1)-s-d=d+2-s>c$, as $3^s>4s$ for
$s\ge3$. By the fixed powers already proved, the bound holds on
the full unit domain.

The second terms $\mathcal V_X(k)$ with $k\le t$ have valuation $>c$.
For $t<k\le2d$, the unique highest-valuation offset in
$(4X)^{\underline{3k}}$ is $d$. Apply
\eqref{eq:ternaryspikeBoundIV} and its unique-minimum calculation
for $b=1$: these terms have valuation $>c$ except at $k=t+1$.
At that index \eqref{eq:ternaryfirstspikeIV} gives $3^{-c}\mathcal V_X(t+1)$
with residue $1/((t+1)u)$. This identity holds as a rational function
after reduction: the numerator factors have constant nonzero reductions,
and the only nonconstant denominator factor is $u$, to the first power.
At $k=1$ the leading paired term of Section~\ref{sec:pairedternary}
has normalized residue one, since $X/d=(1+3^d u)/4\equiv1\pmod3$.
These calculations prove \eqref{eq:simplehenselternary}.

There is precisely one nonzero residue $u_0$ annihilating
\eqref{eq:simplehenselternary}. Its derivative is a unit at $u_0$,
as the derivative of $1-1/((t+1)u)$ is $1/((t+1)u^2)$.
If $3^a\mid L_s(u)$ at an integer representative in that class,
then for $a\ge1$ and $z\in\{0,1,2\}$,
\[
 L_s(u+3^a z)\equiv L_s(u)+3^a z L'_s(u)\pmod{3^{a+1}}.
\]
This follows by polynomial expansion of numerator and denominator,
and inversion of the unit denominator. Exactly one of the three
choices lifts the zero to the next precision. Lift through precision
$j$ and choose one of the other two lifts at the next step. The
resulting class has $v_3(L_s(u))=j$. Since $3$ and $4$ are coprime,
choose its positive representative modulo $4\cdot3^{j+1}$ with
$u\equiv1\pmod4$. Then $m=(1+3^d u)/4$ is a positive ternary unit,
and $N=X=dm\ge2d$.

It remains to bound every omitted term for this actual multiplier.
From $u<4\cdot3^{j+1}$ we obtain $4N<3^{s+d+j+3}$. The valuation
of either binomial loss in the two identities above is at most
$\lfloor\log_3(4N)\rfloor\le s+d+j+2$ by Legendre's formula.
For $2d<k\le N$ it follows that both unnormalized relative
terms $\mathcal U_N(k),\mathcal V_N(k)$ have valuation at least
$4d+2-(s+d+j+2)=3d-s-j$.
This is at least $c+j+1$ since $j\le d$ and $d\ge4s+3$ for
$s\ge3$. Identity~\eqref{eq:paircutIV} now gives
$D_3(N)/((-1)^N g_N3^c)\equiv L_s(u)\pmod{3^{j+1}}$.
As $v_3(g_N)=w(m)$, the prescribed valuation follows.
\end{proof}

\subsection{Every relative ternary valuation has positive density at each height}
\label{sec:ternaryFullSupportIV}
We retain $d=3^s$, $c=3s+2$, $w(m)=v_3(g_m)$ and $V_s(m)$
from Section~\ref{sec:ternaryvaluationdistribution}, now also allowing $s=0$.
The four main residue classes describe how rarely the valuation
departs from $w(m)+c$. The following result determines the support
of the distribution of that departure.

\begin{theorem}\label{thm:ternaryFullSupportIV}
Fix $s\ge0$ and $b_0\in\{1,2\}$. For each $j\in\mathbb Z$, the set of
positive integers $m\equiv b_0\pmod3$ such that
\[
 v_3\big(A_\delta(3^{s+1}m)-A_\delta(3^s m)\big)
             =w(m)+3s+2+j
\]
has strictly positive natural density.
\end{theorem}

\begin{proof}
We use the rational functions
$Q_{a,k}(x)=(-27)^k(3^a x)_{\underline{k}}^4/
[k!(4\cdot3^a x)_{\underline{3k}}]$ for $k\ge1$ and
$a\in\{s,s+1\}$. Here $(x)_{\underline k}=x(x-1)\cdots(x-k+1)$. At a positive integer $m$ with $k>3^a m$, $Q_{a,k}(m)$
has value zero after removal of any common zero:
the numerator has a zero of order four and the denominator has
at most a simple zero. Thus this notation agrees with $Q_{3^a m}(k)$.
The periodicity of $R(N)=g_{3N}/g_N$ modulo all powers of three
proved after \eqref{eq:ternaryspikeCongIV} defines a unique continuous
unit-valued extension $\mathcal R_s(x)$ of $R(3^s m)$ from the
nonnegative integers $m$ to $x\in\mathbb Z_3$. If $x-y\in3^h\mathbb Z_3$
with $h\ge1$, then $\mathcal R_s(x)/\mathcal R_s(y)\equiv1\pmod{3^h}$.

\paragraph{Regularization near a secondary pole.}
Choose the base integer $m_*=2$ if $b_0=2$, take $m_*=1$ if
$b_0=1$ and $s\ge1$, and take $m_*=4$ if $b_0=1$ and $s=0$.
For $l\ge2$ put $q=4m_*+3^l$, $x_0=q/4$, and let $l$ tend
to infinity with $s$ fixed. Then $x_0\to m_*$ in $\mathbb Z_3$.
For $a=s,s+1$ put $K_a=\lfloor q3^a/3\rfloor+1$.
Since $q$ is odd, no numerator factor at $x_0$ vanishes.
The denominator has the single zero at the offset $q3^a$
precisely for $k\ge K_a$, because its offsets range from zero to
$3k-1$. Define $U_{a,k}(x)=(4x-q)Q_{a,k}(x)$ for these $k$,
using the removable value at $x_0$.
We first prove that, for large $l$,
\begin{align}
 v_3(U_{a,K_a}(x_0))={}&q3^a+O_s(\log(2q)),  \label{eq:poleBaseOrderIV}\\
 v_3(U_{s,K_s+h}(x_0))>{}&v_3(U_{s,K_s}(x_0)) \qquad(h\ge1).
                                                     \label{eq:poleUniqueIV}
\end{align}
Here and below $O_s$ allows constants depending on the fixed $s$.
For $k\ge K_a$ the actual valuation after removal of the zero is
\begin{equation}\label{eq:poleOrderExplicitIV}
 E_a(k)=3k+4\sum_{i=0}^{k-1}v_3(q3^a-4i)
           -v_3(k!)-v_3((q3^a)!)-a-v_3((3k-1-q3^a)!).
\end{equation}
Indeed singular cancellation leaves the constant $3^{-a}$, and
the remaining denominator offsets on the two sides of $q3^a$
produce the two indicated factorials.
At $k=K_a$ the argument $r_0=3K_a-1-q3^a$ of the last factorial belongs to $\{0,1,2\}$. The number of indices
$i<k$ for which $q3^a-4i$ is divisible by $3^b$ differs from
$k/3^b$ by at most one, since four is a unit. The nonzero
integers being tested have absolute value $O_s(q)$, so only
$O_s(\log(2q))$ exponents $b\ge1$ occur. The sum of
$k/3^b$ at the remaining exponents is bounded if this count
is cut at $\lceil\log_3(q3^a+4k)\rceil$. It follows that the sum
in \eqref{eq:poleOrderExplicitIV} is $k/2+O_s(\log(2q))$.
Legendre's formula gives $v_3(n!)=n/2+O(\log(2n))$; since
$q3^a=3K_a+O(1)$, substitution proves \eqref{eq:poleBaseOrderIV}.

For $h\ge1$ the exact difference in \eqref{eq:poleOrderExplicitIV}
is
\[
 E_a(K_a+h)-E_a(K_a)=
  2h+4\sum_{i=K_a}^{K_a+h-1}v_3(q3^a-4i)
       -v_3((K_a+h)!/K_a!)-v_3(h!).
\]
Here $v_3((3h+r_0)!)=h+v_3(h!)$ for each of the three possible $r_0$.
In particular the difference is bounded below by
\begin{equation}\label{eq:poleTailOrderIV}
 h+s_3(h)-v_3\binom{K_a+h}{h}
           \ge h+s_3(h)-\lfloor\log_3(K_a+h)\rfloor .
\end{equation}
At the coarse scale $a=s$ we show strict positivity.
For $h\ge l+a+3$ and large $l$ we have $K_a+h<3^{h+1}$
at the left endpoint and hence throughout this interval.
For $1\le h<l+a+3$ put $K^*=\lfloor 4m_*3^a/3\rfloor+1$.
Then $K_a\equiv K^*\pmod{3^{l-1}}$, and $K^*+h<3^{l-1}$ for
large $l$. Therefore $v_3((K_a+h)!/K_a!)=v_3((K^*+h)!/K^*!)$
in the exact difference. If $a=0$, then $K^*=3$ or $6$, and
$K^*+h<3^{h+1}$ at every $h\ge1$. For $a\ge1$ write $T=3^{a-1}$.
Then $m_*\in\{1,2\}$ and $K^*=4m_*T+1$.
If $T>1$ and $h<T-1$, the valuations in $(K^*+h)!/K^*!$ are
those of $2,\dots,h+1$. The lower bound becomes
$h+s_3(h)-v_3(h+1)>0$. For $T\ge9$ and $h\ge T-1$ use
$K^*+h<3^{h+1}$: at the left endpoint even $9T<3^T$,
and the right side then grows faster.
If $T=3$ and $h\ge2$ the same bound holds except for
$m_*=2,h=2$, where $K^*+h=27$ and
$v_3\binom{27}{2}=3<2+s_3(2)$.
If $T=1$ then $K^*=5$ or $9$. For $h\ge2$ use
$9+h<3^{h+1}$, and for $h=1$ use $v_3(6)=1<2$ or
$v_3(10)=0<2$. Thus \eqref{eq:poleUniqueIV} holds.
At the fine scale \eqref{eq:poleTailOrderIV} suffices:
its right side is at least $-\lceil\log_3(2K_a)\rceil$ for $h\le K_a$,
and for $h>K_a$ it is positive since $\log_3(2h)<h+1$.
It also tends to infinity with $h$ at both scales.

Define finite regular parts and convergent sums of residues by
\[
 B_a(q)=\sum_{1\le k<K_a}Q_{a,k}(x_0),\qquad
 C_a(q)=\sum_{k\ge K_a}U_{a,k}(x_0).
\]
Put
\[
 B(q)=\mathcal R_s(x_0)-1+
        \mathcal R_s(x_0) B_{s+1}(q)-B_s(q),\qquad
 C(q)=\mathcal R_s(x_0) C_{s+1}(q)-C_s(q).
\]
By \eqref{eq:poleUniqueIV} the coarse sum $C_s(q)$ has valuation
$E_s(K_s)$. At the fine scale the preceding lower bound gives
$v_3(C_{s+1}(q))\ge E_{s+1}(K_{s+1})-\lceil\log_3(2K_{s+1})\rceil$.
By \eqref{eq:poleBaseOrderIV}, the fine valuation strictly exceeds the
coarse one for all sufficiently large $l$. Thus
\begin{equation}\label{eq:combResidueOrderIV}
 v_3(C(q))=E_s(K_s)=qd+O_s(\log(2q)).
\end{equation}

We next prove
\begin{equation}\label{eq:regularLimitIV}
 B(q)\longrightarrow Y_s(m_*) \quad\hbox{in }\mathbb Q_3
 \quad(l\longrightarrow\infty).
\end{equation}
It suffices to justify a uniform tail bound for $B_a(q)$.
Estimates \eqref{eq:ternaryspikeBoundIV} and
\eqref{eq:ternaryremovableIV} apply to $L=3^a x_0$ whenever
$k<K_a$. The integrality of the binomial coefficients used there
extends to any upper input in $\mathbb Z_3$ by polynomial
continuity from the nonnegative integers. Each relevant denominator
offset $i$ satisfies $0\le i<q3^a$. If $i\ne4m_*3^a$,
then $0<|4m_*3^a-i|<3^{l+a}$ for large $l$, so
\[
 v_3(q3^a-i)=v_3(4m_*3^a-i)\le\log_3(4m_*3^a+3k).
\]
If $i=4m_*3^a$ is a maximizing offset, it is divisible by four
and the stronger shared-factor bound \eqref{eq:ternaryremovableIV}
applies. Thus either bound yields a lower bound on
$v_3(Q_{a,k}(x_0))$ tending to infinity with $k$, uniformly in
$l$. In particular all these valuations are bounded below by
a constant depending on $s$ alone. For every fixed $k$,
$Q_{a,k}(x_0)\to Q_{a,k}(m_*)$, including at the removable zeros
discussed at the start of the proof. We may therefore pass to the
limit in $B_a(q)$ by first truncating at a fixed $k$ and bounding
the remaining terms uniformly. Continuity of $\mathcal R_s$ then
gives \eqref{eq:regularLimitIV}. Write
$c_*=v_3(Y_s(m_*))$. For $s\ge1$, $m_*=1,2$ lie outside
$\mathcal E_s$ (when $m_*=2$ even $3^{10t}>4m_*$);
in both cases $v_3(4m_*-b_0)=1<L_{b_0}$.
Theorem~\ref{thm:deltaTernaryDensityIV} gives $c_*=c$.
For $s=0$, direct use of \eqref{d:eq:Adelta-sum} gives
$A_\delta(6)-A_\delta(2)=-19440$ and
$A_\delta(12)-A_\delta(4)=702049680$.
Their valuations are five and four, respectively, and $w(2)=w(4)=2$.
Thus $c_*=3$ or $2$. In all cases $v_3(B(q))=c_*$ for large $l$.

\paragraph{A residue class with a prescribed offset.}
Set $j'=c+j-c_*$, $J=\max(j',0)$, $b=\max(-j',0)$ and
$D=E_s(K_s)-c_*$. Then $D\to\infty$ by
\eqref{eq:combResidueOrderIV}. For $l$ large
\[
 B^\circ=3^{-c_*}B(q),\qquad C^\circ=3^{-(D+c_*)}C(q)
\]
are ternary units. Consider positive integers in a residue class
\[
 4m\equiv q+3^{D+b}u_0\pmod{3^{D+b+J+1}},
       \qquad 3\nmid u_0 .
\]
They satisfy $m\equiv b_0\pmod3$. Set $u=(4m-q)/3^{D+b}$,
so $u\equiv u_0\pmod{3^{J+1}}$.

Let $K=4D$. The two $K_a$ are less than $2D$ for large $l$ by
\eqref{eq:poleBaseOrderIV}. Denote the truncation of
\eqref{eq:ternarynNormalizedDefectIV} at $K$ by $Y^{(K)}_s(m)$.
On the stated class, except possibly for finitely many $m$ with
$3^sm<K$, one has for large $l$ the congruence in $\mathbb Q_3$
\begin{equation}\label{eq:localPoleApproxIV}
 3^{-c_*}Y^{(K)}_s(m)
   \equiv B^\circ+3^{-b}C^\circ/u\pmod{3^{j'+1}} .
\end{equation}
Here $y\equiv z\pmod{3^h}$ means $v_3(y-z)\ge h$, also for
$h\le0$. To verify the assertion, evaluate each of the first $K$
terms by comparing its factors at $m$ and $x_0$. Use $Q_{a,k}$
before $K_a$ and the regularized $U_{a,k}$ from $K_a$ on.
Apart from powers of four, the nonconstant factors at $x_0$ are
nonzero integers $q3^a-4i$ or $q3^a-i$ of absolute value at most
$3qd+16K$. Their valuations are bounded by
$L=\lceil\log_3(3qd+16K+1)\rceil$. Each changes by an element of
$3^{D+b}\mathbb Z_3$, hence by a relative factor in
$1+3^{D+b-L}\mathbb Z_3$. This bound holds for their products and
quotients, and also for the multiplier $\mathcal R_s$ by its
periodicity. For the regular background the uniform lower bound in
the preceding paragraph shows that the absolute errors have
valuation at least $D+b-L-O_s(1)$, which exceeds $c_*+j'$ for large
$l$. For the residue terms their valuations at $x_0$ are at least
$D+c_*$ by \eqref{eq:poleUniqueIV} and
\eqref{eq:combResidueOrderIV}. After division by $4m-q=3^{D+b}u$
their valuation is at least $c_*-b$, and the relative errors give
absolute precision at least $c_*+D-L$. Finally replacing the partial
residues $\sum_{K_a\le k\le K}U_{a,k}(x_0)$ by the infinite residues
changes the result after division by $4m-q$ by a quantity of
valuation tending to infinity with $l$: in
\eqref{eq:poleTailOrderIV}, $h=k-K_a>2D$ and
$K_a<2D$, whence $h-\log_3(K_a+h)\to\infty$ uniformly.
These bounds establish \eqref{eq:localPoleApproxIV}.

For $j'<0$ choose any unit $u_0$. The second term on the right
of \eqref{eq:localPoleApproxIV} has valuation $-b=j'$ and the
first is a unit. For $j'\ge0$ define $z=-C^\circ/B^\circ$.
When $j'\ge1$ choose
$u_0\equiv z+3^{j'}\pmod{3^{j'+1}}$. Then
$v_3(B^\circ+C^\circ/u)=v_3(u-z)=j'$.
For $j'=0$ choose a unit residue $u_0$ different from $z$ modulo
three, which is possible since there are two unit residues.
Thus the truncated sum has valuation exactly $c_*+j'=c+j$ on the class.
Its absolute density is $3^{-(D+b+J+1)}$.
At the end of the proof of Theorem~\ref{thm:deltaTernaryDensityIV},
the upper density where truncation can alter the full value
modulo $3^{c+j+1}$ is bounded by
$6\sum_{k>K}k\,3^{C-2k}=O_{s,j}(D3^{-8D})$, with
$C$ independent of $l$. This tends to zero faster than the density
of the selected class. For large $l$ a set of positive lower
density inside the class therefore has the prescribed value for
the full defect. The existence proof for natural density in
Theorem~\ref{thm:deltaTernaryDensityIV} remains valid after
restriction to the fixed class $m\equiv b_0\pmod3$, since
finite congruence tests can be intersected with this class.
It applies also at $s=0$: the two term estimates
\eqref{eq:ternaryspikeBoundIV} and \eqref{eq:ternaryremovableIV}
are valid with $a=0$. For fixed precision and $k$ sufficiently
large the shared-factor bound excludes a contributing term. The
other bound forces $H>a$ and $j_0=3^a q'$ for a maximizing
denominator offset $j_0$, with $4\nmid q'$ and $q'<3k$ for
both $a=s$ and $a=s+1$. The same tail density bound follows.
Consequently the natural density in the theorem exists and is
strictly positive at every stated height.
\end{proof}

\subsection{Ternary multipliers with a block of zero digits}
\label{sec:ternaryGapIV}

We give a uniform transfer from an arbitrary low block of ternary digits.
For $r\ge1$, define the difference at height $r$ by
\[
 \mathcal D_r(a)=A_\delta(3^r a)-A_\delta(3^{r-1}a)
                    \qquad(a\ge0).
\]
For $U\ge1$ put $g_U=(4U)!/(U!)^4$ and $w(U)=v_3(g_U)$.

\begin{proposition}\label{prop:ternaryGapIV}
Let $a,u,r,h,e$ be positive integers and suppose that $a<3^{e-h+1}$.
Then
\[
 \mathcal D_r(3^e u+a)\equiv
       A_\delta(3^{e+r-1}u)\,\mathcal D_r(a)\pmod{3^h}.
\]
If $v_3(\mathcal D_r(a))=v<\infty$ and
\[
 e\ge w(u)+v+\lceil\log_3(a+1)\rceil ,
\]
then
\[
           v_3\bigl(\mathcal D_r(3^e u+a)\bigr)=w(u)+v .
\]
For $3^e>4a$ one also has $w(3^e u+a)=w(u)+w(a)$.
\end{proposition}

\begin{proof}
Use the homogeneous polynomial $P(\mathbf z)$ from the signed cube in
Section~\ref{sec:binarydeltaall}, and put
$L(\mathbf z)=P(\mathbf z)/(z_1z_2z_3z_4)$.
Writing $[\mathbf z^0]$ for the coefficient of the monomial with
all exponents zero, we have $A_\delta(n)=[\mathbf z^0]L(\mathbf z)^n$.
Each exponent vector of $L^j$ has coordinate sum zero, and all
coordinates are at least $-j$. Thus if $d>j$ and every coordinate
of such a vector is divisible by $d$, all the coordinates are
nonnegative, hence zero.

For an integral Laurent polynomial $F$,
$F(\mathbf z)^3\equiv F(\mathbf z^3)\pmod3$, where
$\mathbf z^d=(z_1^d,\ldots,z_4^d)$.
If $X\equiv Y\pmod{3^i}$ with $i\ge1$, the binomial expansion of
$(Y+(X-Y))^3$ gives $X^3\equiv Y^3\pmod{3^{i+1}}$.
It follows by $b-1$ successive cubings that
$F(\mathbf z)^{3^b}\equiv F(\mathbf z^3)^{3^{b-1}}\pmod{3^b}$.
For $b\ge h$, repeat the same step at
$\mathbf z^3,\mathbf z^{3^2},\ldots$, stopping when the modulus of the
last step is $3^h$. Raising the result to the positive integer power
$u$ preserves the congruence. Thus, with $d=3^{b-h+1}$,
\[
  L(\mathbf z)^{3^b u}\equiv
  L(\mathbf z^d)^{3^{h-1}u}\pmod{3^h}.
\]
Every exponent of the right side is a multiple of $d$. On multiplication
by $L^j$ with $0\le j<d$, the only contribution to the constant term
is therefore the product of the two constant terms. Taking the constant
term also in the display before multiplication shows
\[
       A_\delta(3^b u+j)\equiv A_\delta(3^b u) A_\delta(j)\pmod{3^h}.
\]
Since $a\ge1$ our hypothesis gives $e\ge h$.
Apply this last congruence with $(b,j)=(e+r,3^r a)$ and
$(e+r-1,3^{r-1}a)$. Each strict inequality on $j$ reduces to
$a<3^{e-h+1}$. The two high-block values differ by
$\mathcal D_{e+r}(u)$, which is divisible by $3^h$ by
Theorem~\ref{thm:ternaryDeltaFinal}: $e+r\ge2$ and powers of three in
$u$ can be absorbed into the height. Their equality modulo $3^h$ gives
the first conclusion.

For the valuation assertion choose $h=w(u)+v+1$. The lower bound
on $e$ gives $3^{e-h+1}\ge a+1$ and hence the first assertion
applies. Let $b=e+r-1\ge h$. By \eqref{eq:ternaryApproxDelta},
$A_\delta(3^b u)\equiv(-1)^u g_{3^b u}\pmod{3^{3b+4}}$; if $3\mid u$
the effective height gives at least this precision. Ternary digit sums
are unchanged by multiplication by a power of three, so
$v_3(g_{3^b u})=w(u)<h$. Therefore $v_3(A_\delta(3^b u))=w(u)$.
The product in the first congruence has valuation $h-1$ exactly, which
gives the assertion. Finally, when $3^e>4a$, the digit expansions
of $3^e u+a$ and $3^e(4u)+4a$ concatenate without a carry.
Applying $w(n)=(4s_3(n)-s_3(4n))/2$ proves additivity.
\end{proof}

For example, direct use of \eqref{d:eq:Adelta-rec} gives
$v_3(\mathcal D_2(34))=14$ and $v_3(\mathcal D_2(61))=12$, while
$w(34)=6$ and $w(61)=9$. For each fixed $u\ge1$ the preceding
proposition gives infinitely many unit multipliers $m=3^e u+34$
for which $v_3(\mathcal D_2(m))-(5+w(m))=3$, and infinitely many
$m=3^e u+61$ for which that difference is $-2$. Indeed both lower
bounds on $e$ hold for all sufficiently large $e$. The same
argument carries every fixed finite defect valuation to arbitrary
high ternary positions.

\subsection{The frequency of an exactly zero ternary defect}
\label{sec:exactzeroTernaryIV}
The convention $v_3(0)=+\infty$ is relevant since
$A_\delta(3)=A_\delta(1)=3$. The following estimate deals with
that value separately from the finite offsets.

\begin{proposition}\label{prop:exactzeroTernaryIV}
There is an absolute constant $C>0$ such that, for every $X\ge3$,
\[
 \#\{1\le n\le X: A_\delta(3n)=A_\delta(n)\}
                 \le C X/\log X.
\]
Consequently, at each fixed height the exactly zero defects have
natural density zero, also within either ternary unit class.
\end{proposition}
\begin{proof}
Write $a_n=A_\delta(n)$ and set $u_n=n^{3/2}a_n/9^n$ for $n\ge1$.
At $n\ge2$ the recurrence \eqref{d:eq:Adelta-rec} gives
\[
 u_{n+1}=c_n u_n-d_n u_{n-1},\qquad
 c_n=\frac{(7+3z_n)\sqrt{4+z_n}}9,\quad
 z_n=\frac1{n(n+1)},\quad
 d_n=(1-n^{-2})^{-3/2}.
\]
Indeed $(2n+1)/\sqrt{n(n+1)}=\sqrt{4+z_n}$ and
$(7n^2+7n+3)/(n(n+1))=7+3z_n$. Hence
$c_n=14/9+O(n^{-2})$ and $d_n=1+O(n^{-2})$.
Let $T$ be the matrix with rows $(14/9,-1)$ and $(1,0)$, and let
$T_n$ be the one with rows $(c_n,-d_n)$ and $(1,0)$.
The eigenvalues of $T$ are $\rho=(7+4\sqrt{-2})/9$ and its conjugate,
distinct complex numbers of modulus one. Therefore $T^n$ is bounded
in matrix norm for every integer $n$. If $X_n=(u_n,u_{n-1})^{\mathsf t}$,
then $Y_n=T^{-n}X_n$ satisfies $Y_{n+1}=(I+E_n)Y_n$, where
$E_n=T^{-(n+1)}(T_n-T)T^n=O(n^{-2})$ in matrix norm.
The products $(I+E_k)\cdots(I+E_2)$ have bounded norms since
$\prod_{k\ge2}(1+\|E_k\|)$ converges. Their successive differences
are consequently $O(k^{-2})$. They converge to a limit with error
$O(k^{-1})$. Its determinant is $\prod_{k\ge2}d_k>0$, because
each factor is positive and $d_k=1+O(k^{-2})$. The limit is invertible.
Since $X_2\ne0$, we obtain $Y_n=Y_\infty+O(n^{-1})$ for a nonzero
real vector $Y_\infty$. Write $\rho=\exp(i\theta)$.
The first component of $T^nY_\infty$ is a real solution of the
constant recurrence with roots $\rho,\overline\rho$, so there exist
$R>0$ and $\phi\in\mathbb R$ with
\[
             u_n=R\cos(n\theta+\phi)+O(n^{-1}).
\]
The amplitude is positive because a vanishing first component at
successive indices would make the entire vector zero.

If $a_{3n}=a_n$, the definition gives
$|u_{3n}|=3^{3/2}9^{-2n}|u_n|$. Boundedness of $u_n$ thus yields
$|\cos(3n\theta+\phi)|\le C_0/n$ for an absolute $C_0$.
Take two such indices $X^{1/2}\le n_1<n_2\le X$ and set $h=n_2-n_1$.
Since $|e^{2it}+1|=2|\cos t|$, the triangle inequality shows
$|\rho^{6h}-1|\le4C_0 X^{-1/2}$.
The number $\rho$ is not a root of unity: otherwise
$\rho+\rho^{-1}=14/9$ would be a rational algebraic integer.
The difference $(7+4\sqrt{-2})^{6h}-9^{6h}$ is therefore a nonzero
member of $\mathbb Z[\sqrt{-2}]$. Its squared absolute value is a
positive integer, which gives $|\rho^{6h}-1|\ge9^{-6h}$.
For all sufficiently large $X$, taking
$L=\lfloor\log X/(24\log9)\rfloor$ yields
$9^{-6L}\ge X^{-1/4}>4C_0X^{-1/2}$. Thus $h>L$. There are at most
$1+X/L$ eligible indices in $[X^{1/2},X]$ and at most $X^{1/2}$
smaller indices, proving the asserted bound. Restricting $n$ to
$n=3^s m$ with $s$ fixed, or further to $m\equiv b\pmod3$, preserves
the stated density-zero conclusion.
\end{proof}

\section{Ternary valuations for the two-dimensional sequence}
\subsection{All ternary precisions and separated digits for the \texorpdfstring{$\zeta$}{zeta} branch}
\label{sec:zetaprecisionmatrix}
Write $Z_n=A_\zeta(n)$ and $\Delta^\zeta_r(m)=Z_{3^r m}-Z_{3^{r-1}m}$ for $r,m\ge1$.
For a Laurent polynomial $f$ in three commuting variables, let $\operatorname{CT}f$
be the coefficient of $x^0y^0z^0$. Define
\[
 L(x,y,z)=\frac{(1+x)(x+(1+y)(1+z))(y+1+z)}{xyz}.
\]
Then $Z_n=\operatorname{CT}L^n$. Indeed in \eqref{z:eq:zeta-sum}
keep one factor $\binom nj$ and the factor $\binom ni$ as summation weights.
Express the remaining three coefficients as the constant terms of
$(1+x)^nx^{-j}$, $(1+y)^j y^{-i}$, and $(1+z)^{i+j}z^{-n}$,
respectively. The $i,j$ sums can now run from zero to $n$ because
the excluded binomial coefficients vanish. Summing in $j$ gives
$(1+(1+y)(1+z)/x)^n$, and summing in $i$ gives $(1+(1+z)/y)^n$.
Combining with the common factor $(1+x)^nz^{-n}$ proves the claim.
All exponents of $L$ in each individual variable belong to $\{-1,0,1\}$.

\begin{proposition}\label{prop:zetaprecisionmatrix}
Fix $h\ge1$, put $q=3^{h-1}$ and $P=L^q$, with coefficients taken in
$\mathbb Z/3^h\mathbb Z$. Let $\mathcal C_3$ send a monomial with
exponent vector $u\in\mathbb Z^3$ to the monomial with exponent vector
$u/3$ if every coordinate is divisible by three, and to zero otherwise.
Define three linear maps by
\[
                        T_d(f)=\mathcal C_3(fP^d)\qquad(d=0,1,2).
\]
For any $n\ge0$ write $n=qM+e$, $0\le e<q$. If $M$ has
ternary digits $d_0,\ldots,d_{a-1}$, read from least to most significant, then
\[
       Z_n\equiv\operatorname{CT}
       (T_{d_{a-1}}\cdots T_{d_1}T_{d_0})(L^e)\pmod{3^h}.
\]
For $M=0$ the product of maps is the identity. All three maps act on
a free module with basis the $(2q+1)^3$ monomials in $[-q,q]^3$.
Applying the formula to the two indices of $\Delta^\zeta_r(m)$
gives a finite divisibility test at every precision, including when
its first universal digit vanishes.
\end{proposition}
\begin{proof}
For any integral Laurent polynomial $F$, write
$F^3=F(x^3,y^3,z^3)+3G$ with integral $G$ by the multinomial theorem.
Cubing a congruence modulo $3^i$ gives the congruence of the cubes
modulo $3^{i+1}$ when $i\ge1$. Apply this $h-1$ times to get
$P^3\equiv P(x^3,y^3,z^3)\bmod 3^h$.
For $M=3b+d$, the coefficient of the constant monomial in
$fP^M$ is therefore congruent to that of
$fP^d P(x^3,y^3,z^3)^b$. Only exponents divisible by three
in all coordinates of $fP^d$ can contribute. Dividing those exponents
by three gives $\operatorname{CT}\,T_d(f)P^b$. Iteration proves the formula.
If $f$ is supported on $[-q,q]^3$, then the support of $fP^d$ is contained
in $[-3q,3q]^3$, so applying $\mathcal C_3$ keeps the output in $[-q,q]^3$.
The initial $L^e$ lies in the same box. This is a direct constant-term
congruence scheme in the sense of Straub \cite{StraubSchemes}; the polynomial
and the three explicit maps above are for the sequence in \eqref{z:eq:zeta-sum}.
\end{proof}

\begin{theorem}\label{thm:zetaAllTernaryLevels}
Fix $r\ge1$. Among positive $m$ prime to three the finite values of
$v_3(\Delta^\zeta_r(m))$ are exactly $3r-1+j$ for $j=0,1,2,\ldots$.
The value $3r-1$ occurs exactly at $m=1$. For each $j\ge1$ infinitely
many $m\equiv1\bmod3$ attain $3r-1+j$.

More precisely, let $a,u,e,h$ be positive integers with $a<3^{e-h+1}$. Then
\[
 \Delta^\zeta_r(3^eu+a)\equiv
       Z_{3^{e+r-1}u}\,\Delta^\zeta_r(a)\pmod{3^h}.
\]
If $v=v_3(\Delta^\zeta_r(a))$ is finite and $u=1$, any
$e\ge v+1+\lceil\log_3(a+1)\rceil$ gives
$v_3(\Delta^\zeta_r(3^e+a))=v+1$.
\end{theorem}
\begin{proof}
Take $b\ge h$. Apply the preceding cubing argument first at
$(x,y,z)$ and then at its successive coordinatewise cubes. With
$d=3^{b-h+1}$ this gives
$L^{3^b u}\equiv L(x^d,y^d,z^d)^{3^{h-1}u}\bmod3^h$;
the precisions used are $b,b-1,\ldots,h$.
Every exponent on the right belongs to $d\mathbb Z^3$.
For $0\le i<d$ the support of $L^i$ lies in $[-i,i]^3$,
whose only point in $d\mathbb Z^3$ is zero. Hence
\[
                   Z_{3^b u+i}\equiv Z_{3^b u}\,Z_i\pmod{3^h}.
\]
The hypothesis $a\ge1$ ensures $e\ge h$. Take successively
$(b,i)=(e+r,3^r a)$ and $(e+r-1,3^{r-1}a)$.
At both indices the strict inequality $i<d$ follows from the hypothesis
on $a$. The difference of the two upper factors $Z_{3^{e+r}u}-Z_{3^{e+r-1}u}$
vanishes modulo $3^h$ by Corollary~\ref{cor:explicitTernaryIV}, absorbing
any power of three in $u$ into the height. Subtraction gives the desired
transfer. For $u=1$ the upper factor is $3\bmod9$ by the proof of
Corollary~\ref{cor:explicitTernaryIV}. Set $h=v+2$. The lower bound on
$e$ gives $3^{e-h+1}\ge a+1$, so the product has valuation $v+1<h$
and the congruence determines the valuation exactly.

Start at $a=1$. Corollary~\ref{cor:explicitTernaryIV} gives valuation
$3r-1$ there and strictly larger valuation for all other units.
Each application of the preceding construction appends a separated digit one
and raises the valuation by one. It preserves the unit residue of $a$.
Taking the final exponent $e$ arbitrarily large gives infinitely many
distinct multipliers at every positive offset. Finally all $Z_n$ are positive,
and $Z_{n+1}>Z_n$ for $n\ge1$: the coefficient
$(2n+1)(9n^2+9n+3)/(n+1)^3$ in \eqref{z:eq:zeta-rec} exceeds one,
and the second coefficient is positive. Thus every increment in the
theorem is in fact nonzero.
\end{proof}

\begin{corollary}\label{cor:zetaSecondClassIV}
At fixed height $r\ge1$ the valuations in the class $m\equiv2\bmod3$
form an interval of integers $[k_r,\infty)$. Each integer strictly
above $k_r$ occurs infinitely often. The endpoint $k_r$ is effectively
computable and satisfies
$3r\le k_r\le v_3(\Delta^\zeta_r(2))$. Theorem~\ref{th:zeta-min-all-IV} below computes this endpoint explicitly and gives its unique minimizer.
\end{corollary}
\begin{proof}
Strict increase gives a finite upper bound from $m=2$. The first
universal digit vanishes throughout this class, proving the lower
bound. A smallest attained valuation therefore exists, and appending
a single separated digit one to a minimizing multiplier preserves its
class. Repeating the construction in Theorem~\ref{thm:zetaAllTernaryLevels}
gives every greater valuation infinitely often.

For the finite computation, examine $h=3r+1,3r+2,\ldots,
v_3(\Delta^\zeta_r(2))+1$ in order. For each $h$, compute the pair
$(Z_{3^rm},Z_{3^{r-1}m})$ modulo $3^h$ by the two copies of
Proposition~\ref{prop:zetaprecisionmatrix} reading the same digits of $m$.
In its first $h-1$ input places a copy stores the low-digit integer $e$;
thereafter it stores the vector of coefficients of the current $f$.
The two copies start with $r$ and $r-1$ zero digits, respectively.
Read a common digit two, then allow any finite string on $\{0,1,2\}$.
These strings give precisely the positive $m$ of the required class,
allowing leading zero digits. At the end of a string a copy still
collecting $e$ pads with zero digits, while further zero digits in a
completed copy preserve the constant term because
$\operatorname{CT}\mathcal C_3(f)=\operatorname{CT}f$.
The stored position, the low digits and the coefficient vectors all
range over finite sets. List the reachable pairs of states by the three
possible next digits until no new pair occurs. A discrepancy between
their output constants occurs exactly when some increment is nonzero
modulo $3^h$. The first $h$ giving a discrepancy is $k_r+1$.
\end{proof}

\begin{corollary}\label{cor:zetaTernaryDensity}
For each integer $h\ge1$, there is $\eta_h>0$ such that
\[
 \#\{1\le n\le X:3^h\nmid Z_n\}=O_h(X^{1-\eta_h}).
\]
At each fixed height $r$, the multipliers in either unit class with
$v_3(\Delta^\zeta_r(m))<h$ likewise number $O_{r,h}(X^{1-\eta_h})$
among $1\le m\le X$. In particular each prescribed finite valuation has
natural density zero.
\end{corollary}
\begin{proof}
Let $l=2h+1$ and partition the ternary digits of $n$ into adjacent
blocks of length $l$, starting at the least significant end. Mark a
block if its central digit is one and the other $2h$ digits are zero.
For a marked block with central position $j$, write
$n=3^{j+h+1}u+3^j+a$. Its lower zeros imply $0\le a<3^{j-h}$.
The coefficient factorization in the proof of
Theorem~\ref{thm:zetaAllTernaryLevels} can first be applied above the
central digit, since the upper cut has $b=j+h+1$ and
$3^j+a<3^{j+2}=3^{b-h+1}$. For the lower cut $b=j\ge h$ and
$a<3^{j-h+1}$. The result is
\[
 Z_n\equiv Z_{3^{j+h+1}u}\,Z_{3^j}\,Z_a\pmod{3^h}.
\]
This also holds if either remaining piece is zero, since $Z_0=1$.
Repeating at all marked blocks isolates one factor $Z_{3^j}$ for each.
Every such factor is divisible by three by the proof of
Corollary~\ref{cor:explicitTernaryIV}. Thus $h$ marked blocks suffice
for $3^h\mid Z_n$.

Among the $3^{lk}$ strings of $k$ blocks, at most
$\sum_{a=0}^{h-1}\binom{k}{a}(3^l-1)^{k-a}$ have fewer than $h$
marked blocks, with $\binom{k}{a}=0$ for $a>k$. For
$k=\lceil\log(X+1)/(l\log 3)\rceil$, these strings include every
exceptional $n\le X$ after padding its most significant end with zeros.
Their number is $O_h(k^{h-1}(3^l-1)^k)$. Since
$\log(3^l-1)/(l\log 3)<1$, the stated power saving follows.
Apply this estimate at $3^rX$ and $3^{r-1}X$ to the two terms of the
increment. If their difference is nonzero modulo $3^h$, at least one
of them is nonzero modulo $3^h$. This proves the same bound for both
unit classes. 
\end{proof}

The examples below distinguish the set of possible values from their
assignment to an individual multiplier. The first construction at height
one starts at $a=1$ with valuation two. Taking $e=4$ gives $m=82$ with
valuation three; taking $e=9$ on the next step gives $m=19\,765$ with
valuation four. At height two $m=1+3^7=2\,188$ has valuation six.
At $m=1096\equiv1\bmod3$ the candidate value $v_3(Z_m)+3r-2$ already fails at height one. Direct evaluation of
\eqref{z:eq:zeta-sum} gives
\[
 Z_{1096}\equiv66\,961\,566,\qquad
 \Delta^\zeta_1(1096)\equiv43\,046\,721=3^{16}\pmod{3^{17}}.
\]
The first residue has valuation fourteen, giving fifteen for the candidate
and sixteen for the actual increment. At $m=41\equiv2\bmod3$ the
normalized valuation changes after height two. The two increments at
heights two and three are respectively $-3^{12}$ and $2\cdot3^{16}$ modulo $3^{17}$.
Thus the normalized valuations are six and seven. Both calculations can
also be checked by the integral recurrence \eqref{z:eq:zeta-rec}.

\subsection{A factorial expansion for the ternary increment of \texorpdfstring{$\zeta$}{zeta}}
\label{sec:zetastableheight}
Let $Z_n$ denote the sequence from \eqref{z:eq:zeta-rec} and put
$\Delta^{\zeta}_r(m)=Z_{3^rm}-Z_{3^{r-1}m}$. For $k\ge0$ put
\[
 \mathcal H_k=\frac{(2k)!(3k)!}{(k!)^5}
     =\binom{2k}{k}\binom{3k}{k,k,k}.
\]
Let $s_3(k)$ be the sum of the base-three digits of $k$. The valuation
$\nu_\zeta(k)=v_3(\mathcal H_k)$ is given by
\begin{equation}\label{eq:zetastableweight}
 \nu_\zeta(k)=\frac{4s_3(k)-s_3(2k)}2
     =s_3(k)+v_3\binom{2k}{k}.
\end{equation}
Indeed $v_3(k!)=(k-s_3(k))/2$ and $s_3(3k)=s_3(k)$. In particular
$\nu_\zeta(3k)=\nu_\zeta(k)$.

\begin{lemma}\label{lem:zetastablegf}
For $n\ge0$ we have
\begin{equation}\label{eq:zetastablegeneralcoef}
 Z_n=\sum_{0\le k\le n/3}3^{n-3k}\mathcal H_k
 [u^{n-3k}]\frac{(1-2u-2u^2)(1-u^3)^{n+k}}{(1-u)^{2n+1}}.
\end{equation}
Here $[u^j]$ denotes extraction of the coefficient of $u^j$.
\end{lemma}
\begin{proof}
The algebraic pullback underlying this expansion is related to the
correspondence of Almkvist, van Straten and Zudilin
\cite[Theorem~4.1 and Eqs.~(4.8), (4.12), (4.14)]{AVSZClausen2011}
via the quadratic transformation and Clausen's square identity
\cite[Eqs.~15.8.18 and 16.12.2]{DLMFClausen}.
We verify the specific pullback directly from the recurrence. Write
$E=1+3t+9t^2$, $x=t(1-3t)/E$, $y=t^3(1-27t^3)$,
$\mathcal H(y)=\sum_{k\ge0}\mathcal H_ky^k$ and $\theta_z=z\,d/dz$.
The quotient $\mathcal H_{k+1}/\mathcal H_k=6(2k+1)(3k+1)(3k+2)/(k+1)^3$
shows that $[\theta_y^3-6y(2\theta_y+1)(3\theta_y+1)
(3\theta_y+2)]\mathcal H=0$. By \eqref{z:eq:zeta-rec} the generating function
$Z(x)=\sum_{n\ge0}Z_n x^n$ satisfies
\[
 \left[\theta_x^3-x(2\theta_x+1)(9\theta_x^2+9\theta_x+3)
              -27x^2(\theta_x+1)^3\right]Z(x)=0 .
\]
Here are explicit details for the rational change of variables. Put
$D=18t^2+6t-1$, $d=x/x'=t(3t-1)E/D$ and
$e=y'/y=3(54t^3-1)/(t(3t-1)E)$, where primes denote $d/dt$.
To expand $\theta_x^i(E\mathcal H)$ in the basis $\theta_y^j\mathcal H$, start with
$A_{0,0}=E$ and set
$A_{i+1,j}=d(A'_{i,j}+e A_{i,j-1})$, with out-of-range
entries zero. The four coefficients of the differential equation for $Z$,
in increasing order of differentiation, are
\[
 (b_0,b_1,b_2,b_3)=(-3x-27x^2,-15x-81x^2,-27x-81x^2,1-18x-27x^2).
\]
After the three indicated differentiations their pullbacks are
\[
 \left(\sum_{i=j}^3b_iA_{i,j}\right)_{j=0}^3
 =\frac{27(54t^3-1)}{ED}(-12y,-78y,-162y,1-108y).
\]
The tuple on the right consists of the coefficients of the displayed
operator for $\mathcal H$. Consequently $E \mathcal H(y)$ solves the differential
equation for $Z$ as a series in $x$, and its constant coefficient is one.
The recurrence determines each subsequent coefficient uniquely; hence
$Z(x)=E \mathcal H(y)$.

A coefficient in $x$ is the constant term in $t$ of
$Z(x(t))x(t)^{-n}t x'(t)/x(t)$ by formal change of variable
in a residue (alternatively check on each monomial $x^i$).
With $u=3t$ one has
\[
 E\,\frac{t x'}{x}=\frac{1-2u-2u^2}{1-u},\qquad
 x^{-n}=t^{-n}\frac{(1-u^3)^n}{(1-u)^{2n}},\qquad
 y^k=t^{3k}(1-u^3)^k.
\]
Substitution yields \eqref{eq:zetastablegeneralcoef}.
\end{proof}

For $j\ge0$ and integer $N\ge j$ define the integer
\[
 P_j(N)=[u^{3j}]\frac{(1-2u-2u^2)(1-u^3)^{4N-j}}{(1-u)^{6N+1}} .
\]
The same expression defines a rational polynomial in $N$ for fixed $j$,
by the binomial expansions through degree $3j$. Equation
\eqref{eq:zetastablegeneralcoef} at $n=3N$ becomes
\begin{equation}\label{eq:zetastableendpoint}
 Z_{3N}=\mathcal H_N+\sum_{j=1}^{N}27^j \mathcal H_{N-j}P_j(N).
\end{equation}

For explicit polynomial calculations another expression for the same coefficients is convenient. Define $D(v)=1+3v+3v^2$. For $N\ge0$ and $0\le k\le N$, substituting $u=v/(1+v)$ in the residue for $P_k(N)$ gives
\begin{align}
 C_k(N)&=[v^{3k}](1-3v^2)D(v)^{4N-k}(1+v)^{6k-6N-2}=P_k(N),\label{lem:zetaEndpointNew}\\
 Z_{3N}&=\sum_{k=0}^{N}27^k\mathcal H_{N-k}C_k(N).\label{eq:zetaEndpointNew}
\end{align}
Indeed $1-u^3=D(v)/(1+v)^3$, $1-u=1/(1+v)$,
$1-2u-2u^2=(1-3v^2)/(1+v)^2$, and
$du/u^{3k+1}=(1+v)^{3k-1}\,dv/v^{3k+1}$.
Multiplication gives the displayed exponent of $1+v$.

\subsection{Effective stabilization at a fixed multiplier}
\label{sec:zetaEndpointNew}
\begin{lemma}\label{lem:zetaFactorialRatioNew}
If $N=3^s m$, $3\nmid m$ and $s\ge1$, then
\begin{equation}
 \frac{\mathcal H_{3N}}{\mathcal H_N}\equiv 1+450N^3\pmod{3^{3s+5}} .
 \label{eq:zetaEndpointRatio}
\end{equation}
\end{lemma}

\begin{proof}
Define $B(b)=\prod_{i=0}^{b-1}(3i+1)(3i+2)$ for $b\ge0$.
Removing the multiples of three from the factorials gives
\[
 \frac{\mathcal H_{3N}}{\mathcal H_N}=\frac{B(2N)B(3N)}{B(N)^5},\qquad
 B(b)=2^b\prod_{i=0}^{b-1}\left(1+\frac92 i(i+1)\right).
\]
The powers of two cancel. For $\ell\ge1$ put
$S_\ell(b)=\sum_{i=0}^{b-1}(i(i+1))^\ell$.
The $3$-adic logarithm of the displayed quotient is
\begin{equation}
 \sum_{\ell\ge1}\frac{(-1)^{\ell+1}}{\ell}
     \left(\frac92\right)^\ell
     \bigl(S_\ell(2N)+S_\ell(3N)-5S_\ell(N)\bigr).
 \label{eq:zetaEndpointLog}
\end{equation}
The polynomial $S_\ell(b)$ is odd in $b$.
Indeed its forward difference is $(b(b+1))^\ell$, invariant under
$b\mapsto-b-1$, and $S_\ell(0)=0$. Its coefficients have denominators
dividing $(2\ell+1)!$. To see this, expand the integer polynomial
$(i(i+1))^\ell$ in the integer-valued basis $\binom{i}{j}$.
The coefficients are its integer forward differences at zero.
Summation replaces each $\binom i j$ by $\binom b{j+1}$
with $j+1\le2\ell+1$.
Because $v_3((2\ell+1)!)\le\ell$, multiplication by
$(9/2)^\ell/\ell$ leaves every coefficient with valuation at least
$\ell-v_3(\ell)$, which tends to infinity and is at least four for
$\ell\ge4$. In \eqref{eq:zetaEndpointLog} the linear monomial cancels.
Every remaining monomial of odd degree $j\ge3$ is multiplied by
$2^j+3^j-5$, a multiple of three. Its value at $N$ is therefore
a multiple of $3^{3s+5}$ for $\ell\ge4$.

For the remaining terms the power sums, in order, are
\[
 \frac{b(b^2-1)}3,\qquad
 \frac{b(b^2-1)(3b^2-2)}{15},\qquad
 \frac{b(b^2-1)(15b^4-27b^2+8)}{105}.
\]
Each follows by forward differencing and checking the value at zero.
Their contributions to \eqref{eq:zetaEndpointLog} are respectively
\[
 45N^3,\qquad -\frac{81}4N^3(27N^2-5),\qquad
 \frac{243}4N^3(165N^4-54N^2+5).
\]
Their sum is $450N^3-(15309/4)N^5+(40095/4)N^7$.
The last two coefficients are divisible by $3^5$ in $\mathbb Z_3$.
Thus the logarithm equals $450N^3$ modulo $3^{3s+5}$ and has
valuation $3s+2$. If $v_3(y)=b\ge1$, then
$v_3(\exp(y)-1-y)\ge2b$: for $j\ge2$,
$v_3(j!)\le (j-1)/2$ and the quadratic denominator is a unit.
Here $2(3s+2)\ge3s+5$ since $s\ge1$, proving
\eqref{eq:zetaEndpointRatio}.
\end{proof}

\begin{theorem}\label{thm:zetaEffectiveEndpointNew}
Fix $m\ge1$ with $3\nmid m$, an integer $s\ge2$, and
$N=3^s m$. Let $0\le t\le \nu_\zeta(m)$ be an integer and put
$K=s+\lfloor(t+4)/3\rfloor$. If $2K-1<3^s$, then
\begin{equation}
 Z_{9N}-Z_{3N}
 \equiv 3^4\frac{439}{80}\mathcal H_N N^3
                 \pmod{3^{3s+t+5}}.
 \label{eq:zetaEffectiveEndpointNew}
\end{equation}
In particular the conclusion holds for all $s\ge2$ with
$t=\min\{\nu_\zeta(m),3\}$. For every fixed $m$, it holds with $t=\nu_\zeta(m)$
at all heights $r=s+2$ satisfying the displayed condition, so that
\[
 v_3(\Delta^\zeta_r(m))=3r-2+\nu_\zeta(m).
\]
\end{theorem}

\begin{proof}
Both instances of \eqref{eq:zetaEndpointNew} may be cut after $k=K$:
$3(K+1)\ge3s+t+5$, while every coefficient in that formula is
an integer. The bound $2K-1<3^s$ implies $K\le N$.
For $1\le k\le K$ write $(x)_{\underline{k}}=\prod_{j=0}^{k-1}(x-j)$.
The relative factorial is
\begin{equation}
 \frac{\mathcal H_{N-k}}{\mathcal H_N}
 =\frac{(N)_{\underline{k}}^5}
 {(2N)_{\underline{2k}}(3N)_{\underline{3k}}}.
 \label{eq:zetaFallingNew}
\end{equation}
The initial factors give $N^3/6$. The other factors with top $N$ or
$2N$ have $v_3(aN-j)=v_3(j)$ since $1\le j\le2K-1<3^s$.
Those with top $3N$ have the same property because
$3K-1<3^{s+1}$.
Consequently
\[
 v_3\left(27^k\frac{\mathcal H_{N-k}}{\mathcal H_N}\right)=3s+E(k),\quad
 E(k)=3k-1+5v_3((k-1)!)-v_3((2k-1)!)-v_3((3k-1)!).
\]
The corresponding valuations with $N$ replaced by $3N$ are
$3(s+1)+E(k)$. Direct substitution gives $E(1)=2$, $E(2)=3$
and $E(3)=5$. For $k\ge4$ use
$v_3((3k-1)!)=k-1+v_3((k-1)!)$ and
$v_3((2k-1)!)\le k-1$ to obtain
$E(k)\ge k+1+4v_3((k-1)!)\ge5$.
As $v_3(\mathcal H_{3N})=v_3(\mathcal H_N)=\nu_\zeta(m)\ge t$, every term with $k\ge1$ in
$Z_{9N}$ and every term with $k\ge3$ in $Z_{3N}$ is zero at
the required precision. Thus we need only $\mathcal H_{3N}-\mathcal H_N$
and the two endpoint corrections in $Z_{3N}$.

For the coefficients of those corrections, expand the definition in
\eqref{lem:zetaEndpointNew}. A finite formula that evaluates them
using integer binomial coefficients is
\[
 C_k(N)=
 \sum_{\substack{i,j\ge0\\i+2j\le3k}}
 \binom{4N-k}{i+j}\binom{i+j}{j}3^{i+j}
 \left\{\binom{6k-6N-2}{3k-i-2j}
       -3\binom{6k-6N-2}{3k-i-2j-2}\right\},
\]
where a binomial coefficient with negative lower index is zero.
Collecting powers of $N$ gives
\begin{align*}
 C_1(N)&=36N^3-23N-2,\\
 10C_2(N)&=648N^6+972N^5-2610N^4-1935N^3-748N^2-737N-60.
\end{align*}
Define $A_i(N)=27^i C_i(N)\mathcal H_{N-i}/(\mathcal H_N N^3)$ for $i=1,2$.
By \eqref{eq:zetaFallingNew},
\[
 A_1(N)-\frac92
 =\frac{81N(2N^2+3N-4)}
 {2(2N-1)(3N-1)(3N-2)}
 \equiv0\pmod{3^5}.
\]
For $i=2$ use the exact rational expression
\[
 A_2(N)=
 \frac{729(N-1)^5C_2(N)}
 {6(2N-1)(2N-2)(2N-3)\prod_{j=1}^{5}(3N-j)} .
\]
At $N=0$ this expression is $81/80$ and has valuation four.
In each nonconstant linear factor $(aN-j)$ divided by its value
at zero, the error from one has valuation at least $s-1$, since
$v_3(j)\le1$. Also $C_2(0)=-6$ and
$C_2(N)/C_2(0)\equiv1\bmod 3^{s-1}$ by the explicit polynomial
with denominator ten. Thus $A_2(N)/(81/80)\equiv1\bmod 3^{s-1}$.
Since $s\ge2$, $A_2(N)\equiv81/80\bmod 3^5$.

Finally Lemma~\ref{lem:zetaFactorialRatioNew} shows that the surviving
difference is, modulo $3^{3s+t+5}$,
\[
 \mathcal H_N N^3\left(450-\frac92-\frac{81}{80}\right)
       =3^4\frac{439}{80}\mathcal H_N N^3 .
\]
For $t=\min\{\nu_\zeta(m),3\}$ we have $K\le s+2$; $2s+3<3^s$
for $s\ge2$. For fixed $m$, $2K-1<3^s$ eventually holds with
$t=\nu_\zeta(m)$, and $439/80$ is a $3$-adic unit. This proves the claimed
exact valuation.
\end{proof}

\paragraph{The height condition in the exact valuation formula.}
Write $Z_j=A_\zeta(j)$ and
$\mathcal H_j=(2j)!(3j)!/(j!)^5$. The eventual formula
$v_3(\Delta_r^\zeta(m))=3r-2+\nu_\zeta(m)$, where $\nu_\zeta(m)=v_3(\mathcal H_m)$,
admits explicit exceptions with $m\equiv2\pmod3$ at heights
three, four and five. Put $m_d=(3^d+1)/2$. Then
\begin{align}
 v_3\bigl(\Delta_3^\zeta(m_{15})\bigr)&=36,
      &3\cdot3-2+\nu_\zeta(m_{15})&=38,\label{eq:zeta-exception-r3-r5}\\
 v_3\bigl(\Delta_4^\zeta(m_{44})\bigr)&=96,
      &3\cdot4-2+\nu_\zeta(m_{44})&=99,\label{eq:zeta-exception-r4-r5}\\
 v_3\bigl(\Delta_5^\zeta(m_{125})\bigr)&=262,
      &3\cdot5-2+\nu_\zeta(m_{125})&=264.\label{eq:zeta-exception-r5-r5}
\end{align}
At height two, $m=41$ has weight $\nu_\zeta(41)=9$, and $Z_{369}-Z_{123}\equiv2\cdot3^{12}
\pmod{3^{13}}$, whereas the extrapolation would give $13$.

Here is a finite certificate for the three larger examples. Put
$s=r-2$, $N=3^sm_d$, $w=\nu_\zeta(m_d)=\nu_\zeta(N)=\nu_\zeta(3N)$,
$h=3s+5$, $M=w+h$ and $K=\lfloor(M-1)/3\rfloor$.
For $J=N,3N$, use the finite expansion
\[
 Z_{3J}=\sum_{k=0}^J27^k\mathcal H_{J-k}C_k(J),\qquad
 C_k(J)=[v^{3k}](1-3v^2)(1+3v+3v^2)^{4J-k}
                           (1+v)^{6k-6J-2}.
\]
Each summand with $k>K$ vanishes modulo $3^M$.
To compute the remaining terms using only units in denominators, put
\[
 d_0=1,\qquad d_k=d_{k-1}
 \frac{(J-k+1)^3}{6(2J-2k+1)(3J-3k+2)(3J-3k+1)}.
\]
Thus $d_k=\mathcal H_{J-k}/\mathcal H_J$. The product $3^{w+3k}d_k$ belongs to
$\mathbb Z_{(3)}$, since its valuation is $3k+\nu_\zeta(J-k)$.
Summing the residues $3^{w+3k}d_kC_k(J)$ modulo $3^M$ gives
$3^w Z_{3J}/\mathcal H_J$ modulo $3^M$.

For explicit coefficient extraction set $e=4J-k$, $a_{-1}=0$,
$a_0=1$ and
\[
 i a_i=3(e-i+1)a_{i-1}+3(2e-i+2)a_{i-2}\quad (i\ge1).
\]
This is the coefficient recurrence obtained by differentiating
$(1+3v+3v^2)^e$. With $a_{-2}=0$ as well, the required coefficient is
\[
 C_k(J)=\sum_{i=0}^{3k}(a_i-3a_{i-2})\binom{6k-6J-2}{3k-i}.
\]
For a negative upper index use
$\binom{-t}{b}=(-1)^b\binom{t+b-1}{b}$. The following entries are
residues modulo $3^h$. In the two middle columns, first form the
integral sum modulo $3^M$ just described and then divide its
representative by $3^w$.
\[
\begin{array}{c|r|r|r|r|r|r|r|r}
 r&d&w&h&K&Z_{3N}/\mathcal H_N& Z_{9N}/\mathcal H_{3N}&450N^3&
 \Delta_r^\zeta(m_d)/\mathcal H_N\\\hline
 3&15&31&8&12&1459&1&3159&1701\\
 4&44&89&11&33&126847&1&85293&135594\\
 5&125&251&14&88&531442&1&2302911&1771470
\end{array}
\]
The weights may also be read off in base three. The digits of $m_d$
are $d-1$ ones followed by a two, so $s_3(m_d)=d+1$ while
$s_3(2m_d)=2$. Hence $\nu_\zeta(m_d)=(4(d+1)-2)/2=2d+1$.
The factorial-ratio congruence gives $\mathcal H_{3N}/\mathcal H_N\equiv1+450N^3
\bmod3^h$. The final column is therefore
$(1+450N^3)(Z_{9N}/\mathcal H_{3N})-Z_{3N}/\mathcal H_N$.
In the first row $1701=7\cdot3^5$. In the second row,
$135594\equiv-41553=-19\cdot3^7\pmod{3^{11}}$.
In the third, $1771470=10\cdot3^{11}$.
Adding $w$ proves the three displayed valuations. The smaller
height-two example follows directly by applying the three-term
recurrence through index $369$.

For an independent computation one can use the original $u$ coordinate
in \eqref{eq:zetastableendpoint}. Write $b_t=\binom{6J+t}t$ for $t\ge0$
and $b_t=0$ for $t<0$. Expanding $(1-u^3)^{4J-k}$ first gives
\[
 C_k(J)=\sum_{i=0}^k(-1)^i\binom{4J-k}{i}
 (b_{3k-3i}-2b_{3k-3i-1}-2b_{3k-3i-2}).
\]
The script \texttt{verify\_zeta\_large\_exceptions.py} uses this sum
and \eqref{eq:zetaFallingNew} to check all three rows.

\subsection{Failure of uniform stabilization at every ternary height}
\label{sec:zetaReflection}
The preceding examples extend to a family at each height. Here
$m_d=(3^d+1)/2$ has weight $2d+1$. Define integers
\[
 \lambda_0=2,\qquad
 \lambda_a=4a+\frac{3^{a+1}-1}{2}\quad(a\ge1).
\]
\begin{theorem}\label{thm:zetaReflection}
For every $r\ge1$ and $d\ge\max(3,\lambda_{r-1})$,
\[
 v_3(\Delta^\zeta_r(m_d))=d+\lambda_{r-1}.
\]
At every fixed height the discrepancy from $3r-2+\nu_\zeta(m)$
is unbounded below, even within $m\equiv2\bmod3$.
Every sufficiently negative integer discrepancy occurs at infinitely
many multipliers in this class.
\end{theorem}
\begin{proof}
\emph{A limiting recurrence at a half-integer.}
Put $J_l=(3^l-1)/2$ for $l\ge0$. Its $l$ digits are all ones, so
$\nu_\zeta(J_l)=l$. For each fixed integer $i$ we first show that
\[
 U_i=\lim_{l\to\infty}\frac{Z_{3J_l+1+i}}{\mathcal H_{J_l}}
\]
exists in $\mathbb Q_3$. We take $l$ large enough for the index to
be nonnegative. In \eqref{eq:zetastablegeneralcoef} put $J=J_l$,
$n=3J+1+i$, $k=J-j$ and $b=1+i+3j$. The normalized term is
\[
 3^b\,\frac{\mathcal H_{J-j}}{\mathcal H_J}\,
 [u^b](1-2u-2u^2)(1-u^3)^{4J+1+i-j}(1-u)^{-6J-3-2i},
 \qquad b\ge0,\quad j\le J .
\]
At fixed $j$ the coefficient is a polynomial in $J$ over $\mathbb Q$
and is integral on $\mathbb Z_3$ by continuity. For $j\ge0$ the ratio is
\[
 \prod_{t=0}^{j-1}
 \frac{(J-t)^3}{6(2J-2t-1)(3J-3t-1)(3J-3t-2)}.
\]
All factors have nonzero limits at $J=-1/2$. For each of the finitely
many $j<0$ use the inverse product with $t=j,\ldots,-1$.
The factor $2J+1$ at $t=-1$ then lies in the numerator and tends to
zero, while all denominator factors have nonzero limits.
For $0\le j\le J$ we have
$s_3(J-j)\ge l-s_3(j)$ and
$s_3(2J-2j)=2l-s_3(2j)$ by digit complementation.
Thus $\nu_\zeta(J-j)-l\ge-2s_3(j)$, and the valuation of the term is
at least $1+i+3j-2s_3(j)\ge1+i+j$. This uniform bound tends to
infinity. It proves convergence by first taking a fixed finite prefix.
Only $j\ge0$ contributes to the limit.

In \eqref{z:eq:zeta-rec} let $n=3J_l+1+i$, divide by
$\mathcal H_{J_l}$ and pass to the limit. Since $n\to i-1/2$,
\[
 (i+1/2)^3 U_{i+1}=2i(9i^2+3/4)U_i+27(i-1/2)^3 U_{i-1}.
\]
Substitution of $-i$ shows that $(-27)^iU_{-i}$ satisfies the
same recurrence. At $i=0$ the recurrence gives $U_1=-27U_{-1}$.
The two solutions therefore agree at $0$ and $1$, and forward
recursion gives $U_i=(-27)^iU_{-i}$ for $i\ge0$.

\emph{The reflected valuations.}
For $i=-1$ the term $j=0$ equals one, and every $j\ge1$ has
valuation at least $j$, so $v_3(U_{-1})=0$.
Now fix $a\ge1$, and put $i_a=(3^a+1)/2$, $s=a-1$, $T=3^s$,
$K=(3^l-T)/2$. The reflected index is $3J_l+1-i_a=3K-1$.
Write $k=K-1-j$ with $j\ge0$. At $j=0$ the coefficient in the
factorial expansion is
\[
 [u^2](1-2u-2u^2)(1-u)^{1-6K}=3K(6K-5).
\]
It has valuation $s+1$ for $l>s$. Also
$s_3(K-1)=l+s-1$ and $s_3(2K-2)=2l-2$:
the first equality follows by subtracting one from $3^sJ_{l-s}$,
and the second by complementing $T+1$ in $3^l-1$.
Consequently $\nu_\zeta(K-1)-l=2s-1$. With the factor $3^2$
the normalized first term has valuation $3s+2$.

For $j\ge1$ the limiting coefficient is
\[
 [u^{3j+2}](1-3u+2u^3)(1-u^3)^{-2T-2-j}(1-u)^{3T}.
\]
Each contribution uses a positive exponent $b$ of $(1-u)^{3T}$
congruent to $1$ or $2$ modulo three. Since
$\binom{3T}b=(3T/b)\binom{3T-1}{b-1}$, its valuation is at least
$s+1$. The change in valuation from the powers of three and factorials,
relative to $j=0$, is
\[
 2j+3\sum_{t=1}^j v_3(T+2t)-\sum_{t=1}^j v_3(T+2t+1).
\]
Indeed the successive factorial quotients use $K-t\to-T/2-t$,
and the two factors $3(K-t)-1,3(K-t)-2$ are units.
The last sum is bounded by $v_3(j!)+\lfloor\log_3(4j+2)\rfloor$.
At each power of three at most $\lfloor j/3^b\rfloor+1$ indices
contribute, since the step is two. If $2t+1<T$, its valuation
determines that of $T+2t+1$, and otherwise $T+2t+1\le4j+2$.
The bound is strictly less than $2j$: for $j=1,2$ it is $1,2$,
respectively, and for $j\ge3$ use $4j+2<3^j$ and
$v_3(j!)\le(j-1)/2$. Thus the first term is the unique one of
smallest valuation. Reflection gives
\[
 v_3(U_1)=3,\qquad v_3(U_{i_a})=3i_a+3a-1\quad(a\ge1).
\]

\emph{A finite error bound.}
For $i\ge1$ and $l\ge1$, the part $j\ge0$ of the normalized sum
differs from $U_i$ by an element of $3^{l+2}\mathbb Z_3$.
Here are the precision details. A term with $j>J_l$ in the limit
has valuation at least $1+i+j\ge l+2$, since $J_l\ge l$.
For $1\le j\le J_l$ all linear factors in the ratio at $J=-1/2$
have valuation at most $\lfloor\log_3(6j+1)\rfloor\le j$,
as is seen by clearing the denominator two.
If $j<l$, each changes by a relative factor in $1+3^{l-j}\mathbb Z_3$,
so the change of the ratio times $3^b$ has valuation at least
$1+i+j+l-j\ge l+2$. If $j\ge l$ use the individual term bounds.
For $j=0$ the ratio is constant.
For the coefficient, changing an exponent by a multiple of $3^l$
changes coefficients through degree $b$ by multiples of
$3^{l-\lfloor\log_3 b\rfloor}$. This follows by multiplying by
$(1-u)^z$ or $(1-u^3)^z$ with $z\in3^l\mathbb Z_3$ and using
$\binom zt=(z/t)\binom{z-1}{t-1}$ for $1\le t\le b$.
As $b=1+i+3j<3^{i+j}$, the coefficient error times the remaining
factors has valuation at least
$1+i+j+l-\lfloor\log_3 b\rfloor\ge l+2$.
These estimates also apply to the limiting ratios by continuity.

Take $l=d+a-1$ and $i=i_a=(3^a+1)/2$ for $a\ge0$, so that
$3J_l+1+i=3^a m_d$. At $a=0$ no $j<0$ occurs.
For $a\ge1$ the terms with $j<0$ have $k=J_l-j$ of the form
\[
 k=3^{a-1}J_d+q,\qquad (3^{a-1}+1)/2\le q\le3^{a-1}.
\]
Indeed $1\le-j\le (3^{a-1}+1)/2$.
Writing $T=3^{a-1}$ gives $s_3(k)=d+s_3(q)$, also at $q=T$
because the low digit of $J_d$ is one. Moreover
$2k=3^{d+a-1}+2q-T$, so $s_3(2k)=s_3(2q)$, including $q=T$.
It follows that $\nu_\zeta(k)=2d+\nu_\zeta(q)\ge2d+1$.
After restoring $\mathcal H_{J_l}$ we obtain, for $d\ge3$,
\[
 v_3\bigl(Z_{3^a m_d}-\mathcal H_{J_l}U_{i_a}\bigr)
 \ \ge\ \begin{cases}2d,&a=0,\\ 2d+1,&a\ge1.\end{cases}
\]
The main term has valuation $d+\lambda_a$ by the reflected formulas.
Since $\lambda_r>\lambda_{r-1}$, at $d\ge\max(3,\lambda_{r-1})$
the lower index contributes the unique term of least valuation to
the increment. This proves the first assertion.

The discrepancy is $\lambda_{r-1}-3r+1-d$, which runs through all
sufficiently negative integers. To repeat any such value, append a
single digit one at an arbitrarily distant position $e$ by replacing
$m_d$ by $3^e+m_d$. Theorem~\ref{thm:zetaAllTernaryLevels} raises
the valuation by exactly one for sufficiently large $e$.
If $3^e>2m_d$ the digit sums of $m_d$ and $2m_d$ increase by one
and two respectively, so \eqref{eq:zetastableweight} raises the
weight by one as well. The unit class and discrepancy are unchanged.
\end{proof}

\subsection{The residue class two at heights two and three}
\label{sec:zetaSmallEndpointNew}
At heights two and three a single formula gives the first potentially nonzero digit for every multiplier in the second unit class.

\begin{proposition}\label{prop:zetaSmallEndpointNew}
For $r\in\{2,3\}$ and every integer $b\ge0$,
\[
 \Delta^\zeta_r(3b+2)\equiv
       3^{3r+1}(b-1)\mathcal H_{3b}\pmod {3^{3r+2}}.
\]
Thus the valuation in this class equals $3r+1$ precisely at $b=0$.
\end{proposition}

\begin{proof}
Write $m=3b+2$ and $R(a)=\mathcal H_{3a}/\mathcal H_a$. The logarithmic computation
in \eqref{eq:zetaEndpointLog} proves
$\log R(a)\equiv450a^3\bmod 3^5$ also for $3\nmid a$:
the contribution of each $\ell\ge4$ contains a factor $3^5$,
and the higher-degree terms of the first three summands do as well.
The logarithm lies in $9\mathbb Z_3$, so its exponential gives
\begin{equation}
 R(a)\equiv1+450a^3+\tfrac{450^2}{2}a^6\bmod 3^5,\qquad
 R(a)\equiv M(a):=1+450a^3\bmod27 .
 \label{eq:zetaInitialRatioNew}
\end{equation}
Define $F_i(x)=\mathcal H_{3x+i}/\mathcal H_{3x}$ for $i=1,2$ and integers $x\ge0$.
In the factorial quotients the numerator acquires $2i$ and $3i$
new factors, and the denominator acquires $i$ factors to the fifth power.
Cancelling the integral multiples of $3x+1$ and $3x+2$ gives
\begin{align*}
 F_1(x)&=\frac{6(6x+1)(9x+1)(9x+2)}{(3x+1)^3},\\
 F_2(x)&=\frac{108(2x+1)(6x+1)(9x+1)(9x+2)(9x+4)(9x+5)}
                  {(3x+1)^3(3x+2)^3}.
\end{align*}
In particular $v_3(F_1(x))=1$ and $v_3(F_2(x))=3+v_3(2x+1)$.

At height two expand $Z_{9m}-Z_{3m}$ by \eqref{eq:zetaEndpointNew}.
Both sums end at $k=2$ modulo $3^8$. For the upper sum,
$27\mathcal H_{3m-1}$ has valuation $v_3(\mathcal H_m)+5\ge8$ by
\eqref{eq:zetaFallingNew} at $N=3m$ and $k=1$.
Also $3m-2=3(m-1)+1$ has ternary digit sum at least two,
so $729\mathcal H_{3m-2}$ is a multiple of $3^8$.
Use $\mathcal H_{3m}-\mathcal H_m=\mathcal H_m(R(m)-1)$, $v_3(\mathcal H_m)\ge3$, and
\eqref{eq:zetaInitialRatioNew}. The result is
\[
 \Delta^\zeta_2(m)\equiv \mathcal H_{3b}(T_{2,0}+T_{2,1}+T_{2,2})\bmod 3^8,
\]
with
\begin{align*}
 T_{2,0}&=F_2(b)(450m^3+\tfrac{450^2}{2}m^6),&
 T_{2,1}&=-27F_1(b)C_1(m),&
 T_{2,2}&=-729C_2(m).
\end{align*}

At height three expand $Z_{27m}-Z_{9m}$ modulo $3^{11}$. Terms with
$k\ge4$ vanish in both sums. In the upper sum put $N=9m$.
For $k=1,2,3$ we have $2k-1<9$; the factorial valuations
$\nu_\zeta(m)+6+E(k)$ in the proof of Theorem~\ref{thm:zetaEffectiveEndpointNew}
are at least $3+6+2=11$. For the lower $k=3$ term,
the coefficient formula modulo three gives
\[
 C_3(3m)\equiv [v^9](1+v)^{16-18m}\equiv [v^9](1+v)^7=0\bmod3.
\]
Indeed the two exponents differ by a multiple of $27$ since
$m=3b+2$; $(1+v)^{27}\equiv1+v^{27}\bmod3$.
Also $\mathcal H_{3m-3}$ is divisible by three since $m>1$.
This disposes of $3^9\mathcal H_{3m-3}C_3(3m)$.

For the leading difference use Lemma~\ref{lem:zetaFactorialRatioNew}
at $N=3m$ and multiply by $\mathcal H_{3m}$ of valuation $\nu_\zeta(m)\ge3$.
This gives $450(3m)^3\mathcal H_{3m}$ modulo $3^{11}$.
Now $\mathcal H_{3m}=\mathcal H_{3b}F_2(b)R(m)$. In the lower corrections use
\[
 \mathcal H_{3m-j}=\mathcal H_{3(m-1)}F_{3-j}(m-1)
         =\mathcal H_{3b}F_1(b)R(m-1)F_{3-j}(m-1),\qquad j=1,2.
\]
The coefficient $450(3m)^3F_2(b)$ has valuation at least eight.
The two coefficients containing $R(m-1)$ likewise have valuation
at least eight, since
$v_3(F_2(m-1))=3+v_3(2m-1)\ge4$.
Consequently \eqref{eq:zetaInitialRatioNew} allows us to replace each
$R$ there by $M$. We have
\[
 \Delta^\zeta_3(m)\equiv \mathcal H_{3b}(T_{3,0}+T_{3,1}+T_{3,2})
                      \bmod 3^{11},
\]
where
\begin{align*}
 T_{3,0}&=450(3m)^3 F_2(b)M(m),\\
 T_{3,1}&=-27F_1(b)M(m-1)F_2(m-1)C_1(3m),\\
 T_{3,2}&=-729F_1(b)M(m-1)F_1(m-1)C_2(3m).
\end{align*}

To display the last cancellation for every $b$, clear unit denominators
using
\[
 d_2=10(3b+1)^3,\qquad
 d_3=5(3b+1)^3(9b+4)^3(9b+5)^3 .
\]
The following entries are $d_r T_{r,j}/3^{3r-1}$ modulo $27$.
They are obtained by substituting the two formulas for $F_i$ and the
two polynomials $C_i$ from Theorem~\ref{thm:zetaEffectiveEndpointNew},
cancelling powers of $3b+2=m$ in column zero, and multiplying
polynomials modulo $27$.
\[
\begin{array}{c|ccc}
 r&j=0&j=1&j=2\\ \hline
 2&8+10b+15b^2&13+26b+12b^2&24\\
 3&14+4b+6b^2&22+14b+21b^2&9+18b
\end{array}
\]
Both row sums equal $45+36b+27b^2\equiv 9(b-1)\bmod27$.
Finally $d_2\equiv d_3\equiv1\bmod3$. This gives the asserted
congruence. For $b=0$, $\mathcal H_{3b}=1$; for $b>0$, its ternary
digit sum implies $3\mid \mathcal H_{3b}$.
\end{proof}

\subsection{The endpoint in the second unit class at every height}
\begin{theorem}\label{th:zeta-min-all-IV}
For every $r\ge1$, among all positive $m\equiv2\pmod3$, the minimum
$k_r$ of $v_3(\Delta^\zeta_r(m))$ is attained only at $m=2$, and
\[
 k_1=3,\qquad k_r=3r+1\quad(r\ge2).
\]
Every integer strictly larger than $k_r$ occurs at infinitely many
positive multipliers in this class.
\end{theorem}
\begin{proof}
For $r=2,3$ this follows from Proposition~\ref{prop:zetaSmallEndpointNew}.
For $r\ge4$ set $s=r-2$. If $m\equiv2\pmod3$, its last digit
produces a carry on doubling. The digit sum identity
\eqref{eq:zetastableweight} and Kummer's theorem give $\nu_\zeta(m)\ge3$.
When $m>2$ its ternary digit sum is at least three, so $\nu_\zeta(m)\ge4$.
When $m=2$, $\mathcal H_2=540=27\cdot20$ gives $\nu_\zeta(2)=3$.
Apply Theorem~\ref{thm:zetaEffectiveEndpointNew} with $t=3$.
At $m=2$ its leading term has valuation $3s+7=3r+1$.
At the other multipliers both sides are zero modulo $3^{3s+8}$.

At height one, write $m=3q+2$. In \eqref{eq:zetastablegeneralcoef}
at $n=m$ all terms except $k=q$ are divisible by $3^5$,
and the remaining coefficient is
\[
 [u^2](1-2u-2u^2)(1-u)^{-6q-5}
 =\binom{6q+6}{2}-2(6q+5)-2=3(q+1)(6q+1).
\]
Hence $Z_m\equiv27(q+1)(6q+1)\mathcal H_q\bmod81$. At $n=3m$ the
$j=1$ term in \eqref{eq:zetastableendpoint} is a multiple of
$27\mathcal H_{3q+1}$, divisible by $81$ as $3q+1>0$, and all $j\ge2$
terms vanish modulo $81$. This gives $Z_{3m}\equiv \mathcal H_m\bmod81$.
For $q>0$, $3\mid \mathcal H_q$ and $\nu_\zeta(3q+2)\ge4$, so both residues vanish
modulo $81$. For $q=0$ they are $27$ and $\mathcal H_2=540\equiv54\bmod81$.
The difference is $27\bmod81$.

Corollary~\ref{cor:zetaSecondClassIV} now gives the last assertion
by appending separated ternary digits to the minimizer.
\end{proof}

\paragraph{A direct verification of the fourth-order ternary law.}
We can now recover the entire $\zeta$ column at three of
Theorem~\ref{th:smallcartier} without any finite-state enumeration.
Write $R(q)=\mathcal H_{3q}/\mathcal H_q$ as in
\eqref{eq:zetaInitialRatioNew}. When $q\ge1$ the logarithmic formula
gives $R(q)\equiv1\pmod9$. In particular
$\mathcal H_{3^j}/3\equiv\mathcal H_1/3=4\equiv1\pmod3$ for $j\ge0$.
By \eqref{eq:zetastableweight} the positive indices with
$v_3(\mathcal H_q)=1$ are precisely these powers of three. Indeed they
must have digit sum one, and doubling such an index produces no carry.

If $3\mid n$ and $n>0$, write $n=3^a m$ with $a\ge1$ and $3\nmid m$.
Then $v_3(Z_{3n}-Z_n)\ge3(a+1)-1\ge5$ by
Corollary~\ref{cor:ternaryAllZetaIV}, whose proof uses only the
root-of-unity moments. The difference at $n=0$ is zero.
For $n=3q+2$ the height-one calculation above gives $27$ modulo
$81$ at $q=0$ and zero otherwise. The initial difference at $n=1$
is $309-3\equiv63\pmod{81}$.

It remains to take $n=3q+1$ with $q\ge1$.
In \eqref{eq:zetastablegeneralcoef} at $n$ only the term $k=q$
can survive modulo $81$. The coefficient of $u$ is
$(2n+1)-2=6q+1$, so $Z_n\equiv3(6q+1)\mathcal H_q\pmod{81}$.
In \eqref{eq:zetastableendpoint} at $N=n$, the $j=1$ term vanishes
because $3\mid\mathcal H_{n-1}$, and $j\ge2$ gives a factor $27^2$.
Thus $Z_{3n}\equiv\mathcal H_n=\mathcal H_qR(q)F_1(q)\pmod{81}$,
where $F_1$ is defined in the proof of Proposition~\ref{prop:zetaSmallEndpointNew}.
In its expression the factors $(9q+1)(9q+2)$ and $(3q+1)^3$
are $2$ and $1$ modulo nine, respectively. The factor $6$ then gives
$F_1(q)\equiv12(6q+1)\pmod{27}$.
Since $3\mid\mathcal H_q$ and $3\mid F_1(q)$, subtraction yields
\[
 Z_{3n}-Z_n\equiv9(6q+1)\mathcal H_q\pmod{81}.
\]
This is $27$ precisely when $q=3^j$ for some $j\ge0$, and zero
otherwise. Together with $n=2$ these are exactly $n=1+3^j$
for $j\ge0$.

\subsection{A universal normalized limit at three}
\label{sec:zetaEndpointLimit}
For $\ell\ge1$ let $S_\ell(X)$ be the polynomial from the proof of
Lemma~\ref{lem:zetaFactorialRatioNew}. Define the restricted series
\[
 \mathcal L(X)=\sum_{\ell\ge1}
 \frac{(-1)^{\ell+1}}{\ell}\left(\frac92\right)^\ell S_\ell(X),
 \qquad c_3=[X^3]\mathcal L(X).
\]
The coefficient bound $\ell-v_3(\ell)$ established there proves convergence
in $\mathbb Z_3\langle X\rangle$. Every $S_\ell$ is odd.
For $N$ tending to zero along positive integers, the quotient
$R(N)=\mathcal H_{3N}/\mathcal H_N$ satisfies
\[
 \log R(N)=\mathcal L(2N)+\mathcal L(3N)-5\mathcal L(N)
           =30c_3N^3+O_3(N^5).
\]
Here $O_3(N^j)$ means an element of $N^j\mathbb Z_3$ for all sufficiently
3-adically small $N$. The linear terms cancel. Since $R(N)\in1+3\mathbb Z_3$,
exponentiation gives $(R(N)-1)/N^3\to30c_3$.
Dividing \eqref{eq:zetaEndpointRatio} by $N^3$ after subtracting one and
passing to the limit gives $30c_3\equiv450\pmod{3^5}$.

\begin{theorem}\label{cor:zetastablelimit}
There is a unit $c_\zeta\in\mathbb Z_3^\times$, independent of $m$, such that
for every fixed positive integer $m$ prime to three,
\[
 \lim_{r\to\infty}\frac{\Delta_r^\zeta(m)}
                  {3^{3r-2}m^3 Z_{3^{r-1}m}}=c_\zeta,\qquad
 c_\zeta=\frac{1}{81}\left(30c_3+
          26\sum_{j\ge1}\frac{27^j(j!)^3}{j^3(3j)!}\right)
          \equiv 2\pmod3 .
\]
More precisely, for $s\ge2$, $N=3^sm$ and $J_s=(3^s+1)/2$ one has
\begin{equation}\label{eq:zetastablerate}
 Z_{9N}-Z_{3N}\equiv81c_\zeta N^3\mathcal H_N
       \pmod{3^{\min(4s+2+\nu_\zeta(m),\,3J_s)}} .
\end{equation}
\end{theorem}
\begin{proof}
Put $N=3^sm$ and $J_s=(3^s+1)/2$. For $1\le j<J_s$ define
\[
 L_j(N)=\frac{27^j\mathcal H_{N-j}}{N^3\mathcal H_N},\qquad
 L_j(0)=-\frac{27^j((j-1)!)^5}{6(2j-1)!(3j-1)!}.
\]
The falling factorials in \eqref{eq:zetaFallingNew} give
\[
 \frac{L_j(N)}{L_j(0)}
 =\frac{\prod_{a=1}^{j-1}(1-N/a)^5}
 {\prod_{a=1}^{2j-1}(1-2N/a)\prod_{a=1}^{3j-1}(1-3N/a)}.
\]
The initial factors in the falling factorials contribute $N^3/6$.
The remaining factors contribute sign $(-1)^{5(j-1)-(2j-1)-(3j-1)}=-1$.
The bounds $2j-1<3^s$ and $3j-1<3^{s+1}$ make every displayed factor
a unit. Thus $v_3(L_j(N))=E(j)\ge j+1$, by the computation in the
proof of Theorem~\ref{thm:zetaEffectiveEndpointNew}. At fixed $j$
the product tends to one as $s\to\infty$.

The coefficients of $(1-2u-2u^2)/(1-u)$ at exponents $0,3,6,\ldots$
are $1,-3,-3,\ldots$, with generating function $(1-4z)/(1-z)$.
It follows from the definition immediately before \eqref{eq:zetastableendpoint}
that
\[
 P_j(0)=[z^j](1-4z)(1-z)^{-j-1}
       =\binom{2j}j-4\binom{2j-1}{j-1}=-2\binom{2j-1}{j}.
\]
Multiplying by $L_j(0)$ and cancelling factorials gives
$L_j(0)P_j(0)=27^j(j!)^3/(j^3(3j)!)$.
For fixed $j$, $P_j(N)\to P_j(0)$ by polynomiality.
The terms in the normalized sum for $j<J_s$ have valuation at least $j+1$,
since $P_j(N)$ is integral. For $j\ge J_s$ each unnormalized term
in \eqref{eq:zetastableendpoint} has valuation at least $3J_s$,
and division by $N^3\mathcal H_N$ costs $3s+\nu_\zeta(m)$ digits. The resulting lower
bound $3J_s-3s-\nu_\zeta(m)$ tends to infinity. Taking any fixed cutoff first
and then letting it increase justifies termwise passage to the limit.
Writing $\lambda=\sum_{j\ge1}27^j(j!)^3/(j^3(3j)!)$, we have proved
\[
 \frac{Z_{3N}/\mathcal H_N-1}{N^3}\longrightarrow\lambda,\qquad
 \frac{Z_{3N}}{\mathcal H_N}\longrightarrow1 .
\]
Apply the first limit at $N$ and $3N$, and use $\mathcal H_{3N}/\mathcal H_N=R(N)$.
In $(Z_{9N}-Z_{3N})/(N^3\mathcal H_N)$ the three limiting terms are
$30c_3$, $27\lambda$ and $-\lambda$. Replacing $\mathcal H_N$ by $Z_{3N}$
leaves the limit unchanged. Since $r=s+2$, $3^{3r-2}m^3=81N^3$.
Finally $E(j)\ge5$ for $j\ge3$, and the first two terms of
$\lambda$ are $9/2$ and $81/80$. Thus
\[
 30c_3+26\lambda\equiv450-\frac{441}{80}
       =81\frac{439}{80}\pmod{3^5}.
\]
For the explicit error estimate, every factor in $L_j(N)/L_j(0)$
is one modulo $3^{s-\lfloor\log_3(2j-1)\rfloor}$ when $j<J_s$.
For the factors with $3N$ this uses $3j-1\le3(2j-1)$.
Multiplying the series defining $P_j(0)$ by $(1-u^3)^{4N}(1-u)^{-6N}$
gives the one defining $P_j(N)$. Up to degree $3j$ every nonconstant
coefficient in these two factors is a multiple of
$3^{s-\lfloor\log_3j\rfloor}$. Indeed $\binom{4N}{i}=(4N/i)\binom{4N-1}{i-1}$
for $i\le j$ and
$\binom{6N+i-1}{i}=(6N/i)\binom{6N+i-1}{i-1}$ for $i\le3j$.
Consequently the change in each product $L_jP_j$ between $N$ and zero
has valuation at least $s+E(j)-\lfloor\log_3(2j-1)\rfloor\ge s+2$,
as $E(j)\ge j+1$ and $2j-1<3^j$. The tail of $\lambda$ starting at
$J_s$ has valuation at least $J_s+1\ge s+2$. The original omitted
tail in $Z_{3N}$ has valuation at least $3J_s$. Thus, with
$e_s=\min(4s+2+\nu_\zeta(m),3J_s)$,
\[
 Z_{3N}\equiv \mathcal H_N(1+\lambda N^3)\pmod{3^{e_s}} .
\]
The logarithmic expansion gives $R(N)\equiv1+30c_3N^3\pmod{3^{5s}}$.
Here $5s\ge4s+2$, $e_{s+1}\ge e_s$, and the product of the two cubic
corrections has valuation at least $6s$ before multiplication by
$\mathcal H_N$. Subtract the two preceding approximations at $3N$ and $N$ to obtain
\eqref{eq:zetastablerate}.

For an explicit residue, let $B_i$ be the Bernoulli numbers with $B_1=-1/2$.
The product $U(X)=\prod_{j=0}^{X-1}(3j+1)(3j+2)$ at integers $X\ge0$
has $\log((-1)^X U(X))=\mathcal L(X)+X\log(-2)$. On writing
$-(3j+1)(3j+2)=(1+3j)(1-3(j+1))$, the same logarithm has
$k$th contribution to its series in powers of three equal to
\[
 \frac{3^k}{k}\sum_{j<X}\big((-1)^{k+1}j^k-(j+1)^k\big).
\]
For odd $k$ the inner sum is $-X^k$. For even $k$ it equals
$-(2\sum_{j<X}j^k+X^k)$ whose cubic coefficient is
$-2\binom{k+1}3 B_{k-2}/(k+1)$ by the power-sum formula.
Termwise extraction is valid since expanding $j^k$ in the falling factorial
basis and summing divides the term of degree $i$ by $i+1$ for $0\le i\le k$.
The coefficient valuations are therefore at least
$k-v_3(k)-\lfloor\log_3(k+1)\rfloor$, which tends to infinity.
Thus
\[
 c_3=-9-\sum_{\ell\ge1}3^{2\ell-1}(2\ell-1)B_{2\ell-2}.
\]
In this sum $2\ell\le50$ and in $\lambda$ $j<20$ suffice modulo $3^{20}$.
The two tail bounds above are at least $20$ and $21$, respectively.
Exact rational summation then gives
$c_\zeta\equiv25\,390\,604\pmod{3^{16}}$.
\end{proof}

At each fixed $m$ prime to three the same proof determines the limit of
the sequence itself. The successive ratios
$\mathcal H_{3^{j+1}m}/\mathcal H_{3^jm}=R(3^jm)$ are units and
are $1+O_3(3^{3j})$ as $j$ grows. Their product converges to a unit.
Since $Z_{3N}/\mathcal H_N\to1$ as $N=3^sm\to0$ in $\mathbb Z_3$,
\[
 \lim_{r\to\infty}Z_{3^rm}
   =\mathcal H_m\prod_{j\ge0}R(3^jm).
\]
Its valuation is $\nu_\zeta(m)$, which therefore equals $v_3(Z_{3^rm})$
at all sufficiently large heights.

\section{Uniform stabilization on bounded sets}\label{sec:windows}
We now quantify the cost of varying the multiplier. For $m\ge1$,
$3\nmid m$, put
\[
 W_\delta(m)=w(m),\qquad W_\zeta(m)=\nu_\zeta(m),
 \qquad c_\delta=1,\quad c_\zeta=2.
\]
For $\sigma\in\{\delta,\zeta\}$ call the following equality the
stabilized formula at $(r,m)$:
\begin{equation}\label{eq:baseline}
 v_3\big(A_\sigma(3^rm)-A_\sigma(3^{r-1}m)\big)
                    =3r-c_\sigma+W_\sigma(m).
\end{equation}
For an integer $B\ge1$ let $R_\sigma(B)$ be the least positive
integer $R$ such that \eqref{eq:baseline} holds at every $r\ge R$
for all such $m$ satisfying $W_\sigma(m)\le B$. Define $M_\sigma(X)$
by the same requirement with $m\le X$ in place of the weight
restriction, for real $X\ge1$. At first allow these thresholds to
be infinite. A weight bound need not give a size bound, since
ternary digits can be arbitrarily far apart.

\begin{theorem}\label{thm:windows}
For both $\sigma=\delta,\zeta$ the thresholds are finite. For all
integers $B\ge81$,
\begin{equation}\label{eq:windowWeight}
 \lfloor\log_3 B\rfloor\le R_\sigma(B)
                 \le\lceil\log_3 B\rceil+2 .
\end{equation}
For $X\ge3^{81}$ put $T=\lfloor\log_3 X\rfloor$. Then
\begin{equation}\label{eq:windowSize}
 \lfloor\log_3 T\rfloor+1\le M_\sigma(X)
              \le\lceil\log_3(4T+4)\rceil+2 .
\end{equation}
In particular $R_\sigma(B)=\log_3 B+O(1)$ and
$M_\sigma(X)=\log_3\log_3 X+O(1)$ as their arguments tend to infinity.
\end{theorem}
\begin{proof}
\emph{An upper bound by weight.}
Set $h=\lceil\log_3 B\rceil$ and assume first $B\ge81$.
Then $h\ge4$, and for every $s\ge h$ we have
\[
 B\le3^s,\qquad 6s+5<3^s.
\]
For the second inequality, $29<81$ at $s=4$ and the gap
$3^s-6s-5$ increases by $2\cdot3^s-6>0$ at the next step.
Fix $r\ge h+2$. For $\delta$ put $s=r-1$, so $s\ge h+1$
and $B\le3^{s-1}$. Then
\[
 3s+W_\delta(m)\le3s+B
 <\tfrac12\,3^s+3^{s-1}<3^s .
\]
Corollary~\ref{cor:effectiveStabilityIV} yields
$3s+2+w(m)=3r-1+W_\delta(m)$. For $\zeta$ put $s=r-2\ge h$,
$t=\nu_\zeta(m)$ and $K=s+\lfloor(t+4)/3\rfloor$. We obtain
\[
 2K-1\le 2s+\frac{2(B+4)}3-1
       =\frac{6s+5+2B}{3}
       <\frac{3^s+2\cdot3^s}{3}=3^s .
\]
Theorem~\ref{thm:zetaEffectiveEndpointNew} therefore gives
$3r-2+W_\zeta(m)$. This proves the upper bound uniformly in
$r$ and $m$. For $B<81$ use the bound at $81$ by inclusion.

\emph{Two families below the threshold.}
At any integer $r\ge2$ consider separate multipliers
\[
 e=3^{r-1}+2,\quad m_\delta=\frac{3^e+1}{4},\qquad
 d=4(r-1)+\frac{3^r-1}{2},\quad m_\zeta=\frac{3^d+1}{2}.
\]
As $e$ is odd, $3^e\equiv-1\bmod4$, and both multipliers are
integers prime to three. In Theorem~\ref{thm:prescribedOffsetsIV}(1)
take $s=r-1$. The difference of the valuation from the right
side of \eqref{eq:baseline} for $\delta$ is
$3^{r-1}-e=-2$. For $\zeta$ we have $d=\lambda_{r-1}\ge3$.
In base three $m_\zeta$ has $d-1$ ones followed by a two.
Its digit sum is $d+1$ and that of $2m_\zeta=3^d+1$ is $2$.
Thus \eqref{eq:zetastableweight} gives $W_\zeta(m_\zeta)=2d+1$.
Theorem~\ref{thm:zetaReflection} gives valuation $2d$, so its
difference from \eqref{eq:baseline} is
$2d-(3r-2+2d+1)=1-3r\ne0$.

For both weights the digit formulas imply
$W_\sigma(m)\le2s_3(m)$. In particular $m_\delta<3^e$
gives $W_\delta(m_\delta)\le4e$. Also
\[
 4e=4\cdot3^{r-1}+8\le3^{r+1},\qquad
 2d+1=3^r+8(r-1)\le3^{r+1}.
\]
Indeed $8\le5\cdot3^{r-1}$, and $8(r-1)\le2\cdot3^r$
holds at $r=2$ and persists since $r\le3(r-1)$.
For $j=\lfloor\log_3 B\rfloor\ge4$, take $r=j-1$.
Both failures have weight at most $3^j\le B$, so the required
threshold is at least $j$. This completes \eqref{eq:windowWeight}.

\emph{Bounds by size.}
For $m\le X$ there are at most $T+1$ digits, so
$W_\sigma(m)\le2s_3(m)\le4(T+1)$. Thus
$M_\sigma(X)\le R_\sigma(4T+4)$, proving finiteness for all $X$
and the stated upper bound for $T\ge81$.
To obtain the lower bound take $r=\lfloor\log_3 T\rfloor\ge4$.
Now $e\le3^r$, and $8(r-1)\le3^r$ holds at $r=4$ and persists
by the same induction. Hence $2d+1=3^r+8(r-1)\le2\cdot3^r$,
giving $d\le3^r$. In particular
\[
 m_\delta<3^e\le3^T\le X,\qquad
 m_\zeta<3^d\le3^T\le X .
\]
Each branch fails at this $r$, so $M_\sigma(X)\ge r+1$.
Finally $\log_3 T=\log_3\log_3 X+O(1)$ for $T\ge81$ and
$\log_3(4T+4)-\log_3 T=\log_3(4+4/T)$ is bounded. The
floor and ceiling change their arguments by less than one.
\end{proof}

\section*{Code and reproducibility}
The programs and the recorded outputs are deposited at Zenodo,
\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The files of this article are in the directory \texttt{exact\_valuations/} of that
archive, and the paths below are relative to it.

The script \texttt{verify\_zero\_moments.py} expands both polynomial
certificates of Lemma~\ref{lem:nullIV} after clearing the common
denominator. It also checks the five sums for $0\le n\le100$ by
direct integer arithmetic.

For heights $2\le r\le11$, we evaluated the defining sum
\eqref{d:eq:Adelta-sum} and the diagonal coefficient expansion in the proof
of Theorem~\ref{thm:ternaryDeltaFinal} independently on a GPU modulo $3^{39}$.
The two expansions agreed at all $18\,264$ distinct sequence indices
used in $14\,263$ pairs $(r,m)$, the largest index being $549\,909$.
An integer implementation of the three-term recurrence
\eqref{d:eq:Adelta-rec} reproduced the entire table. Each valuation
was below the working precision. Exactly $199$ pairs at height two and
one at height three departed from $w(m)+3r-1$. These counts describe
the specified finite sample. The density bounds and positivity
statements above follow from the residue-class proofs. A second
implementation evaluated the original sum for $50\,668$ pairs
through sequence index $1\,080\,000$. The accompanying verification
programs also check the polynomial test, the first-height digit
classes and examples with separated ternary digits. A further check constructs an example for every integer deviation from $-24$ to $24$ in each unit class at heights one, two and three, giving $294$ examples altogether. For the $\zeta$ branch a separate program checks the three digit matrices against the exact recurrence and uses the original double sum to verify the two exceptional examples above.

For $\zeta$ the same GPU evaluated the original double sum
\eqref{z:eq:zeta-sum} modulo $3^{39}$ at $1\,013$ distinct indices,
using $4\,924\,457\,125$ summands. The $613$ resulting differences
spanned heights one through ten and indices through $118\,098$.
An independent recurrence agreed on these differences. It also checked
all $83\,330$ pairs $(r,m)$ with $r\ge1$, $m\equiv2\bmod3$ and
$3^rm\le500\,000$. In each sampled height the minimum occurred at
$m=2$. The proof at every height is Theorem~\ref{th:zeta-min-all-IV}.

The directory \texttt{independent/} holds three programs written for
the revision of December 2026 without reference to those above. The
script \texttt{check\_valuations.py} compares twenty of the statements
above, listed in its header, with exact integers through the index
$30\,000$. The program \texttt{ivb\_cube\_signs.c} confirms
Theorems~\ref{thm:cubeSignsIV} and~\ref{thm:cubeSignsOneIV} for all $4096$
choices of signs at the even margins $n\le48$ and $n=56,64,80,96$. The
script \texttt{check\_large\_heights.py} works modulo $3^{130}$. It
tests~\eqref{eq:zetastablerate} in $373$ cases and
Theorem~\ref{thm:windows} on its exceptions at heights two to four and on
$600$ multipliers above the threshold. No discrepancy occurs.

\section*{Provenance}
OpenAI's ChatGPT assisted with mathematical derivations, revision of the
exposition and preparation of verification code. Claude assisted with
an independent verification pass in December 2026 and with the programs
in \texttt{independent/}. The finite checks
documented in the supplement test particular identities and samples.
The proofs of the uniform statements are given in the text. No
independent human audit of all derivations or machine formalization
is claimed.

\end{document}